\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{enumitem,cite}
\usepackage{graphicx,needspace}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\statementspace}{\if@nobreak\else\Needspace{3\baselineskip}\fi}
\makeatother
\AddToHook{env/theorem/before}{\statementspace}
\AddToHook{env/lemma/before}{\statementspace}
\AddToHook{env/proposition/before}{\statementspace}
\numberwithin{equation}{section}
\newcommand{\scri}{\mathscr I}
\newcommand{\Hor}{\mathcal H}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\mathrm d}
\newcommand{\ttf}{\mathrm{tf}}
\newcommand{\tf}[1]{(#1)^{\ttf}}
\newcommand{\lie}{\mathcal L}
\newcommand{\p}{\partial}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\nn}{\mathcal N}
\newcommand{\rr}{\mathcal R}
\newcommand{\aaamp}{\mathcal A}
\newcommand{\ii}{\mathrm i}
\newcommand{\mi}{M_0}
\newcommand{\qq}{\mathsf Q}
\newcommand{\Kop}{\mathcal K}
\newcommand{\BB}{\mathcal B}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Riem}{Riem}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sym}{sym}
\newcommand{\Ob}{O_{\mathrm b}}
\newcommand{\kin}{\mathrm{Kin}}
\newcommand{\BL}{\mathrm{BL}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\dif}{\operatorname{Diff}}
\newcommand{\e}{\mathrm e}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ch}{\mathcal{CH}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\Loc}{\mathrm{loc}}
\newcommand{\an}{a_{\!N}}
\newcommand{\ar}{a_{\!R}}
\newcommand{\bgK}{\mathrm K}
\newcommand{\negamp}{\mathfrak B}
\newcommand{\shB}{\mathsf B}
\newcommand{\shD}{\widetilde{\mathsf B}}
\newcommand{\Wm}{\mathcal W}
\newcommand{\UB}{{U_{\!B}}}
\newcommand{\Kr}{\mathsf D}
\newcommand{\Ls}{\mathsf L}
\newcommand{\uB}{{u_{\!B}}}
\newcommand{\vin}{{v_{\rm in}}}
\newcommand{\phip}{{\varphi_+}}
\newcommand{\wi}{\mathsf w}
\allowdisplaybreaks[1]
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1}
\hypersetup{pdftitle={Nonlinear Price's Law and Mass Inflation for Rotating Vacuum Black Holes},pdfauthor={Qiyuan Gu},pdfdisplaydoctitle=true}
\title{Nonlinear Price's Law and Mass Inflation\\for Rotating Vacuum Black Holes}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct smooth one-ended asymptotically flat vacuum initial data whose development is past causally geodesically complete and forms a rotating black hole. For compact incoming pulses in our families the Bondi news generically decays as \(\uB^{-2}\). Successive cancellations give powers \(3,4,5\). An exact Kerr spatial end gives decay at least as fast as \(\uB^{-5}\). We compute the curvature tails at bounded radii and on the event horizon. In the rotating subextremal stability regime a single exterior quadrupole produces both fluxes at the Cauchy horizon. If the curvature decays with exponent \(q\) and some mode \(m\ne0\) about the spin axis is present, the Hawking mass on optical spheres grows as \(\e^{\kappa v}v^{-2q}\), where \(\kappa\) is the absolute inner surface gravity. We prove mass inflation on open dense subsets of neighborhoods of incoming waves and of spacelike data. The metric extends continuously with first weak derivatives locally in \(L^1\). No continuous extension with locally \(L^s\) connection, \(s>1\), admits a timelike \(C^1\) exit through this horizon.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

A gravitational wave incident on an empty spacetime can form a rotating black hole. We follow the same wave to future null infinity, across the event horizon and up to the Cauchy horizon issuing from timelike infinity. In the spherical model of Poisson and Israel \cite[abstract]{PI}, mass inflation requires flux in both null directions. Where does the second flux come from in one-ended vacuum collapse? We find it in the response of the negative-spin curvature to the first time derivative of the exterior tail. Its entire stationary contribution vanishes at the inner horizon.

We work in \(3+1\) dimensions with \(\Ric(g)=0\) and signature \((-+++)\). On a spacelike sphere \(S\) with metric \(\gamma\), let \(L_0,L_1\) be future null normals, \(\an=-g(L_0,L_1)\), \(\chi_i=\frac12\lie_{L_i}\gamma\) on \(TS\) and \(\tau_i=\tr_\gamma\chi_i\). The mean curvature vector has square \(-2\tau_0\tau_1/\an\), so the Hawking mass is
\begin{equation}\label{eq:mass}
 m_H(S)=\sqrt{\frac{|S|}{16\pi}}
       \left(1+\frac1{8\pi}\int_S\frac{\tau_0\tau_1}{\an}\,\dd A_\gamma\right).
\end{equation}

\begin{theorem}[Formation and mass inflation]\label[theorem]{thm:formation}
There are smooth asymptotically flat vacuum initial data on \(\R^3\) with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The past is causally geodesically complete. The initial hypersurface lies in the escaping region and admits a foliation off a point by spheres with strictly positive outward and strictly negative inward future null expansions. A trapped sphere forms in its future. Future null infinity is complete and the exterior settles down to a subextremal Kerr black hole with nonzero angular momentum.
\item In the maximal globally hyperbolic development a future Cauchy horizon \(\ch^+_{i^+}\) issues from the late exterior. In regular coordinates \((u,\wi,\theta)\), \(\theta\in\sph\), it is the null boundary \(\wi=0,\ -\infty<u<u_b\) of the region \(\wi<0\) inside the hole. The induced metrics of its spherical cuts are positive definite and approach the final Kerr inner horizon geometry as \(u\to-\infty\).
\item On the optical spheres of an interior double null foliation \(m_H\to+\infty\) as \(\wi\uparrow0\), locally uniformly in \(u\). This holds also for graphs converging in \(C^2\) to any spacelike cut transverse to the generators, in coordinates following the generators on \(\wi=0\).
\item The metric extends continuously with first weak derivatives locally in \(L^1\). For every \(\mathfrak p>1\), no isometric embedding in a continuous Lorentzian metric with locally \(L^{\mathfrak p}\) connection admits a future timelike \(C^1\) exit through this horizon. The latter assertion is independent of the differentiable structure used at the boundary.
\end{enumerate}
The data can be taken in an open dense subset of a neighborhood of smooth vacuum Cauchy data in the topology of \eqref{eq:spaceclass}. They can also be obtained from open dense subsets of neighborhoods of incoming waves from a flat past, in the space of smooth news supported in a fixed compact interval and in the subspace where the incoming shear has compact support.
\end{theorem}

An exit is a timelike \(C^1\) curve up to and including its endpoint, lying before it in the smoothly embedded spacetime with \(\wi\to0\) and \(u\to u_*<u_b\) finite. For a continuous Lorentzian metric, locally \(L^{\mathfrak p}\) Christoffel symbols and \(W^{1,\mathfrak p}_{\Loc}\) regularity are equivalent by metric compatibility and the Christoffel formula. The optical mass bounds persist along nondegenerate continuations with locally bounded angular energy (\cref{prop:propagate}).

Price's law \cite{Price,GPP} relates late radiation to backscattering at large radius. Dafermos and Rodnianski \cite{DR} proved nonlinear decay in spherical symmetry. Gautam \cite[Corollary~1.14]{Gautam} obtained sharp tails and generic mass inflation for two-ended Einstein--Maxwell--scalar field data. For linear spin two on Kerr, Ma and Zhang \cite{MZ} distinguished the horizon powers of different azimuthal modes and Millet \cite{Millet} proved Price laws throughout the subextremal range.

The dynamical wave mechanism of \cite[Sec.~1.1]{LO}, \cite[Sec.~1.1.2]{GK} suggests a sixth power at bounded radius and a fifth for outgoing curvature at null infinity, one power slower than in linear scattering. Kehrberger and Masaood \cite[Conjecture~1]{KM} predict a third power for compact incident waves, with contributions from all angular degrees. We obtain this third power for incoming pulses, the sixth at null infinity for exact Kerr ends, and the fifth for a further class of pulses.

For interior spacelike data Dafermos and Luk \cite{DL} proved \(C^0\) stability of the Kerr Cauchy horizon. Gurriaran \cite{Gplus,Gminus} identified distinct linear transmission laws for the two spins anticipated by Ori \cite{Ori}. See \cite{Gnon,LS} for nonlinear instability and weak null singularities, and \cite{OAK,OAW} for inextendibility near a complete Kerr bridge. To treat one end we combine the separate null estimates of \cite{OAK} with subextremal stability \cite{Hintz} and vacuum collapse \cite{CollapseI,CollapseII,CollapseVI}. Formation alone need not give complete future null infinity \cite[Theorem~A and Corollary~1.1]{CollapseVI}. Here both future null infinity and the late event horizon are complete, even in the counterexamples of \cref{thm:osc}.

\subsection{Cauchy data and incoming waves}\label{sec:data}

Fix \(\mi>0,\ |a_0|<\mi\). On the Kerr exterior slice of \cite[Sec.~13.1]{Hintz}, or a spacelike slice crossing the future horizon and stationary in Boyer--Lindquist coordinates near infinity, write \(d_K\) for the induced data. The second form is half the normal Lie derivative. We allow an inner wall strictly between the horizons and impose no smallness beyond it. For a smooth trace-free symmetric tensor \(B\) tangent to \(\sph\), set in initial rest coordinates \(x=r\omega\)
\begin{equation}\label{eq:plane}
 f_{ij}(t,x)=\frac1{2\pi}\int_{\sph}\delta(t-\omega'\cdot x)B_{ij}(\omega')\,\dd\omega',
 \qquad f_{0\mu}=0,\qquad
 d_B=(f|_{t=0},\tfrac12\p_t f|_{t=0}).
\end{equation}
With \(d_B\) cut off near the hole, we require the data \(d=(g_\Sigma,k)\) on this slice to satisfy
\begin{equation}\label{eq:finite}
  \|B\|_{C^L}+
  \|(d-d_K-d_B)_{\rm met}\|_{L,3+\epsilon_0}+
  \|(d-d_K-d_B)_{\rm sec}\|_{L-1,4+\epsilon_0}<\epsilon .
\end{equation}
Here \(0<\epsilon_0<1/4\), \(L\) is sufficiently large and \(\epsilon\) sufficiently small depending on the background. The subscripts denote metric and second form. In \(\|\cdot\|_{l,b}\) separate the powers \(r^{-j}(\log r)^i\) through order \(b\) starting at \(j=2,3\), respectively, allowing the logarithms from stationary time changes. Sum the \(H^l(\sph)\) norms of the coefficients and the \(H^l(\dd\log r\,\dd\omega)\) norm of \(r^b\) times the remainder, using ordinary Sobolev norms on compact sets. All data are smooth, with conormal remainders to every order.

On the earlier slice in \cref{thm:formation}, subtract Schwarzschild data \(d_{\rm st}(\mu)\) of mass \(\mu>0\) on a stationary areal slice, and take
\begin{equation}\label{eq:spaceclass}
 d-d_{\rm st}(\mu)-d_B=\left(\sum_{j=2}^3 r^{-j}h_j(\log r,\omega)+h_{\rm rem},\
       \sum_{j=3}^4 r^{-j}k_j(\log r,\omega)+k_{\rm rem}\right).
\end{equation}
The log degrees of \(h_j,k_{j+1}\) are at most \(j-1\). These include Kerr spin terms and the changes of \cref{sec:time}, since the scaled time shift \(O(r^{-1}\log r)\) adds at most one logarithm per order and none in its order-one Jacobian. We use the topology of all the preceding norms, smooth convergence on compact sets and of the coefficients including \(B\), and convergence of \(\mu\), relative to the vacuum constraints. The density assertion also holds at fixed \((\mu,B)=(1,0)\). In isotropic coordinates this subclass satisfies \(g_\Sigma-(1+2/r)\delta=\Ob(r^{-2}(1+\log r)^C)\), \(k=\Ob(r^{-3}(1+\log r)^C)\), hence is Fine AF in \cite[Sec.~3.2]{CollapseVI}.

We distinguish two ways to localize the radiation. In \emph{retarded collapse} the past is flat before a smooth compactly supported pulse of news \(N^-=\p_\vin S\) at regular \(\scri^-\). The shear \(S\) starts at zero and may itself be required to have compact support. We use the maximal marked retarded development and future increasing affine time \(\vin\) of \cite[Definition~16.1 and Sec.~17]{CollapseII}, with the initial rest end of \cref{sec:spatial}. For \emph{spatial localization} vacuum Cauchy data agree exactly with Kerr outside a compact set. In both cases we assume \eqref{eq:finite} on an exterior slice, with no hypothesis on future decay.

\subsection{Price's law}\label{sec:introlaw}

In the rest frame of the final Kerr metric \((M,a)\) take the spin axis as polar axis when \(a\ne0\). In affine coordinates at \(\scri^+\) write the angular metric as \(r^2\gamma+rC+o(r)\), with \(\gamma\) round and \(C\) trace-free. With \(m=(e_\theta+\ii e_\varphi)/\sqrt2\) in the unit frame and dot denoting Bondi time \(\uB\) differentiation, set
\[
 \sigma^+=\tfrac12 C_{mm},\qquad
 N=\p_\uB C_{\bar m\bar m}=2\dot{\bar\sigma^+},\qquad
 R=\lim_{r\to\infty} r\Psi_4=-\ddot{\bar\sigma^+}.
\]
We use the Weyl convention of \cref{sec:conserved} and \(\eth\,{}_sY_{\ell m}=-\sqrt{(\ell-s)(\ell+s+1)/2}\,{}_{s+1}Y_{\ell m}\). A subscript \(\ell\) denotes the coefficient list, identified by index across spins. Thus \(\eth^4\) on spin \(-2\) has multiplier \(E_\ell=(\ell-1)\ell(\ell+1)(\ell+2)/4\).

At bounded radii we use final ingoing Kerr coordinates \((V,r,\vartheta,\phip)\) and set
\begin{equation}\label{eq:kerr}
 \begin{gathered}
 d_*=\sqrt{M^2-a^2},\qquad r_\pm=M\pm d_*,\qquad \Delta=(r-r_+)(r-r_-),\\
 \Kr=r^2+a^2,\qquad \Kr_\pm=\Kr(r_\pm),\qquad \Omega_H=a/\Kr_+ .
 \end{gathered}
\end{equation}
Put \(U=\Kr^2\Psi_0^\qq\) in the regular Kerr frame with first leg \(\Delta l_{\kin}/\Kr\) of \eqref{eq:kin}, orthonormalized for \(g\) and rotated to \(\Psi_1=0\) as in \cref{sec:connection}. On the actual event horizon, graphed in these coordinates, set \(H=\operatorname{Weyl}(k_H,m_{\Hor},k_H,m_{\Hor})\), with \(k_H V=1\) along the generator and complex unit screen vector aligned with \(m_{\kin}\). A mode \(m\) acquires the phase \(\exp(\ii m\Omega_H V)\) along a generator up to constant phase and decaying error.

For the incoming problem use the rest frame of the flux four-vector and put
\begin{equation}\label{eq:memory}
\begin{aligned}
 I(\omega)&=\tfrac18\int |N^-(\vin,\omega)|_\gamma^2\,\dd \vin, &
 \mi&=\operatorname{avg}_{\sph} I,\\
 \Delta_\gamma(\Delta_\gamma+2)\alpha&=4(\mi-I), &
 B^-&=S_\infty-2\tf{\Hess_\gamma\alpha}.
\end{aligned}
\end{equation}
Here \(S_\infty\) is the final incoming shear and \(\Delta_\gamma\le0\). The tensor \(B\) in \eqref{eq:plane} is the antipodal pullback of the shear \(B^-\) after removing the cut shift \(\alpha\). If \(B^-=0\), let \(W_3\) be the late angular one-form of the rescaled Weyl tensor in slots \(LVVA\) of \cite[Sec.~17.3]{CollapseII}. If only its dipole remains, match that dipole by Kerr center and angular momentum and denote the difference from Kerr in slots \(VAVB\) by \(\delta W_4\) (\cref{sec:spatial}).

\begin{theorem}[Price's law for incoming pulses and stationary ends]\label{thm:law}
For retarded collapse with \eqref{eq:finite}, take the first applicable value of \(q\)
\begin{equation}\label{eq:order}
 q=4\ \ (B^-\ne0),\quad
 5\ \ ((W_3)_{\ell\ge2}\ne0),\quad
 6\ \ (\delta W_4\ne0),\quad
 7\ \ \text{otherwise}.
\end{equation}
For spatially localized data with \eqref{eq:finite}, take \(q=7\). In the resulting vacuum spacetime there are a smooth spin \(-2\) field \(\nn\) and a number \(\delta>0\) such that
\begin{equation}\label{eq:Nlaw}
 N=\uB^{2-q}\nn+O(\uB^{2-q-\delta}),\qquad
 R=\tfrac{q-2}2\, \uB^{1-q}\nn+O(\uB^{1-q-\delta}).
\end{equation}
For \(q<7\) the field \(\nn\) is nonzero. For exact Kerr ends it has only degrees \(2,3\). In particular a term of order \(\uB^{-4}\) in the news cannot be generated by nonlinear evolution from an exact Kerr end.

Write \(\aaamp=\sum_{m=-2}^2\aaamp_m\,{}_2Y_{2m}\), where
\begin{equation}\label{eq:ratio}
 \aaamp_m=c(q)\nn_{2m},\qquad
 (c(4),c(5),c(6),c(7))=(24/5,48/5,16,24).
\end{equation}
Let \(p_m(r)=\sum_{j=0}^4 c_j(r-r_+)^j\) be defined by
\begin{equation}\label{eq:poly}
 c_4=1,\qquad c_j=\frac{2((j-1)d_*+\ii am)}{4-j}c_{j+1}\quad(0\le j<4).
\end{equation}
On every bounded radial range in the exterior, up to and across the late horizon,
\begin{equation}\label{eq:Ulaw}
 U=V^{-q}\sum_{m=-2}^{2}\aaamp_m p_m(r)\,{}_2Y_{2m}+O(V^{-q-\delta}).
\end{equation}
Let \(\Pi\) project to all modes with \(am=0\). On the event horizon,
\begin{align}
 (1-\Pi)H&=\frac{V^{-q}}{4\Kr_+^2}\sum_{am\ne0}p_m(r_+)\aaamp_m\,{}_2Y_{2m}+O(V^{-q-\delta}),\label{eq:Hlaw}\\
 \Pi H&=\frac{q d_*^3}{3\Kr_+}\,V^{-q-1}\sum_{am=0}\aaamp_m\,{}_2Y_{2m}+O(V^{-q-1-\delta}).\label{eq:H0law}
\end{align}
The sums in the horizon formulas have \(|m|\le2\). The errors admit angular and logarithmic time differentiation at fixed angular coordinates, as well as spatial differentiation in \eqref{eq:Ulaw}.
\end{theorem}

For \(q=4\), the conserved field \(D=\lim r^4\Psi_0\) in the outgoing affine frame satisfies
\begin{align}
 D_\ell&=(-1)^\ell\tfrac12\mi\ell(\ell+1)(B^-_{mm})_\ell+\BB_\ell(B^-,B^-)
                 &&\text{in the initial frame},\label{eq:Dsummary}\\
 \nn_\ell&=4D_\ell/(\ell(\ell+1))&&\text{in the final frame}.\label{eq:Nfour}
\end{align}
The quadratic form of \cref{lem:mass} uses only \eqref{eq:plane}. For the other powers one uses logarithmic coefficients of \(r^5\Psi_0\), Newman--Penrose constants and transverse derivatives (\cref{thm:boundary,prop:incoming}).

With \(h_m=am,\ \mathfrak d_m=d_*^2+h_m^2\), the recurrence gives
\begin{equation}\label{eq:pm}
 p_m=\Delta^2-2h_m^2\Delta+\tfrac23h_m^2 \mathfrak d_m
             +2\ii h_m(r-M)(\Delta-\tfrac23\mathfrak d_m).
\end{equation}
Thus \(p_0=\Delta^2\), and \(p_m(r_\pm)\ne0\) if \(h_m\ne0\). An exterior zero in the latter case requires \(\Delta=2\mathfrak d_m/3,\ h_m^2=2d_*^2\). Call a quadrupole axisymmetric if it is supported in \(m=0\) about some real axis. A nonzero nonaxisymmetric \(\nn_2\) makes \eqref{eq:Ulaw} sharp on every radial interval of positive length and \eqref{eq:Hlaw} sharp for \(a\ne0\), or \eqref{eq:H0law} for \(a=0\).

\subsection{Interior transmission and collapse}\label{sec:introtransfer}

For \(0<|a|<M\) write \(\kappa=d_*/\Kr_-,\ \Omega=a/\Kr_-\) for the absolute surface gravity and angular velocity of the inner horizon. In the optical normalization of \cref{sec:optical}, \(\wi=-\e^{-\kappa v}\) and \(V-v\) is bounded in the Kerr comparison. Only the final spin axis enters the following mode condition, so it can also hold for a quadrupole axisymmetric about a different axis.

\begin{theorem}[Interior transmission]\label[theorem]{thm:transfer}
For either class in \cref{thm:law}, suppose \(0<|a|<M\) and that the quadrupole \((\aaamp_m)_{m=-2}^2\) is nonzero. There is an interior double null foliation, with optical spheres \(S_{u,v}\), giving the horizon and continuous \(W^{1,1}_{\Loc}\) extension of \cref{thm:formation}. On every compact interval of \(u<u_b\),
\begin{equation}\label{eq:rate}
  m_H(S_{u,v})\asymp \e^{\kappa v}v^{-2q}
              \quad\text{if some } \aaamp_m\ne0\text{ with }m\ne0 .
\end{equation}
If only \(\aaamp_0\) is nonzero, \(m_H(S_{u,v})\ge c\,\e^{\kappa v}v^{-2q-2}\) for all sufficiently large \(v\), with \(c>0\).
In either case there is no future \(C^0\cap W^{1,\mathfrak p}_{\Loc}\) exit as in \cref{thm:formation} for any \(\mathfrak p>1\). If \(\aaamp_2 \aaamp_{-2}\ne0\), the two expansions are strictly negative near every cut and the assertion for general cuts holds.
\end{theorem}

The rescaled mass in \eqref{eq:rate} is asymptotic to a strictly positive periodic function of \(v\) given by \eqref{eq:mcoef}--\eqref{eq:massleading}. Equation \eqref{eq:joint} gives a joint asymptotic when \(-u,v\to\infty\) and \(u+v\ge C_2\log v\) for sufficiently large \(C_2\). The incoming open dense sets in \cref{thm:formation} have \eqref{eq:rate} with \(q=4\). In the spacelike neighborhood, for an integer \(b\ge0\) determined in \cref{sec:logtrans},
\begin{equation}\label{eq:lograte}
              m_H(S_{u,v})\asymp \e^{\kappa v}v^{-8}(\log v)^{2b}.
\end{equation}

\begin{theorem}[Realization and genericity]\label{thm:real}
There are smooth asymptotically flat vacuum data on \(\R^3\) with past causally geodesically complete development, a trapped sphere, complete future null infinity and a black hole with a smooth late event horizon, realizing each of the four sharp laws of \cref{thm:law}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item All four powers occur for compact incoming pulses with a flat past, even with compactly supported shear. They occur both with nonzero final rotation and with zero final rotation. In suitable neighborhoods of pulses, those with \(q=4\) and nonzero, nonaxisymmetric news quadrupole form an open dense set, also under the shear support condition. For each \(q=5,6,7\), imposing the preceding cancellations in \eqref{eq:order} gives families with freely variable smooth waveforms in which the corresponding law is sharp on an open dense set.
\item The seventh power occurs also with an exact Kerr spatial end. More generally, for every subextremal background and fixed exterior radius beyond the horizon, the nonzero, nonaxisymmetric quadrupole condition is open dense near Kerr among small vacuum exterior data agreeing with that Kerr end beyond the prescribed radius. The data extend strictly inside the horizon, with free inner boundary. The same conclusion holds locally for full data admitting a constraint correction on a strictly black inner annulus without Killing initial data. Such one-ended, past complete collapse data exist with fixed end.
\end{enumerate}
The topologies are the smooth data topologies, using fixed support intervals for the waveform families and fixed ends in \textup{(b)}. Smallness for the density assertion in \textup{(b)} may depend on the radius.
\end{theorem}

\begin{theorem}[Formation with an exact Kerr end]\label[theorem]{thm:end}
There are data as in \cref{thm:formation} which agree exactly with Kerr data outside a compact set. They have a nonzero final spin and \(\aaamp_2 \aaamp_{-2}\ne0\), with \(m_H(S_{u,v})\asymp\e^{\kappa v}v^{-14}\). For some fixed end radius these properties hold on an open dense subset of a neighborhood among smooth vacuum data agreeing with a rest Kerr end beyond that radius, with the Kerr parameters allowed to vary. In particular there are also open sets with a common fixed Kerr end.
\end{theorem}

The topology uses the Kerr parameters and smooth convergence on the compact part. Dropping both localization conditions can destroy the pure power itself.

\begin{theorem}[General asymptotically flat collapse]\label{thm:osc}
For \(2<\nu<3\) and \(\beta\ne0\) there is smooth one-ended vacuum collapse with the completeness and horizon properties in \cref{thm:real} for which
\[
 N=\uB^{-\nu}\left(N_+\e^{\ii\beta\log \uB}+N_-\e^{-\ii\beta\log \uB}\right)+O(\uB^{-\nu-\delta}).
\]
The displayed periodic function of \(\log \uB\) is nonconstant. At bounded radius the power is \(\nu+2\), also with a nonconstant periodic coefficient. The horizon has such a term of order \(\nu+2\) for a rotating hole, or \(\nu+3\) for a nonrotating hole. The initial metric can differ from a Schwarzschild end by \(O(r^{-\nu})\) with all symbol estimates, with second form zero near infinity.
\end{theorem}

\subsection{Outline of the proof}

We pass twice through the region where time and radius are comparable. First we propagate the conserved fields on \(\scri^+\) to the late exterior. After setting up the affine frame (\cref{sec:kerr,sec:affine}), we solve a homogeneous spin-two problem on the forward cone. A curvature-dependent rotation, a weighted estimate and the two lowest transport equations distinguish free constants from forced terms for the faster powers (\cref{sec:homogeneous,sec:equation,sec:energy}). In \cref{sec:horizon} a stationary inverse and a horizon identity give the curvature at finite radius. The other passage runs from \(\scri^-\) to early \(\scri^+\). When the leading Jacobi solution vanishes on the outgoing side, the mass term in the next equation supplies the conserved coefficient (\cref{sec:spatial,sec:matching}).

Three divergences of a Killing spinor error recover the opposite spin with errors proportional to the radiation. This matters for the seventh power, faster than the available bound on quadratic metric errors. Between the horizons we compute the stationary and first time-dependent responses (\cref{sec:exterior,sec:match}). We compare them to the solution over a time of order \(\log v\), then transport the two shears to the same spheres. Raychaudhuri gives the sign of each expansion (\cref{sec:optical,sec:compare,sec:mass}). A proper-time comparison turns a single exit into a family. Parallel transport around small rectangles contradicts the periodic lower bound on almost every line of that family (\cref{sec:weak}).

Finally we vary the radiation by a stationary pairing at fixed end, the energy and time moments of incoming pulses, and a transverse trace-free term on an early spacelike slice (\cref{sec:var,sec:pulses,sec:collapse}). A curvature invariant separates final rotation from the news quadrupole for exact ends (\cref{sec:exact}). Complex spatial powers give \cref{thm:osc} in \cref{sec:osc}.

\section{The exterior stability estimates}\label{sec:kerr}

An \(\Ob\) bound persists under all derivatives tangent to the boundary faces, generated locally by \(x_i\p_{x_i}\) in defining variables and ordinary tangential derivatives. Expansions through weight \(b\) have finitely many powers and logarithms through real order \(b\), with smooth coefficients and conormal remainder of weight \(b\). We use iterated expansions at corners \cite[Definition~2.8]{Hintz}, so remainders retain the estimates at transverse faces. Positive gains may decrease, in particular on passing to pointwise bounds.

\subsection{The transverse term at spatial infinity}\label{sec:stability}

At large radius let \(u_0=t_*=t-r\). Kerr equals \(\eta+2M(\dd t-\dd r)^2/r+O(r^{-2})\) there and we use a regular chart across the future horizon. Indices \(0,1,A\) refer to \(L=\p_t+\p_r,\ \underline L=(\p_t-\p_r)/2,\ r^{-1}e_A\), with \(e_A\) a unit sphere frame.

\begin{proposition}\label[proposition]{prop:H}
For the data \eqref{eq:finite} there is a future exterior in final rest coordinates with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For \(u_0\gg1\), \(Y=r/u_0\) small, \(g=g_{M,a}+h\), where for some \(\epsilon_K>0\)
\begin{equation}\label{eq:Kbound}
 h=\Ob(r^{-1}Y^{2+\epsilon_K}).
\end{equation}
At bounded radius the estimates use ordinary spatial derivatives. For \(0<Y<\infty\), \(g-\eta\) expands in possibly complex inverse powers of \(r\) and logarithms through weight \(3+\epsilon_+\), \(\epsilon_+>0\). The only indices of real part one are \((1,0),(1,1)\), the latter compactly supported in this interval. At \(Y=0\) the expansion relative to Kerr, including the remainder, has \(Y\)-weight \(2+\epsilon_K\).
\item In a slab \(|u_0|\asymp T\), put \(W=T/r,\ U_0=u_0/T\). At bounded times take \(T=1\) and bounded \(U_0\). For small \(W\), \(h^o=g-\eta\) satisfies
\begin{align}
 (h^o_{00},h^o_{0A},\tr_\gamma h^o_{AB})&=\Ob(T^{-1} W^{2-\eta_0}),\nonumber\\
 (h^o_{01},h^o_{1A})&=\Ob(T^{-1}W^{1+\mu}),\label{eq:Ibound}\\
 h^o_{11}&=\Ob(T^{-1} W),\qquad
 (h^o_{AB})^{\ttf}=T^{-1}W C(u_0)+\Ob(T^{-1}W^{2-\eta_0}) .\nonumber
\end{align}
Here \(\mu>0\), \(\eta_0>0\) can be arbitrarily small in the first and last estimates, and \(C=C_\infty+\Ob(u_0^{-\delta})\) at late times. There are joint expansions with \textup{(i)} at \(W=0\) through weight \(3+\epsilon_I\) in \(W\).
\item For \(u_0\ll-1\) there is a joint expansion at \(1/|u_0|=W=0\) in the initial rest frame after undoing the boost. For pulses the spatial powers are integral with possible logarithms. For pulses and exact ends the early expansion holds through each available higher initial order with arbitrarily small endpoint loss.
\end{enumerate}
One may add conjugate metric orders \(z,\bar z,\ 2<\Re z<3\), with second-form orders one higher. Include these indices, their sums and integer translates in the spatial expansion.
\end{proposition}

\begin{proof}
For \(B=0\) apply \cite[Theorems~5.21, 13.1 and Remarks~13.2--13.4]{Hintz}. In (5.70) there the spatial indices and order two generate a closed enlargement starting at two, since all additional sums increase order. Hence \(E_I^C\) starts at two and Definitions~5.3, 11.3 give \eqref{eq:Ibound}, including the boosted reference by (3.19)--(3.21) and Lemma~3.19. The order-one logarithm vanishes near both corners, giving \(C_\infty\). Use \(1/r,1/u_0\) as forward defining functions near \(Y=0,W=0\), respectively. Higher early orders require only Theorem~5.21 with large \(\gamma^C\). In particular \(\ell_0=31/4,\ell_I=29/4\) are allowed by \cite[Sec.~13.1]{Hintz}, lowering the latter slightly at a null index. For pulses see \cref{prop:expansion}.

Changing slices uses \cite[Sec.~5.7.1]{Hintz}, bounded-time evolution on unit-scaled annuli. A time shift \(O(\log r)\) adds integer translates and logs. To move the inner wall inward, extend the small difference smoothly past the required wall. Correct the constraint error down to that wall with a cutoff farther in, using \cref{lem:support} on an annulus strictly inside the horizon, with residuals below the wall. Its outer edge lies on the vacuum part. The prescribed exterior is unchanged and strict outflow persists.

For \(B\ne0\) the order-one term is outside the remainder class of that theorem. In the exterior problem \cite[Secs.~5.4--5.6]{Hintz}, write \(g=g^0+f+h\), with \(g^0\) the initial Kerr metric, possibly boosted, and \(f\) transversely projected as below. The data for \(h,r\p_t h\) start at order two. By the circle integral \eqref{eq:plane}, \(rf\) is smooth in \((t/r,\omega)\) up to either endpoint from \(|t|<r\) \cite[Lemma~14.6]{CollapseII}. There \(f\) solves the flat wave equation, is trace- and divergence-free and annihilates \(\p_t\). It solves the flat linearized reduced equation even with (5.76) of \cite{Hintz}, since the extra contraction in (4.1) is by \(r^{-1}\dd t\). At the outgoing face
\begin{equation}\label{eq:fgood}
 f_{00}=O(r^{-1}(1-t/r)^2),\quad f_{0A}=O(r^{-1}|1-t/r|),
 \qquad \p^j f=O(r^{-1-j})
\end{equation}
with conormal bounds. For two projections of \(\omega\) onto the incident tangent plane the first circle average is a vanishing trace, and for one projection the odd term averages to zero. Thus the reduced operator \(P(g^0+f,g^0)\) of \cite[(4.8)]{Hintz} is \(r^{-4}\) times a smooth function of \(1/r,t/r,\omega\), since its \(r^{-3}\) term vanishes. A smooth continuation past \(t/r=1\) gives only a flat error there, with \(t-r\) bounded above.

At the early corner use \(\rho_0\asymp|u_0|^{-1},\ \rho_I\asymp|u_0|/r,\ \rho_0\rho_I=1/r\) of \cite[Sec.~5]{Hintz}. Denote the linearizations with and without \(f\) by \(L_f,L_0\). Take \(h\) in (5.49) there with \(1<\ell_0^\flat<2\) and \(1<\ell_I^\flat<\min(\ell_0^\flat,1+(1-e^\Upsilon)\gamma^\Upsilon,3/2)\). We claim
\begin{equation}\label{eq:newerror}
 (\rho_0^2\rho_I)^{-1}(L_f-L_0)
          \ \in\ \rho_0\rho_I\,\dif^2_{\rm b}
                \ \cap\ \rho_0\sqrt{\rho_I}\,\dif^2_{\rm eb}.
\end{equation}
Indeed in \(-g_f^{-1}fg_0^{-1}\) each raised \(1\)-slot selects a \(0\)-slot to leading order, a replacement by an angular slot costing \(\rho_I\). Since \(f\) annihilates \(\p_t\), \eqref{eq:fgood} bounds the \(11,1A\) and remaining differences by \(\rho_0\) times \(\rho_I^3,\rho_I^2,\rho_I\), respectively. In Cartesian coordinates the scalar principal part is \(g^{-1}\p^2 g\). The remaining terms are smooth multiples of \((\p g,\p g^0,r^{-1})^2,\p^2g^0,r^{-2}\), giving first- and zeroth-order coefficient differences bounded by
\[
 r^{-2}+r^{-1}|\p h|,\qquad
 r^{-3}+r^{-2}|\p h|+r^{-1}(|\p^2 h|+|\p h|^2).
\]
Frame differentiation costs \(r^{-1}\). Now \(\p_0,\p_1,r^{-1}\p_\omega\) cost \(\rho_0\) times \(\rho_I,1,\sqrt{\rho_I}\) in edge fields \cite[(5.4)]{Hintz}, with \(\rho_I\) for angular derivatives in b-fields. The worst lower term uses \(\p_1^2 h=O(\rho_0^{2+\ell_0^\flat}\rho_I)\). This proves \eqref{eq:newerror}. At \(h=0\) the edge coefficients lie in \(\rho_0 x_I C^\infty,\ x_I=\sqrt{\rho_I}\). The others carry the extra spatial weight \(\ell_0^\flat\) and at least one \(x_I\), hence lie in \(H_{\rm b}^{k-2,\ell_0^\flat,2(\ell_I^\flat-1)}\) at order \(k\), as \(2(\ell_I^\flat-1)<1\) also gives integrability for radiation coefficients.

Include the principal change before integration by parts in \cite[Proposition~3.32]{HintzExt}. Its first edge derivatives and the flux changes on both walls cost \(C\|B\|_{C^k}\) times the positive terms on a bounded low-norm set, since edge logarithmic derivatives of the weights are bounded. A single commutator derivative has the same bound, absorbable at higher orders by localizing nearer the corner. More derivatives use \cite[(3.58)]{HintzExt} with one high norm of \(h\) or \(B\), losing at most two metric derivatives. Away from the null face the spatial gain suffices. The b-bound leaves the normal system \cite[(5.41a)]{Hintz} unchanged and improves a null weight just below one past \(\ell_I^\flat\). The normalized source is \(O(\rho_0^2\rho_I^3)\). Thus (5.41b), (5.52) and the proof of Theorem~5.17 there apply to \(h\) with \(B\) a parameter.

For Theorem~5.21 there, the new operator gains one spatial order. In (5.60)--(5.61) the indicial factor at two kills the first source coefficient and later orders are translates or sums. In (5.65) take \(g^0+f+h_0\) where \(h_0\) carries the two radiation coefficients of \(h\). Integrating \(L_f-L_0\) from zero to \(h_0\) adds terms of spatial and null orders at least \((3,2)\) to the source of orders \((2,3)\). On the remainder, writing \(\widetilde E=E_I^{\rm tot}\setminus\{(1,0)\}\), the new indices lie in \(1+\widetilde E\subset E_I^C+(\widetilde E-1)\), since \(2\in E_I^C\), with one gain on the remainder weight. Products and resonant extended unions preserve the lower bound two by Definition~5.3 and (5.70).

Under a boost the plane integral has null covectors \(k\), \(k_t=1\), and transverse trace-free polarizations \(b\), with sphere and delta Jacobians. Subtract \(k\otimes e+e\otimes k\) for \(e_t=b_{tt}/2,\ e_i=b_{ti}-k_i e_t\). Then \(k\cdot e=0\) and the polarization is purely spatial. This subtraction is a coordinate change to first order. Integrate \(e\) against the Heaviside primitive of \(\delta(k\cdot x)\) vanishing on the future side. The resulting vector is smooth of order zero and vanishes at the outgoing face. Its flat Lie derivative gives exactly the removed term.

We apply this correction after the Lorentz map in a common local development with compact cutoffs. Small tilts stay in the spacelike wedge and shifting the order-one field affects only higher orders. Pull back lapse and shift and fix their normal derivatives by the nonsingular gauge system of \cite[Sec.~5.7]{Hintz}, replacing (5.77b). The leading gauge already holds. Local uniqueness in wave coordinates recovers the original data. Uniform scaled Cauchy estimates give the expansions on the tilted slices. Differentiating the projected polarization changes only \(B\) in \eqref{eq:fgood}, hence preserves the source and operator weights. Iteration of (5.52) at higher finite orders gives smooth boost dependence as in Theorem~5.23. On \(1\le t_{\rm hyp}\le2\) of (11.3), \(f+h\) satisfies (12.33a) and the full solution satisfies (12.33b). Only this strip enters (12.34), so Theorems~12.8 and 13.1 finish the proof including gauge propagation.
\end{proof}

\subsection{Comparison of nearby solutions}

The forward linear inverse is a right inverse. We need control relative to any chosen nearby solution, without differentiating a nonlinear selection.

\begin{lemma}\label[lemma]{lem:near}
Fix a finite output order in \cref{prop:H}. For data bounded and sufficiently small at a sufficiently high finite order, and a solution given by the small-data construction, nearby data admit solutions differing by at most a constant times the data difference at a higher finite order. This includes the finite parameters and the coefficient and remainder norms. The first solution may be taken bounded in the finitely many higher norms used in the estimate, uniformly for a bounded input set at sufficiently high order.
\end{lemma}

\begin{proof}
Finite Cauchy problems have difference estimates with derivative loss. For each of the two tame iterations \(F_d(U)=0\), center at \(U_*\) for \(d\) and set, for \(d'\ne d\),
\[
 G(V)=\lambda^{-1}F_{d'}(U_*+\lambda V),\qquad
 \lambda=C\|d'-d\|_{K_0}.
\]
The estimates are \cite[(5.52)--(5.53), Lemma~12.7 and Theorem~12.8]{Hintz} with the preceding products. Extend traces smoothly and solve with zero traces. Expansion steps use bounded products and integrations. The first iteration and its linearized equation control the boost family on the strip, including parameter derivatives. Thus large \(K_0,C\) make \(G(0)\) small at prescribed finite orders. The translated derivative is unchanged and its second differential gains \(\lambda\).

After shifting the low norm, with fixed loss \(d_1\ge1\) and \(G'(V)J(V)=1\),
\begin{align*}
 \|G(V)\|_k&\le C_k(1+\|V\|_{k+d_1}),\\
 \|J(V)f\|_k&\le C_k(\|f\|_{k+d_1}+(1+\|V\|_{k+d_1})\|f\|_{d_1}),
\end{align*}
on a low-norm ball. The first estimate follows by integrating \(G'\), and low norms of the first two differentials cost products of \(d_1\)-norms. Smooth coefficients and remainders separately as in \cite[proof of Theorem~13.1, Step~3]{Hintz}, reserving strip width for the summable support enlargements.

Take \(V_0=0,\ \theta_{j+1}=\theta_j^{3/2},\ v_j=-J(V_j)G(V_j)\), \(V_{j+1}=V_j+\mathcal S_{\theta_j}v_j\). For large \(p\gg d_1\), then \(K\gg p\) and the output order, propagate
\[
 \|G(V_j)\|_0\le\theta_j^{-p},\qquad
 \|V_j\|_K\le\theta_j^{5d_1}.
\]
Indeed \(\|G(V_j)\|_{K-d_1}+\|v_j\|_{K-2d_1}\lesssim_K\theta_j^{5d_1}\), and interpolation gives \(\|v_j\|_k\lesssim_K\theta_j^{-0.9p}\) through every required order including \(d_1\). Smoothing costs \(\theta_j^{2d_1}\) at high order and \(7<3\cdot5/2\). The linear error \(G'(V_j)(\mathcal S_{\theta_j}-1)v_j\) costs \(O_K(\theta_j^{8d_1-K})\), the quadratic \(O_K(\theta_j^{-1.8p})\). Large \(\theta_0\), then \(C\), close the induction. At every higher \(K'\) the recurrence costs \(C_{K'}\theta_j^{2d_1}(1+\|V_j\|_{K'})\), again giving \(O_{K'}(\theta_j^{5d_1})\). Interpolation yields smooth convergence, uniformly at the prescribed orders. Apply first at zero and then at the nearby solution.
\end{proof}

\section{The affine null frame}\label{sec:affine}

\subsection{Radial regularity}\label{sec:radial}

Propagate angles along the outgoing null normals of \(\uB=u_0\) on \(\scri^+\). Take \(r\) affine with unit round leading metric and trace-free first correction. With \(w=1/r\), write
\begin{equation}\label{eq:NU}
 \hat g=w^2g=2\dd \uB\,\dd w-A\,\dd \uB^2+
 h_{ab}(\dd\theta^a+X^a\dd \uB)(\dd\theta^b+X^b\dd \uB).
\end{equation}
On \(|\uB|\asymp T\), use \((\UB,W)=(\uB/T,Tw)\) and the same notation for the coefficients \(h,T^2A,TX\) in these variables. Estimates include \(\p_\UB,W\p_W\) and angular derivatives.

\begin{lemma}\label[lemma]{lem:affreg}
There is no order between one and two in \(h\). At order two, in the absence of an early logarithm,
\[
 h=\gamma+wC+w^2(\tfrac18|C|^2\gamma+J_2)+o(w^2),\qquad \tr_\gamma J_2=0 .
\]
The trace-free order-two coefficient, even a polynomial in \(\log w\), and all coefficients of real orders strictly between two and three are independent of \(\uB\). Integral spatial orders give integral powers and logs up to the available early order. In late scaled variables the coefficients and conormal remainders of \(h-\gamma,X,A-W^2\) are \(O(T^{-1})\) through each fixed order below that weight. If \(J_2=0\) with no order-two logs, \(X,A\) are Taylor through order three. The first positive-log terms of \(h\) at any order \(n\ge3\) are time independent.
\end{lemma}

\begin{proof}
Before the optical change the \(WW,WU_0,Wa,U_0a,U_0U_0\) errors of \(W^2g/T^2\) from the flat conformal metric are \(T^{-1}\Ob(W^{-\eta_0},W^{1+\mu},W^{1-\eta_0},W^{2+\mu},W^3)\) by \eqref{eq:Ibound}. The eikonal equation solves for \(\p_W\UB\) near the initial gradient by the nonzero mixed coefficient. The source is \(O(T^{-1}W^{-\eta_0})\), the characteristic Lipschitz bounds \(O(1+T^{-1}W^{-\eta_0})\), also after tangential differentiation. Integration from zero gives \(\UB-U_0=\Ob(T^{-1}W^{1-\eta_0})\) and the same bound on angular speed, hence an angular change one order better. The integral equations preserve joint expansions since the powers integrated exceed \(-1\), on a uniform collar at either end and a possibly smaller one at finite times.

By the angular determinant the area radius differs by \(\Ob(W^{1-\eta_0})\) in physical units. Its cross coefficient is \(-\exp(2b)\), with \(b=\Ob(T^{-2}W^2)\) by radial Raychaudhuri (integrate radius times the squared radial derivative of the normalized angular metric). Integrating \(\exp(2b)\) with zero asymptotic additive constant gives the affine radius and
\begin{equation}\label{eq:nustart}
 h=\gamma+T^{-1}W C+O_{\mathrm b}(T^{-1} W^{2-\eta_0}),\quad
 X=\Ob(T^{-1} W^{2-\eta_0}),\quad A=W^2+\Ob(T^{-1} W^{3-\eta_0}).
\end{equation}
For a remainder of order \(a>3\) in the original metric, the \(WW\) error has order \(a-2\), the optical error \(a-1\), the angular transport error \(a\). Time displacement multiplies \(\p_{U_0}h_{ab}=\Ob(W)\), its angular derivative a mixed or time-time entry. Thus the angular metric retains order \(a\), as do the determinant and relative affine correction, up to arbitrarily small weight losses. Moving along a generator adds no contribution to the screen metric from the derivative of the shift. This gives the precision needed for \cref{sec:osc}.

Prime denotes radial differentiation in either scale. With screen Lie derivatives set
\[
 Y_0=\p_\uB-X,\quad \chi=h'/2,\quad k=\tr_h\chi,\quad
 J=\tfrac12\lie_{Y_0}h,\quad d=\tr_h J,\quad F=h(X',\cdot)/2 .
\]
The \(ww,wa\) and angular trace and trace-free components of
\(\Ric(\hat g)+2w^{-1}\hat\nabla^2w+(w^{-1}\hat\Box w-3w^{-2}A)\hat g=0\) give, with \(D_h\) the angular connection,
\begin{align}
 k'&=-|\chi|^2,\qquad
  (\p_w-2/w+k)F=D_h k-\diver_h\chi,\label{eq:radial1}\\
 0&=\operatorname{Scal}_h-2Y_0 k+2\diver_h F-2|F|^2-2kd
 -(Ak)'-Ak^2+\frac4w(d+Ak)+\frac2w A'-\frac6{w^2}A,\label{eq:radial2}\\
 0&=\left[-2\lie_{Y_0}\chi+\tfrac12\lie_{X'}h-(A\chi)'-d\chi-kJ-kA\chi
  -2F\otimes F \right.\nonumber\\
 &\hspace{38mm}\left.{}+2(\chi J+J\chi)+2A\chi^2+\frac2w(J+A\chi)\right]^{\ttf_h}.\label{eq:radial3}
\end{align}
Indeed for \(D=\p_w\) the needed derivatives are
\begin{align*}
 \hat\nabla_DY_0&=-\tfrac12 A'D-F^\sharp, &
 \hat\nabla_{Y_0}D&=-\tfrac12 A'D+F^\sharp,\\
 \hat\nabla_a D&=F_aD+\chi_a^\sharp, &
 \hat\nabla_aY_0&=-(\tfrac12\p_a A+AF_a)D-F_aY_0+J_a^\sharp .
\end{align*}
with normal part \(-\chi_{ab}Y_0-(J+A\chi)_{ab}D\) for \(\hat\nabla_a\p_b\).

Equation \eqref{eq:radial1} gives \(k=-w|C|^2/4,\ F=w\diver_\gamma C/2,\ X=wF^\sharp\) to leading order, with errors one order higher less \(\eta_0\). This fixes the order-two trace. At order \(w\) in \eqref{eq:radial3}, \(-(A\chi)'+2A\chi/w\) and \(\lie_{X'}h/2-\lie_Xh/w\) vanish, and anticommutators of trace-free symmetric two-by-two matrices are scalar. Thus \(\p_\uB(\p_w-1/w)h^{\ttf_\gamma}=\Ob(w^{2-\eta_0})\), proving constancy through real orders below three. A constant term of order \(z\) contributes \(T^{-z}\) times a log polynomial at the early corner, requiring that spatial order.

When the trace-free order-two polynomial vanishes, \(C^2=\frac12|C|^2 I\) in the first connection variation gives the same coefficient \(-\dd|C|^2/4\) of \(w\) in \(D_h k,\diver_h\chi\). Thus \(F\) has no resonant logarithm. In \eqref{eq:radial2} the coefficients of \(w\) in \(\operatorname{Scal}_h,2\diver_h F\) each equal \(\diver_\gamma\diver_\gamma C\). They and \(-2Y_0 k\) cancel against \(4d/w\), since \(d=\p_\uB\int_0^w k\,\dd w'-\diver_h X\). This removes the order-three resonance of \(A\).

Inductively, an expansion of \(h\) through \(n\ge1\) with remainder \(\Ob(T^{-1}W^{n+1-\eta_0})\) gives the same precision for \(k,F\) by integration of \eqref{eq:radial1}, using \(W^{-2}\sqrt{\det h}\) for \(F\). Then \(X,A\) gain one order, since \eqref{eq:radial2} multiplied by \(W^2/2\) has indicial operator \(W\p_W-3\). Bound the free coefficients of \(F,A\) by integrating back from fixed positive \(W\) after subtraction, starting with \eqref{eq:nustart}.

In \eqref{eq:radial3} isolate \(\p_\UB(\p_W-1/W)h^{\ttf_\gamma}\). The change of projection costs \(O(T^{-1}W)\) times the known trace \(2\p_\UB k+2\langle\chi,\p_\UB h\rangle_h-W^{-1}\tr_h\p_\UB h\). Other undetermined derivatives of \(h'\) carry \(O(W^2)\), so the right side is known through \(n\) with the same remainder. Integrate first in physical time at fixed \(w\). The mixed derivative is scale invariant, and for each right side order \(i>0\),
\begin{equation}\label{eq:dyadicint}
 \int_1^\uB (s w)^i(1+|\log(sw)|)^b\frac{\dd s}{s}
       \le C_{i,b}(\uB w)^i(1+|\log(\uB w)|)^b,\qquad \uB w\ll1 .
\end{equation}
Radial integration gains one power and \(T^{-1}\), leaving just the free term \(wC\). Recover the trace from \(k\). Differentiation at the upper limit gives the time estimates and angular derivatives commute with integration. The same argument crosses finite times or stops at a nonintegral remainder. At each step the early expansion again excludes absent nonintegral orders. With Taylor lower terms and \(J_2=0\) there are no later indicial roots, so the first logarithms have zero time derivative.
\end{proof}

\subsection{Curvature and conserved quantities}\label{sec:conserved}

Use \(R_{abcd}=g([\nabla_c,\nabla_d]\p_b,\p_a)\) in coordinates. For \(g(l,n)=-1,\ g(m,\bar m)=1\), the slots of \(\Psi_0,\ldots,\Psi_4\) are
\[
 (l,m,l,m),\quad (l,n,l,m),\quad(l,m,\bar m,n),\quad
 (l,n,\bar m,n),\quad(n,\bar m,n,\bar m).
\]
Thus \(\Psi_2=-M/r^3\) on Schwarzschild. Evaluate \(\widehat{\mathcal C}=w^{-1}\operatorname{Weyl}(\hat g)\), all indices down, in the frame
\begin{equation}\label{eq:nullframe}
 \hat l=-\p_w,\qquad
 \hat n=Y_0+(A/2)\p_w,\qquad
 \hat m'=-\chi^\sharp\hat m,
\end{equation}
starting with the round dyad at zero. Then \(l=w^2\hat l,\ n=\hat n,\ m=w\hat m\), so \(\hat\Psi_j=r^{5-j}\Psi_j\), and \(\hat\nabla^a\widehat{\mathcal C}_{abcd}=0\) by conformal covariance. The radial curvature and the coefficient of \(-w\p_\uB^2 C/2\) in the generator curvature give
\begin{equation}\label{eq:incoming-extr}
 \hat\Psi_0=w^{-1}(-\chi'+\chi^2)_{\hat m\hat m},\qquad
 D=-J_{2,mm}\ \text{in the log-free case},\qquad \hat\Psi_4|_{w=0}=-\ddot{\bar\sigma^+}.
\end{equation}

For either metric suppress hats and use the spin connection
\[
 \nabla_X o=a_Xo+b_X\iota,\qquad \nabla_X\iota=c_Xo-a_X\iota,\qquad
 l=o\bar o,\quad n=\iota\bar\iota,\quad m=o\bar\iota .
\]
Here \(\bar a_X=\overline{a_{\bar X}}\), and similarly for \(b,c\). Differentiating the four spin slots and contracting the first with the derivative gives
\begin{equation}\label{eq:Bianchi}
 \begin{gathered}
 B_X(j)=X\Psi_j-(4-2j)a_X\Psi_j-(4-j)b_X\Psi_{j+1}-jc_X\Psi_{j-1},\\
 B_l(j+1)=B_{\bar m}(j),\qquad B_n(j)=B_m(j+1),\qquad 0\le j\le3 .
 \end{gathered}
\end{equation}
In the flat outgoing frame, with \(\p_r\) taken at fixed \(\uB\), these become
\begin{equation}\label{eq:flatB}
 (\p_r+(4-j)/r)\Psi_{j+1}=r^{-1}\eth'\Psi_j,\qquad
 (\p_\uB-\tfrac12\p_r-(j+1)/(2r))\Psi_j=r^{-1}\eth\Psi_{j+1}.
\end{equation}
Here \(\omega_X=\langle D_Xm,\bar m\rangle,\ \eth_s=m-s\omega_m,\ \eth'_s=\bar m-s\omega_{\bar m}\), so \(\eth'=-\eth^*,\ [\eth,\eth']=-s\) on spin \(s\). For \eqref{eq:nullframe}, using \(\omega\) for \(h\), the connection in \cref{lem:affreg} gives
\begin{align}
 &a_l=b_l=0,\quad c_l=F_{\bar m},\quad b_m=-\chi_{mm},\quad b_{\bar m}=-k/2,\quad b_n=-F_m,\nonumber\\
 &2a_m=F_m+\omega_m,\quad a_n=-w/2+O_{\mathrm b}(w^2(1+|\log w|)^b),\quad
 c_m=d/2+Ak/4,\quad c_n=\tfrac12 D_{\bar m}A .\label{eq:NUspin}
\end{align}
Indeed \(\Re a_n=-A'/4\) and the first imaginary terms from \(\p_\uB\hat m,J^\sharp\hat m\) cancel.

Suppose first \(D=0\) and there is no order-two logarithm or nonintegral order below three. Write
\begin{equation}\label{eq:series}
 \hat\Psi_0=A_0+d_0\log r+w(A_1+d_1\log r)+w^2(A_2+d_2\log r)+\cdots .
\end{equation}
We use the expansion up to the first logarithm, which is simple in the cases below. The radial equations in \eqref{eq:Bianchi} are triangular since \(b_l=0\). With integrable forcing at each step they give values \(B_0,P,Q,R\) of \(\hat\Psi_1,\ldots,\hat\Psi_4\) at zero, delaying the first logarithm by at least one order per slot. Hence \(\dot d_0=0\) and
\begin{equation}\label{eq:boundarysystem}
 \dot A_0=\eth B_0+3\sigma^+ P,\qquad
 \dot B_0=\eth P+2\sigma^+ Q,\qquad
 \dot P=\eth Q+\sigma^+ R,\qquad \dot Q=\eth R.
\end{equation}
Since \(Q\to0\) by \cref{lem:masslimit}, \(Q=-\eth\dot{\bar\sigma^+}\).

\begin{lemma}\label[lemma]{lem:np}
If \(d_0=0\), the coefficient \(d_1\) and the quadrupole of \(A_1\) are independent of the cut. If also \(d_1=0\) the first logarithmic coefficient \(d_2\) at the next order is conserved. The same assertions hold at past null infinity in reversed time.
\end{lemma}

\begin{proof}
On constant cuts the logarithms are conserved by \cref{lem:affreg} and \eqref{eq:incoming-extr}. At zero the radial derivatives of \(\hat\Psi_1,\ldots,\hat\Psi_4\) are
\begin{equation}\label{eq:radialB}
     -\eth' A_0,\qquad -\eth' B_0,\qquad -\eth' P,\qquad -\eth' Q .
\end{equation}
The connection variation \(2\langle D'_a e_b,e_c\rangle=D_a C_{bc}+D_b C_{ac}-D_c C_{ab}\) and \(m'=-\sigma^+\bar m\) give \((\eth_h)'B_0=-\sigma^+\eth' B_0+B_0\eth'\sigma^+,\ F'_m=\eth'\sigma^+,\ (\chi_{mm})'=0\). At order one \(B_n(0)=B_m(1)\) yields
\begin{equation}\label{eq:np}
 \dot A_1=-\eth\eth' A_0-2A_0-4\eth'(\sigma^+ B_0)
          =-\eth'(\eth A_0+4\sigma^+ B_0).
\end{equation}
The lowered spin-three field has no quadrupole.

For an infinitesimal cut translation \(\uB^{\rm old}=\uB^{\rm new}+\alpha\), the eikonal variation is constant on each ray. Raising \(\dd\alpha\) by \(r^{-2}h^{-1}\) and using \eqref{eq:nullframe} gives normal rotation \(w\eth\alpha-w^2\sigma^+\eth'\alpha+o(w^2)\) and angular displacement \(-wD_\gamma\alpha+O(w^2)\). Trace normalization gives \(r^{\rm old}-r^{\rm new}=\Delta_\gamma\alpha/2+O(w)\). Parallel transport includes the dyad connection, so by \eqref{eq:radialB} and \eqref{eq:np}
\begin{align*}
 \delta A_1
 &=\alpha\dot A_1-\tfrac52\Delta_\gamma\alpha\, A_0
 -(\eth'\alpha)\eth A_0-(\eth\alpha)\eth' A_0
 -4(\eth\alpha)\eth' A_0-4\sigma^+(\eth'\alpha) B_0\\
 &=-\eth'\big[\alpha(\eth A_0+4\sigma^+ B_0)+5(\eth\alpha)A_0\big].
\end{align*}
Again there is no quadrupole. A first metric logarithm at order \(n\) affects angular velocity at \(w^{n+2}\) and normal rotation at \(w^{n+1}\), too late for order \(n-3\). The radial equations give the same conclusion for \(F,X,A\). Even for \(\hat\Psi_0=O(w^{-1})\), radial integration gives at most logarithmic growth in the other divided slots, so \(D\) is also cut independent. Integrate along the family of cuts. Time reversal proves the past assertion.
\end{proof}

For a Lorentz change \(\Lambda(1,\omega')=c(1,\omega),\ \Lambda m'=\e^{\ii\vartheta}m\bmod (1,\omega)\), common zero-cut rays have \(r=cr'\), \(l'=cl\) by affinity and trace normalization. Both dyads are screen parallel. Thus the first present coefficient among \(D,d_0,d_1,d_2\) transforms by the respective multiplier
\begin{equation}\label{eq:boost}
             c^{-2}\e^{2\ii\vartheta},\quad
             c^{-3}\e^{2\ii\vartheta},\quad
             c^{-4}\e^{2\ii\vartheta},\quad
             c^{-5}\e^{2\ii\vartheta}
\end{equation}
respectively, with evaluation at \(\omega\). For \(d_0=0\),
\begin{equation}\label{eq:logshift}
 A'_1=c^{-4}\e^{2\ii\vartheta}(A_1+d_1\log c).
\end{equation}
Vanishing of degree two at weight \(-4\), or degrees two and three at weight \(-5\), is invariant. Indeed degree-two test sections are contractions of constant self-dual Weyl tensors with \(L\wedge m\) twice, \(L=(1,\omega)\), by rotation equivariance and dimension. Multiplication by components of \(L\) spans degree three as well. The area factor \(\dd\omega=c^{-2}\dd\omega'\) and two factors \(c\) on tests give weight \(-4\), the extra linear factor giving \(-5\).

\section{Homogeneous curvature on the forward cone}\label{sec:homogeneous}

The two ends of the forward cone determine different parts of the same homogeneous solution. At \(Y=0\) the Kerr estimate selects a radial branch, while the conserved datum at \(\scri^+\) fixes its normalization. In flat outgoing coordinates put
\[
 y=\frac{t+r}{2r}=1+\frac{u_0}{2r},\qquad X_y=y\p_y,\qquad
 \lambda_\ell=(\ell-1)(\ell+2),\quad K_\ell=\ell(\ell+1)-6.
\]
For \(\Psi_j=r^{p-4}V_j(y,\omega)\), the flat equations \eqref{eq:flatB} give
\begin{equation}\label{eq:V}
 (1-y)V_{j+1}'+(p-j)V_{j+1}=\eth' V_j,\qquad
 (X_y+3-p-j)V_j=2\eth V_{j+1}.
\end{equation}
Eliminating \(V_1\) on degree \(\ell\) gives
\begin{equation}\label{eq:Jacobi}
 L_p V_0=0,\quad
 L_p=y(1-y)\p_y^2+[4-p+(2p-4)y]\p_y+\lambda_\ell+p(3-p).
\end{equation}
These equations also hold at the highest logarithmic degree. For \(-1<\Re p\le1\), the branch decaying at \(y=\infty\) and equal to one at \(y=1\) is
\begin{equation}\label{eq:Fforward}
 T_{p\ell}(y)=\frac{\Gamma(\ell+p)\Gamma(\ell+3)}
 {\Gamma(2\ell+2)\Gamma(1+p)}
 y^{p-\ell-2}\,{}_2F_1(\ell+2-p,\ell-1;2\ell+2;1/y).
\end{equation}
Indeed substitution gives the equation, the beta integral gives the value at one and the other exponent at infinity is \(\ell-1+p\).

\begin{lemma}\label[lemma]{lem:masslimit}
The degree \(-3\) curvature is the final mass curvature without logarithms. No degrees of real part in \((-4,-3)\) occur. If \(r^4\Psi_0=D+o(1)\), the entire contribution of real degree \(-4\) to the extreme components is
\begin{equation}\label{eq:coeff04}
 V_{0,\ell}=D_\ell T_{0\ell},\qquad
 V_{4,\ell}=\frac{X_y(X_y+1)(X_y+2)(X_y+3)}{16E_\ell}V_{0,\ell}.
\end{equation}
If \(J_2=0\) and the spatial orders are integral, then for \(\uB\asymp T\to\infty,\ 0\le W=T/r\le c\),
\begin{equation}\label{eq:masslimit}
 (T^{-1}\hat\Psi_1,\hat\Psi_2+M,T\hat\Psi_3,T^2\hat\Psi_4)=O(T^{-\delta}),
\end{equation}
including coefficients and conormal remainders through each fixed order of \cref{lem:affreg}, with \(\delta>0\) possibly decreasing.
\end{lemma}

\begin{proof}
Subtract the first Kerr curvature in Cartesian components. Until metric order two the vacuum trace and divergence equations are flat, and each remaining coefficient has weight \(Y^{2+\epsilon_K}\) by \eqref{eq:Kbound}. At \(u_0=T\) a term \(r^p V_0(y)\) of \(r^4\Psi_0\) has coefficient \(W^{-p}V_0(1+W/2)\) at \(T^p\), also at top log degree. The optical adjustment is \(O(T^{-1})\) in scaled variables on compact \(y\)-intervals. Thus \cref{lem:affreg} and \eqref{eq:incoming-extr} bound this coefficient up to logarithms at \(W=0\), giving \(V_0(1)=0\) for \(\Re p>0\).

Now \eqref{eq:Fforward} forces \(V_0=0\). If \(V_0,\ldots,V_j\) vanish, \eqref{eq:V} gives \(V_{j+1}=(y-1)^{p-j}F\) with \(\eth F=0\). For \(j=0,1\) the weight at infinity excludes this power whenever \(\Re p>-1\), and for \(j=2,3\) the raising operator is injective. Descending in log degree proves the first assertion.

We describe the subtraction at the next order also for use below. Each metric coefficient \(h_\alpha\) of order \(1\le\Re\alpha<2\) after Kerr subtraction has zero linearized curvature. Hence \(h_\alpha=\lie_Z\eta\), where \(\p_\mu\p_\nu Z^\lambda=\Gamma^\lambda_{\mu\nu}[h_\alpha]\). Indeed the symbols are closed in the first lower index and symmetric in the two. At fixed time they are \(O(r^{1+\epsilon_K-\Re\alpha})\) up to logarithms near the axis, so closedness extends across it by integration on shrinking cylinders. Two spatial integrations from the axis with zero initial jets give the primitives (closedness supplies the time derivatives), preserving homogeneity and logarithms with bound \(\Ob(r^{1-\Re\alpha}Y^{2+\epsilon_K})\) up to logs.

Through order two the pullback of Kerr by the order-one field thus has identical first metric and curvature terms. Subtracting its curvature cancels all products in the trace and divergence equations and preserves the center bound. The subtractions at order two are invisible in both extreme slots. Indeed every single slot variation of a principal mass contraction vanishes by type D, which also accounts for the Kerr frame, optical change and orthonormalization. The \(W^0\) coefficient of \(r^4\Psi_0\) is \(D\), independent of \(T\). At \(\Re p=0\) only \(p=0\) without a logarithm can therefore have nonzero boundary value. The same descent and \eqref{eq:V} prove \eqref{eq:coeff04}.

Finally the components of \(T\) times the scaled divided curvature are \(T^{j-2}\hat\Psi_j\). For \(J_2=0\) their expansion norms are bounded by \eqref{eq:incoming-extr} and \eqref{eq:Bianchi} since division by \(W\) leaves no pole. On \(W>0\) the joint expansion gives error \(O(T^{-c_1}W^{-c_2})\) with \(c_1>0\) at fixed differentiated order. To estimate coefficients through order \(k\), expand one order farther at \(W=T^{-\zeta}s,\ 1\le s\le2\). Linear independence of \(s^b(\log s)^i\) bounds each coefficient at cost \(T^{\zeta b}(1+\log T)^C\). For small \(\zeta>0\) both the joint error and the higher remainder retain a power gain. Below this interval use the expansion, above it the joint bound. Conormal derivatives preserve the weights and each ordinary derivative costs at most one extra \(W^{-1}\). This proves \eqref{eq:masslimit}.
\end{proof}

\begin{proposition}\label[proposition]{prop:nonpeel}
For \(r^4\Psi_0=D+o(1)\) with conserved \(D\), the news coefficient at \(q=4\) is \eqref{eq:Nfour} and the narrow-cone leading term of \(U\) is \((16/5)Y^4D_2\). If instead the first terms are \(r^p D_p\) with common \(-1<\Re p<0\) and no logs, each gives \(\uB^{p-3}\rr_p\) in \(R\) and \(2\uB^{p-2}\rr_p/(2-p)\) in \(N\), where
\begin{equation}\label{eq:oscR}
 (\rr_p)_\ell=
 \frac{2^{-1-p}\Gamma(3-p)\Gamma(\ell+p)\Gamma(\ell+3)}
      {E_\ell\Gamma(1+p)\Gamma(\ell+2-p)\Gamma(\ell-1)}(D_p)_\ell .
\end{equation}
The corresponding term of \(U\) is \(2^{4-p}(1+p)u_0^pY^4(D_p)_2/5\). In both cases the error at large \(r\) is
\begin{equation}\label{eq:smallY4}
 O_{\mathrm b}\left(u_0^{\Re p}(Y^5+Y^4/r)+r^{\Re p-\delta}Y^{2+\epsilon_K}\right)
\end{equation}
with \(p=0\) in the first case. Radiation errors gain a power with angular and logarithmic time derivatives.
\end{proposition}

\begin{proof}
Through metric order \(2-\Re p<3\) all products beyond Kerr involve the mass curvature and a metric term of order at most \(1-\Re p<2\). The preceding Lie derivatives remove them. Two frame changes have order at least three and a single change contributes zero. Thus the same uniqueness argument applies through \(p\), now taking the limit after multiplication by \(W^p\), and \(V_{0,\ell}=(D_p)_\ell T_{p\ell}\).

By \eqref{eq:V} the operator taking \(V_0\) to \(V_4\) is \(\prod_{i=0}^3(X_y+i-p)/(16E_\ell)\). The hypergeometric connection formula gives the coefficient of \((y-1)^{1+p}\) in \eqref{eq:Fforward} as
\[
 \frac{\Gamma(-1-p)\Gamma(\ell+p)\Gamma(\ell+3)}
 {\Gamma(1+p)\Gamma(\ell+2-p)\Gamma(\ell-1)} .
\]
Applying the operator with \(y-1=u_0/(2r)\) gives \eqref{eq:oscR}. At zero the singular term is \(\lambda_\ell(y-1)\log(y-1)\) by \eqref{eq:Jacobi}, giving \(4D_\ell/(\ell(\ell+1))\) in \(R\) at order \(\uB^{-3}\). These are coefficients of the joint expansion at \(W=0\) by \eqref{eq:NU}, so the remainder gains a power there. Integration of \(\dot N=-2R\) from infinity gives the news.

At the center the first power is \(Y^{\ell+2-p}\). After multiplication by \(r^p\) only \(\ell=2\) contributes at \(Y^4\). Euler's integral bounds differentiated terms by a polynomial in \(\ell\) times \(y^{-\ell}(1-1/y)^{-\ell-C}\) up to fixed powers, summable in a narrower cone. The frame rotation is smooth in \(r^3\Riem\), of weight \(Y^{2+\epsilon_K}\) relative to Kerr and of order at least one on the open face by \cref{lem:masslimit}. The one-slot cancellation and the joint remainder in \eqref{eq:Kbound} give \eqref{eq:smallY4}.
\end{proof}

\section{An equation for the extreme component}\label{sec:equation}

We now assume integral spatial orders, \(J_2=0\) and no order-two logarithm. To separate the radiative component from the nonzero final mass we rotate the first null direction, leaving the second free.

\subsection{Elimination of the connection terms}\label{sec:connection}

Under \(o\mapsto o+z\iota\) at fixed \(\iota\), \(l\mapsto l+\bar z m+z\bar m+|z|^2n\) and \(m\mapsto m+zn\). Choose the small root making \(\Psi_1^\qq=0\), so that
\begin{equation}\label{eq:Q}
 \Psi_1+3z\Psi_2+3z^2\Psi_3+z^3\Psi_4=0,
\end{equation}
and in this frame
\begin{equation}\label{eq:Q0}
 \Psi_0^{\qq}=\Psi_0+4z\Psi_1+6z^2\Psi_2+4z^3\Psi_3+z^4\Psi_4.
\end{equation}
On divided components \eqref{eq:masslimit} gives a unique small root \(z/T=O(T^{-\delta})\) in the scaled frame. At small \(Y\) we orthonormalize the regular Kerr frame smoothly, with identity correction on Kerr. There \(|\Psi_2^K|=M/|r-\ii a\cos\vartheta|^3\) and the curvature error is \(\Ob(r^{-3}Y^{2+\epsilon_K})\). Between these regions \cref{lem:masslimit} again gives the root. The rotations correspond under \eqref{eq:nullframe}.

\begin{lemma}\label[lemma]{lem:exactT}
Write \(\Phi=\Psi_0^\qq,\ P_*=\Psi_2^\qq\) in the rotated frame. For physical curvature set \(\varpi=1\), for divided conformal curvature \(\varpi=w\). Then
\begin{align}
 0={}&\big(l-3a_l+\bar a_l+\bar b_m+b_{\bar m}-l\log P_*\big)
                      (n-4a_n+c_m)\Phi \nonumber\\
 &-\big(m-3a_m-\bar a_m+b_n+\bar c_l-m\log P_*\big)
                      (\bar m-4a_{\bar m}+c_l)\Phi-3\varpi P_*\Phi .
 \label{eq:exactT}
\end{align}
The logarithmic derivatives mean quotients, with no choice of branch.
\end{lemma}

\begin{proof}
Since \(\Psi_1^{\qq}=0\), the \(j=0\) equations of \eqref{eq:Bianchi} give
\[
 -3P_* b_l=(\bar m-4a_{\bar m}+c_l)\Phi,\qquad
 -3P_* b_m=(n-4a_n+c_m)\Phi .
\]
The \(\iota\)-component of the curvature acting on \(o\) is \(l b_m-m b_l+2(a_m b_l-a_l b_m)-b_{[l,m]}\). Expanding the bracket gives
\[
 (l-3a_l+\bar a_l+\bar b_m+b_{\bar m})b_m-
 (m-3a_m-\bar a_m+b_n+\bar c_l)b_l.
\]
This is \(g(\Riem(l,m)l,m)=-\varpi\Phi\) since traces drop out. Substitution proves \eqref{eq:exactT}.
\end{proof}

\subsection{The operator near null infinity}

Use the affine chart for \(\uB/r<c\), the original chart with \(\uB=u_0\) for \(\uB/r>2c\), and \(w=1/r\) throughout. On the overlap both the scaled displacement and the physical tetrad change are \(\Ob(T^{-1})\). Interpolate the displacement and, after round parallel transport, the Lorentz logarithm before solving \eqref{eq:Q}. Put
\[
 \phi=\hat\Psi_0^{\qq}=r^5\Psi_0^{\qq},\qquad
 \tau=\log \uB,\qquad \xi=\uB w/2 .
\]
Twice the conformal operator \eqref{eq:exactT} at flat metric and \(P_*=-M\) is
\begin{equation}\label{eq:Pflat}
 \mathcal P=-2\p_\uB\p_w-w^2\p_w^2-6w\p_w+\Kop
     =-\p_\tau\p_\xi-\xi(1+\xi)\p_\xi^2-(1+6\xi)\p_\xi+\Kop,
 \qquad \Kop_\ell=K_\ell,
\end{equation}
since \(l=-\p_w,\ n=\p_\uB+w^2\p_w/2,\ a_n=-w/2\) and \(-4-2\eth\eth'=\Kop\) on spin two.

Let \(j=0,1,2\) be the first allowed log order in \eqref{eq:series}, taking \(j=2\) also for smooth fields. Write \(\mathcal C_j\) for polynomials through degree \(j-1\) in \(W\) (or \(\xi\)) plus \(\Ob(W^{j-\eta})\) for every small \(\eta>0\), with the coefficient and differentiated remainder bounds.

\begin{lemma}\label[lemma]{lem:pert}
On \(\uB\gg1,\ r\ge R_0\gg1\) one has \(\mathcal P\phi=\mathcal E\phi\). For some \(\delta>0\), on \(\xi\ge c/2\) the operator \(\mathcal E\) has order at most two in \(\p_\tau,\xi\p_\xi,\p_\omega\) with \(\Ob(r^{-\delta})\) coefficients. On \(\xi<c/2\) it belongs to
\begin{equation}\label{eq:errorE}
 \uB^{-\delta}\mathcal C_j
 \left\{\p_{\rm tan}^{\le2},\quad \xi\p_\xi\p_{\rm tan}^{\le1},\quad
              \xi^2\p_\xi^2\right\},\qquad
                   \p_{\rm tan}\in\{\p_\tau,\p_\omega\}.
\end{equation}
The log coefficient at order \(j\) in \(\phi\) is unchanged from \eqref{eq:series}.
\end{lemma}

\begin{proof}
On \(\xi\ge c/2\) scale each annulus by \(r\). The metric and frame differ from the flat radial ones by \(\Ob(r^{-\delta})\), and \(r^3\Psi_2^\qq=-M+\Ob(r^{-\delta})\) by \cref{lem:masslimit} with the joint remainder at \(Y=0\). A scaled time derivative costs \(r/\uB\), bounded here. Applying the conformal connection formula to \eqref{eq:exactT} gives the assertion.

In the collar use \((\UB,W)\) and the scaled components \(T^{i-2}\hat\Psi_i\), with \(\varpi=W/T\). The first angular metric log has order \(n\ge j+3\). By \(k'=-|\chi|^2\) and \eqref{eq:radial2} it enters \(k,d,A\) no earlier than \(n,n+1,n+2\), respectively. Thus \(X/W^2,(A-W^2)/W^3\in T^{-1}\mathcal C_j\) by \cref{lem:affreg}. Radial integration of \eqref{eq:Bianchi} using \eqref{eq:masslimit} puts the errors for components \(1,\ldots,4\), hence \(Z=z/T\) and \(P_*+M\), in \(T^{-\delta}\mathcal C_{j+1}\). This proves the log assertion by \eqref{eq:Q0}.

The symbol is rotation independent, being minus half the inverse metric before doubling. The mixed \(\UB,W\) term is exact and the \(WW,Wa\) errors are \(-(A-W^2),O(T^{-1}W^2)\), respectively. For a fixed vector \(V\) the new connection is
\begin{equation}\label{eq:connrot}
 a'_V=a_V+Zc_V,\qquad b'_V=b_V+VZ-2a_V Z-Z^2c_V,\qquad c'_V=c_V .
\end{equation}
Hence \(n'=n\) and \(-4a'_n+c'_{m'}=2W+T^{-\delta}W^2\mathcal C_j\) by \eqref{eq:NUspin}. The inner factors contain no derivative of \(Z\), the outer ones no \(b'_{l'}\). The only transverse derivative of \(\log P_*\) multiplies \(n\), with normal component \(A/2\). Rotated angular vectors have normal components \(O(W^2 Z)\), still \(T^{-\delta}W^2\mathcal C_j\) after angular differentiation. Thus before doubling the \(\p_W\) coefficient is \(-W-2W+T^{-\delta}W^2\mathcal C_j\), from \(l'(A/2)\) and the inner scalar term. Other coefficients require at most one normal derivative of \(Z,P_*\) and two of the metric. Finally \(\p_\UB=\UB^{-1}(\p_\tau+\xi\p_\xi)\) preserves \eqref{eq:errorE}.
\end{proof}

\section{Radiation from logarithms and low modes}\label{sec:energy}

Once \(D=0\), the first logarithm fixes all but finitely many harmonics. The others are traces of a transport equation at \(\scri^+\). Write \(\Pi_\ell\) for projection to degree \(\ell\), reserving \(\Pi\) for the projection in \cref{thm:law}.

\begin{theorem}\label{thm:boundary}
Under the hypotheses of \cref{lem:pert} define \(a_\ell\) in the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For \(j=0\) set \(a_\ell=d_{0,\ell}\).
\item For \(j=1,\ d_0=\Pi_2d_1=0\) set \(a_2=-\tfrac25\Pi_2 A_1\) and \(a_\ell=-2d_{1,\ell}/K_\ell\) for \(\ell\ge3\).
\item For \(j=2,\ d_0=d_1=\Pi_2 A_1=\Pi_2d_2=\Pi_3d_2=0\) set
\begin{equation}\label{eq:lowconstants}
 a_2=-\tfrac{8}{30}\lim_{\uB\to\infty}\Pi_2 A_2^{\qq},\qquad
 a_3=\tfrac{8}{42}\lim_{\uB\to\infty}\Pi_3 A_2^{\qq},\qquad
 a_\ell=\frac{8d_{2,\ell}}{K_\ell(K_\ell-6)}\quad(\ell\ge4).
\end{equation}
Here \(A_i^\qq\) is the nonlogarithmic coefficient at \(w^i\) of \(\phi\) in \eqref{eq:Q0}. The limits exist with power-saving errors.
\end{enumerate}
Then \eqref{eq:Nlaw} holds with \(q=5+j\) and
\begin{equation}\label{eq:fastN}
 \nn_\ell=2(j+2)!\,a_\ell/E_\ell .
\end{equation}
In the narrow cone, writing \(Y=r/\uB\), the leading term of \(U\) is \(\uB^{4-q}Y^4\aaamp\), with \(\aaamp\) as in \eqref{eq:ratio}. For some \(\epsilon'>\delta>0\) the error there is
\begin{equation}\label{eq:Uerr}
 \Ob\left(\uB^{4-q}(Y^5+Y^4/r)+\uB^{4-q-\delta}Y^{6+\epsilon'-q-\delta}\right).
\end{equation}
\end{theorem}

\subsection{The model solutions}\label{sec:model}

The profiles regular at the center are
\begin{equation}\label{eq:Fi}
 F_{0,\ell}(\xi)=\int_0^1
 \frac{v^{\ell-2}(1-v)^{\ell+2}}{(1+\xi-v)^{\ell+3}}\,\dd v,\qquad
 F_{j,\ell}=(-1)^j\xi^j\p_\xi^j F_{0,\ell}\quad(j=1,2).
\end{equation}
Integration by parts gives \(\mathcal P(F_{0,\ell}\,{}_2Y_{\ell m})=0\), and differentiation at fixed \(w\) gives the solutions \(\uB^{-j} F_{j,\ell}\,{}_2Y_{\ell m}\). At zero
\begin{align}
 F_{0,\ell}&=-\log\xi+C_\ell-K_\ell\xi\log\xi+O(\xi),\nonumber\\
 F_{1,\ell}&=1+K_\ell\xi\log\xi+O(\xi),\label{eq:Fzero}\\
 F_{2,\ell}&=1-K_\ell\xi-\tfrac12K_\ell(K_\ell-6)\xi^2\log\xi+O(\xi^2).\nonumber
\end{align}
Indeed \(t^{\ell+2}(\xi+t)^{-\ell-3}\) with \(t=1-v\) differs from \((\xi+t)^{-1}\) by a term of bounded integral. The integral and its conormal derivatives are bounded by \(C(1+\ell)^C(1+|\log\xi|)\) for \(\xi\le1\), and by \(C(1+\ell)^C\xi^{-\ell-3}\) otherwise. Integrating
\(\p_\xi(\xi(1+\xi)^5 F'_{0,\ell})=K_\ell(1+\xi)^4 F_{0,\ell}\)
from zero with flux \(-1\) gives successive coefficients and differentiated remainders with polynomial angular losses. In particular
\begin{equation}\label{eq:lowF}
 F_{1,2}=(1+\xi)^{-5},\qquad
 F_{2,2}=(1+6\xi)(1+\xi)^{-6},\qquad F_{2,3}=(1+\xi)^{-6}.
\end{equation}

Let \(\chi_R(r)\) vanish below \(R_0\) and equal one above \(2R_0\). From \(\chi_R\phi\) subtract the full profiles
\begin{equation}\label{eq:highmodel}
  \uB^{-j}\sum_{\ell\ge j+2} a_\ell F_{j,\ell},
\end{equation}
with harmonics understood. Since \(\log r=\log(\uB/2)-\log\xi\), \eqref{eq:Fzero} and \cref{lem:pert} cancel the first logarithm exactly, leaving \(j+1\) square-integrable radial derivatives near zero.

\subsection{A weighted estimate}

For \(0<b<5\) put
\[
 \|f\|_{X_b^j}^2=
 \sum_{i=0}^{j+1}\int_0^\infty(1+\xi)^{2(b+i)-1}
                      \|\p_\xi^i f\|_{L^2(\sph)}^2\,\dd\xi,
\]
and stop at \(j\) in \(Y_b^j\). Estimates in these norms include commutations by \(\p_\tau,\xi\p_\xi\) and spin rotations, each estimate using finitely many input derivatives. Sobolev embedding on unit logarithmic intervals gives order \((1+\xi)^{-b-i}\) at infinity for derivative \(i\). At zero \(X_b^j\) controls traces through order \(j\).

\begin{lemma}\label[lemma]{lem:weighted}
Suppose \(\mathcal P f=g=O_{Y_b^j}(\uB^{-s})\), \(s<j+1/2,\ s\notin\{1,\ldots,j\}\). Assume finite differentiated initial norms, smoothness at positive \(\xi\), a Taylor expansion through degree \(j\) with \(\Ob(\xi^{j+1-\eta})\) remainder at zero, and decay faster than \(\xi^{-b}\) with conormal derivatives on compact time intervals. Then
\begin{equation}\label{eq:weighted}
 f=\sum_{\substack{2\le\ell\le j+1\\ \ell-1\le i\le j,\ i<s}}
          \uB^{-i} b_{i\ell}F_{i,\ell}+O_{X_b^j}(\uB^{-s}),
\end{equation}
with linear bounds on the constants and remainder.
\end{lemma}

\begin{proof}
For \(\ell\ge j+2\), put \(z=\p_\xi^k(\uB^s f_\ell)\), \(k\ge j\). With primes denoting \(\p_\xi\),
\begin{equation}\label{eq:commuted}
 -\p_\tau z'-\xi(1+\xi)z''+
 [s-k-1-(6+2k)\xi]z'+K_{\ell k}z
       =\p_\xi^k(\uB^s g_\ell),\qquad
 K_{\ell k}=K_\ell-k(k+5).
\end{equation}
Against \(-a_k\bar z'\), \(a_k=\xi^{2(k-j)}(1+\xi)^{2(j+b)}\), the real part of the integrated left side is
\begin{align}
 &\tfrac12\p_\tau\int a_k|z'|^2\,\dd\xi
 +\int a_k\big(j+\tfrac12-s+(k+5-b)\xi\big)|z'|^2\,\dd\xi \nonumber\\
 &\hspace{20mm}+\tfrac12 K_{\ell k}
       \left(\int a'_k|z|^2\,\dd\xi+\left.a_k|z|^2\right|_{\xi=0}\right).
 \label{eq:energy}
\end{align}
At zero \(\xi a_k|z'|^2\to0\) for \(\eta<1/2\). The last line is nonnegative at \(k=j\). At higher orders the finitely many negative terms are controlled at \(k-1\) since \(a'_k\le C_k a_{k-1}(1+\xi)\). Cauchy--Schwarz on the source uses weight \(a_k/(1+\xi)\), available since \(\xi^{k-j}\p_\xi^k\) is a polynomial in \(\xi\p_\xi\) applied to \(\p_\xi^j\).

The positive damping gives by induction a uniform energy bound and a bound for \(\int a_k(1+\xi)|z'|^2\dd\xi\) integrated over unit time intervals. Commuting \(\p_\tau\) and applying Sobolev in time gives the latter pointwise. Hardy's inequality
\[
 \int(1+\xi)^{2d-1}|h|^2\dd\xi
 \le d^{-2}\int(1+\xi)^{2d+1}|h'|^2\dd\xi,\qquad d>0,
\]
recovers lower derivatives from infinity. Summing with angular weights proves the estimate for these modes.

For \(2\le\ell\le j+1\), put \(m_0=\ell-1,\ \zeta=\p_\xi^{m_0}f_\ell\). Since \(K_{\ell,m_0-1}=0\), in \(\lambda=\xi/(1+\xi)\) the field \(Z=(1+\xi)^{2\ell+2}\zeta\) satisfies
\begin{equation}\label{eq:lowtransport}
 (\p_\tau+\lambda\p_\lambda+m_0) Z
    =-(1+\xi)^{2\ell+2}\p_\xi^{m_0-1}g_\ell=:G .
\end{equation}
On \([0,1/2]\) the equation for \(\p_\lambda^{j+1-m_0} Z\) has damping \(j+1\). Pullback by \(\lambda\mapsto\e^{-t}\lambda\) costs at most \(\e^{t/2}\) on \(L^2\), yielding the bound for \(s<j+1/2\), also after commuting \(\lambda\p_\lambda\). The traces \(z_i=\p_\lambda^{i-m_0}Z|_0,\ m_0\le i\le j\), obey \((\p_\tau+i)z_i=\p_\lambda^{i-m_0}G|_0=O(\uB^{-s})\) by the trace inequality. For integer \(i<s\) the \(\e^{-i\tau}\) coefficient is
\begin{equation}\label{eq:transportconstant}
 \e^{i\tau_0}z_i(\tau_0)
   +\int_{\tau_0}^\infty \e^{it}\p_\lambda^{i-m_0}G(t,0)\,\dd t,
\end{equation}
and for \(i>s\) forward integration suffices. Taylor integration leaves error \(O(\uB^{-s})\) after subtracting the resulting multiples of \(\e^{-i\tau}\lambda^{i-m_0}\), precisely the images of \(\uB^{-i}F_{i,\ell}\) by \eqref{eq:lowF}.

For \(\xi\ge1\) characteristics reach \(1\) backwards in at most \(\log 2\). After subtraction the trace contributes \(O(\uB^{-s}(1+\xi)^{-2\ell-2})\) to \(\zeta\). For \(\uB^s\xi^{b+m_0}\zeta\) the integral kernel acting on \(\uB^s x^{b+m_0-1}\p_x^{m_0-1}g_\ell\) against \(\dd x/x\) is bounded by \(C(x/\xi)^{\ell+3-b}\), \(1\le x\le\xi\). Since \(\ell+3>b\), convolution in \(\log\xi\) gives the \(L^2\) bound, using one time derivative for the supremum on the characteristic interval and initial norms on the first interval. Equation \eqref{eq:lowtransport} supplies conormal derivatives and Hardy recovers \(f_\ell\) from infinity.
\end{proof}

\subsection{Recovery of the news and the low modes}

Let \(A^\qq\) be the constant term of \(\phi\) at \(w=0\) after removal of \(d_0\log r\).

\begin{lemma}\label[lemma]{lem:shear}
Write \(\sigma^+_*=\sigma^+-\sigma^+_\infty\). If \(\p_\uB^2 A^\qq=\Ob(\uB^{-s-2})\) for \(s>-2\), then \(\sigma^+_*=\Ob(\uB^{-s-2})\) and
\begin{equation}\label{eq:recover}
 \eth^4\bar\sigma^+_*=-\p_\uB^2 A^\qq+\Ob(\uB^{-s-2-\delta})
\end{equation}
for some \(\delta>0\). If \(d_0=0\) and \(A^\qq=O_{\mathrm b}(\uB^{-s})\) for \(s>0\), then
\begin{equation}\label{eq:Qnp}
 \lim_{\uB\to\infty}\Pi_2 A_1^\qq=\Pi_2 A_1 .
\end{equation}
\end{lemma}

\begin{proof}
Starting with \(\sigma^+_*=\Ob(\uB^{-\beta})\), \(\beta>0\), from \cref{prop:H}, integrate \eqref{eq:boundarysystem} with \(Q=-\eth\dot{\bar\sigma^+},\ R=-\ddot{\bar\sigma^+},\ P\to-M\). This gives
\[
 P=-M-\eth^2\bar\sigma^+_*+\Ob(\uB^{-1-\beta}),\qquad
 \dot B_0=\Ob(\uB^{-\beta}),\qquad B_0=\Ob(\uB^{(1-\beta)_++\eta})
\]
for every small \(\eta>0\). Since \(z/\uB,\uB Q,\uB^2R=o(1)\), \eqref{eq:Q} gives the same bound for \(z\) as for \(B_0\) and \(\dot z=\Ob(\uB^{-\beta+\eta})\). Thus two time derivatives of the correction in \eqref{eq:Q0} have order \(-\min(2\beta,1+\beta)+\eta\). Differentiating \eqref{eq:boundarysystem} yields
\[
 \p_\uB^2 A^\qq=-\eth^4\bar\sigma^+_*+
          \Ob(\uB^{-\min(2\beta,1+\beta)+\eta}).
\]
Inverting \(\eth^4\) improves \(\beta\) to \(\min(s+2,2\beta-\eta,1+\beta-\eta)\). Iteration and one final substitution prove \eqref{eq:recover}.

In the second case \(B_0,z\) converge smoothly in angle, with \(B_0=-3Pz,\ A_0=6Pz^2,\ P=-M\) at the limit. In the radial derivative of \eqref{eq:Q0} the \(z'\) terms cancel by \eqref{eq:Q}, so \eqref{eq:radialB} gives
\[
 \lim(A_1^\qq-A_1)
 =-4z\eth' A_0-6z^2\eth' B_0-4z^3\eth' P
 =-10\eth'(Pz^3).
\]
This has no quadrupole. The same identity on a Kerr cut with \(Q=R=\phi=0\) allows angular dependence of \(P\) and gives vanishing Kerr Newman--Penrose quadrupole.
\end{proof}

\begin{proof}[Proof of \cref{thm:boundary}]
Let \(f\) be \(\chi_R\phi\) minus \eqref{eq:highmodel}. We increase \(s\) at fixed \(b+s=2+\epsilon'\), \(0<\epsilon'<\min(\epsilon_K,1/4)\). Initially \(s=-2\) and \(f=O_{X_b^j}(\uB^2)\). Indeed on bounded \(\xi\), \cref{lem:affreg} and log subtraction bound derivative \(j+1\) by \(C\uB^2\xi^{-\eta}\) near zero. For large \(\xi\), \eqref{eq:Kbound} and vanishing of the Kerr extreme component give \(\phi=\Ob(r^2Y^{2+\epsilon_K})=\Ob(\uB^2\xi^{-4-\epsilon_K})\), while the profiles decay at least as \(\xi^{-5}\).

If \(f=O_{X_b^j}(\uB^{-s})\), \(s\le j\), then for small \(\gamma>0,\ b>\gamma\),
\begin{equation}\label{eq:gain}
              \mathcal P f= O_{Y_{b-\gamma}^j}(\uB^{-s-\gamma}).
\end{equation}
On \(\xi\ge c/2\) use \cref{lem:pert} with \(r^{-\gamma}=(2\xi/\uB)^\gamma\). The cutoff commutator is \(\Ob(\uB^{-2-\epsilon_K})\) at \(\xi\asymp\uB\). Near zero all operators in \eqref{eq:errorE} are conormal. After \(j\) differentiations the worst coefficient is \(O(\xi^{-\eta})\) multiplying a bounded conormal derivative of \(f\) by \(X_b^j\), also for \(j=0\). On the profiles the same calculation costs additional integrable logarithms by \eqref{eq:Fzero} with prefactor \(\uB^{-j}\).

Iterate \cref{lem:weighted} in small steps avoiding \(s=1,2\). For \(j=0\) this reaches positive \(s\). Otherwise just below one the trace gives \(A^\qq=\Ob(\uB^{-s})\). Crossing one produces \(\uB^{-1}b_{12}F_{1,2}\) with
\[
 -5 b_{12}=\lim \uB\,\p_\xi(\chi_R\phi)_2|_{\xi=0}
          =2\lim\Pi_2 A_1^\qq=2\Pi_2 A_1 ,
\]
by \eqref{eq:lowF} and \cref{lem:shear}. There is no quadrupole log at this order. For \(j=2\) this term vanishes, so we can cross two. The next traces satisfy
\[
 \lim \uB^2\p_\xi^2(\chi_R\phi)_\ell|_{\xi=0}
       =8\lim\Pi_\ell A_2^\qq,\qquad \ell=2,3.
\]
The second derivatives of \(F_{2,2},F_{2,3}\) at zero are \(-30,42\), giving the limits \eqref{eq:lowconstants} with power errors. Thus for \(0<\delta<\epsilon'\) sufficiently small
\begin{equation}\label{eq:profile}
 \chi_R\phi=\uB^{-j}\sum_{\ell\ge2} a_\ell F_{j,\ell}
            +O_{X_{2+\epsilon'-j-\delta}^j}(\uB^{-j-\delta}).
\end{equation}

The finite part of the main term is \(a_\ell(C_\ell-\log(\uB/2))\) for \(j=0\) and \(\uB^{-j}a_\ell\) otherwise. Two time derivatives and \cref{lem:shear} give coefficient \(-(j+1)!\,a_\ell/E_\ell\) in \(\bar\sigma^+_*\) at \(\uB^{-2-j}\), proving \eqref{eq:fastN} and \eqref{eq:Nlaw}. At infinity the coefficients of \(\xi^{-5}\) in \(F_{j,2}\) are \(1/5,1,6\), with all higher modes \(O(\xi^{-6})\) in smooth angular norms. Substituting \(\xi=1/(2Y)\) and \(U=(1+a^2/r^2)^2\phi/r\) in \eqref{eq:profile} gives \eqref{eq:ratio} and \eqref{eq:Uerr}.
\end{proof}

\begin{remark}\label[remark]{rem:difference}
For differences add the expansion norms of \eqref{eq:finite} with weights \(31/4,35/4\) for metric and second form in \cref{lem:near}, allowing constants to depend on bounds there \cite[Remark~5.22]{Hintz}. These are finite-order bounds on the variable part for a fixed end and follow from \cref{prop:expansion} for incoming waves. The \(WW\) term loses two powers before optical integration, which recovers one. Angles and the angular metric lose at most one in total. Thus \cref{lem:affreg} gives angular remainder \(\Ob(W^{6-\eta})\) and \eqref{eq:incoming-extr} leaves \(\Ob(W^{3-\eta})\), sufficient at \(j=2\).

For data differing by \(h\) in sufficiently many such norms with common allowed log orders and vanishing projections, the coefficient and remainder estimates through \eqref{eq:profile} hold for differences with factor \(Ch\), identifying charts by coordinates. Indeed the integrated affine equations give one difference factor in each product. The interpolation in \cref{lem:masslimit} applies after subtracting the respective masses and dividing by \(h\), and \eqref{eq:Q} is uniformly nonsingular in scaled variables. In \eqref{eq:gain} the extra source \((\mathcal E'-\mathcal E)\chi_R\phi\) uses the single solution bound at the same step and the difference of \eqref{eq:errorE}, as do the cutoff terms. Equations \eqref{eq:transportconstant} and \eqref{eq:Qnp} determine the constants, and the iteration of \eqref{eq:recover} applies with identical exponents to differences. At bounded times only smooth operations and finite integrations occur. This also proves the linearized estimates.
\end{remark}

\section{Transmission to bounded radii and the event horizon}\label{sec:horizon}

A stationary inverse carries the quadrupole from the narrow cone to bounded radius. On modes where the stationary solution vanishes at \(r_+\), a radial identity extracts the next term directly at the horizon.

\subsection{The two Kerr operators}\label{sec:bothspin}

Relative to Boyer--Lindquist \(t=t_{\BL},\phi\) set \(V=t+r_*,\ \phip=\phi+\Lambda\), where \(r_*'=\Kr/\Delta,\ \Lambda'=a/\Delta,\ \Lambda(\infty)=0\), matching constants through \(r_+\) in regular coordinates. Write \(\rho=r-\ii a\cos\vartheta,\ \Sigma=|\rho|^2\). The Kinnersley frame is
\begin{equation}\label{eq:kin}
 l_{\kin}=\frac{\Kr\p_t+\Delta\p_r+a\p_\phi}{\Delta},\quad
 n_{\kin}=\frac{\Kr\p_t-\Delta\p_r+a\p_\phi}{2\Sigma},\quad
 m_{\kin}=\frac{\ii a\sin\vartheta\,\p_t+\p_\vartheta+
                      \ii\csc\vartheta\,\p_\phi}{\sqrt2\,\bar\rho}.
\end{equation}
We use smooth local angular frames at the poles. On Kerr \(\Psi_2=-M/\rho^3\). Orthonormalize \((\Delta l_{\kin}/\Kr,\Kr n_{\kin}/\Delta,m_{\kin})\) as in \cref{sec:connection}. Apply \eqref{eq:Q} separately to this frame and its spin interchange to kill \(\Psi_1\) and \(\Psi_3\), respectively, and put
\begin{equation}\label{eq:UW}
 U=\Kr^2\Psi_0^\qq,\qquad \Wm=\frac{\rho^4}{\Kr^2}\Psi_4^\qq,\qquad Z=\Delta^2 \Wm .
\end{equation}

After conjugation as in \eqref{eq:UW}, \eqref{eq:exactT} for \(U,\Wm\) has Kerr operators, up to nonvanishing factors,
\begin{align}
 \cT_+&=\Ls_++C_+\p_V-a^2\sin^2\vartheta\,\p_V^2,\qquad
 \cT_-=\Ls_-+C_-\p_V+a^2\sin^2\vartheta\,\p_V^2,\label{eq:Tpm}\\
 \Ls_+&=-\Delta\p_r^2+(\Delta'-2a\p_{\phip})\p_r+\mathcal L_+,\qquad
 C_+=-2\Kr\p_r-2a\p_{\phip}+6r+4\ii a\cos\vartheta,\nonumber\\
 \Ls_-&=\Delta\p_r^2+(3\Delta'+2a\p_{\phip})\p_r-\mathcal L_-,\qquad
 C_-=2\Kr\p_r+2a\p_{\phip}+10r+4\ii a\cos\vartheta.\nonumber
\end{align}
On spin \(\pm2\) harmonics \(\mathcal L_\pm\) have eigenvalues \(\lambda_\ell=K_\ell+4,K_\ell\), respectively. Indeed \(l\log P_*=-3b_{\bar m},\ m\log P_*=-3b_n\) by principal-frame Bianchi, giving \cite[Sec.~5.1]{MilletGeom} with the Weyl sign for our signature. The regular formulas are \cite[(3)]{Millet}, with overall sign reversed for spin \(-2\). Equivalently \((t,\phi)\mapsto(-t,-\phi)\) sends
\[
 (\Delta l_{\kin},\Delta^{-1}n_{\kin},m_{\kin})
 \quad\text{to}\quad
 (-2\Sigma n_{\kin},-l_{\kin}/(2\Sigma),(\rho/\bar\rho)\bar m_{\kin}).
\]
The new first extreme is \(4Z\), yielding \(\cT_-\) upon returning to \(V,\phip\) and conjugating by \(\Delta^2\). On \(\ell=2\), substitution of a monic polynomial in \(\Ls_+p=0\) gives \eqref{eq:poly}.

On \(r_+-\epsilon_1\le r\ll V\), \(\epsilon_1>0\) small, put \(Y_V=r/V\). Then
\begin{equation}\label{eq:pertT}
        (\Ls_++B_V)U=0,\qquad
 B_V=\cT_+-\Ls_++
            O_{\mathrm b}(Y_V^{2+\epsilon_K})\dif^2_{\mathrm b}.
\end{equation}
Here \(\dif_{\mathrm b}\) uses \(V\p_V,r\p_r,\p_\omega\), with ordinary spatial derivatives on compact sets, so \(B_V\in\Ob(Y_V)\dif_{\mathrm b}^2\). For either spin the correction to \(\cT_\pm\) lies in
\begin{equation}\label{eq:extr}
               \Ob(Y_V^{2+\epsilon_K})\dif_{\mathrm b}^2 .
\end{equation}
Indeed scaling lengths by \(r\), \eqref{eq:Kbound} bounds the errors of the connection, rotation, \(r^3P_*\) and its reciprocal by the stated weight. Both conjugating factors have bounded logarithmic derivatives in these units and the regular frame requires no division by \(\Delta\) at the horizon.

\subsection{The stationary inverse}\label{sec:inverse}

The space \(\mathfrak H_b^k\) consists of sections in ordinary \(H^k\) across the horizon, extendible at the inner wall, with \(r^{-b}f\in H_{\mathrm b}^k(\dd r\,\dd\omega/r)\) at infinity. For smooth sections cut off at large radius the two estimates we need are
\begin{equation}\label{eq:static}
 \|f\|_{\mathfrak H_b^k}\le C_k\|\Ls_\pm f\|_{\mathfrak H_b^k},\qquad
 \begin{cases}
 -1<b<4,\ k\ge3 & (+),\\
 -1<b<0,\ k\ge6 & (-).
 \end{cases}
\end{equation}
These follow from \cite[Definition~6.24 and Proposition~7.1]{Millet} at zero frequency. The scattering density gives \(l=-b-3/2\), so \(k+l>-9/2\) for spin \(+2\) and \(k+l>7/2\) for spin \(-2\). The graph norm of \(W_0^{k,l}\) uses the same weight on both sides. The angular change at infinity has bounded symbol derivatives.

\begin{proposition}\label[proposition]{prop:static}
For \cref{prop:nonpeel,thm:boundary}, \eqref{eq:Ulaw} holds with the stated derivatives. For complex powers take \(q=4-p\) termwise and \(\Re q\) in the error.
\end{proposition}

\begin{proof}
For common \(Q_0=\Re q\) set \(E=U-\sum_{q,m}V^{-q}\aaamp_{q,m}p_m\,{}_2Y_{2m}\). Since \(u_0=V-2r_*+O(1)\) and the angle change is \(O(r^{-1})\), \eqref{eq:smallY4} and \eqref{eq:Uerr} give with symbol derivatives
\begin{equation}\label{eq:Vbound}
 |E|\lesssim V^{4-Q_0}(Y_V^5+Y_V^4/r)+
              V^{4-Q_0-\gamma}Y_V^{6+\epsilon'-Q_0-\gamma},
\end{equation}
where \(0<\gamma<\epsilon'\) after reducing exponents. Here \(p_m-r^4=O(r^3)\) and \eqref{eq:Kbound} covers bounded radii since the last term there has time order \(-2-\epsilon'\).

Cut off at \(r_c=V^{\beta_*}\), \(\beta_*<1\) close to one. For \(W_c=\chi_c E\), \(\chi_c=\chi(r/r_c)\) equal to one below \(r_c\) and zero above \(2r_c\),
\[
 \Ls_+ W_c=-B_V W_c+G_c,\qquad
 G_c=[\Ls_++B_V,\chi_c]E-\chi_c B_V(U-E).
\]
Set \(b_i=4-\omega-i,\ J=\lceil Q_0\rceil-2\) for small \(\omega>0\). Write \(L_i(f;k)=\sum_{h=0}^k\|(V\p_V)^h f\|_{\mathfrak H_{b_i}^{k+3-h}}\) and \(L_i(k)=L_i(W_c;k)\). For \(i<J\), \(b_i\in(-1,4)\), so commuting time derivatives through \eqref{eq:static} and using \(B_V\in\Ob(r/V)\dif_{\mathrm b}^2\) gives
\begin{equation}\label{eq:iterstatic}
 L_i(k)\le C_k\big(L_i(G_c;k)+V^{-1}L_{i+1}(k+2)\big).
\end{equation}

On the cutoff annulus \(V^{-i}r^{-b_i}\) times \eqref{eq:Vbound} is bounded by a constant times
\[
 V^{-Q_0+\omega}Y_V^{i+\omega}(Y_V+r^{-1})
 +V^{-Q_0-\gamma+\omega}Y_V^{2+\epsilon'-Q_0-\gamma+i+\omega}.
\]
Both terms gain a power over \(V^{-Q_0}\) if \(1-\beta_*\) is small compared with \(\gamma\) and \(\omega\) small compared with \(1-\beta_*\). The first with \(r^{-1}\) omitted bounds the weighted second source on the whole support. At \(i=J\ge2\) the last exponent of \(Y_V\) is \(\lceil Q_0\rceil-Q_0+\epsilon'-\gamma+\omega>0\), so the same gain holds throughout for \(V^{-J}L_J(k+2J)\), absorbing the logarithmic volume. Iterating \eqref{eq:iterstatic} and embedding proves the result.
\end{proof}

\subsection{The event horizon}\label{sec:outerh}

\begin{lemma}\label[lemma]{lem:actualH}
At late times the event horizon is \(r=r_++f(V,\vartheta,\phip)\) with \(f=\Ob(V^{-2-\epsilon_K})\). For \(k_H V=1\) the angular velocity is \(\Omega_H\p_\phip+\Ob(V^{-2-\epsilon_K})\). Under \cref{prop:static},
\begin{equation}\label{eq:realH}
 H=\frac{U(V,r_+,\vartheta,\phip)}{4\Kr_+^2}
                  +\Ob(V^{-\Re q-1-\delta}).
\end{equation}
\end{lemma}

\begin{proof}
The stability exterior embeds in the full development by the first-exit argument of \cite[Sec.~16.2.2]{CollapseVI}. Its inner wall is outflow and spatial speeds are bounded on bounded spacelike time intervals, so backward causal curves reach the initial slice. In the optical collar \(\uB\) runs to infinity and transverse affine lengths diverge as \(1/w\), giving complete \(\scri^+\).

Since \(g_K^{Vr}=\Kr_+/\Sigma\) at \(r_+\), solving \(g^{-1}(\dd r-\dd f,\dd r-\dd f)=0\) near zero gives
\begin{equation}\label{eq:HJ}
 (\p_V+\Omega_H\p_\phip-\kappa_H)f
   =G(V,\vartheta,\phip,f,D_\gamma f),\qquad
 \kappa_H=d_*/\Kr_+>0,
\end{equation}
where \(G\) is smooth with constant and linear terms \(\Ob(V^{-2-\epsilon_K})\). Prescribe zero at \(V_f\) and integrate backwards. In corotating angles, absorbing \(G_{Df}D_\gamma\) into transport, the equations through the Hessian have damping \(\kappa_H\) and sources bounded by \(C(V^{-2-\epsilon_K}+\sum_{i=0}^2|D_\gamma^if|^2)\). Convolution with \(\exp(-\kappa_H(s-V))\) gives uniform \(O(V^{-2-\epsilon_K})\) bounds by continuity. The extra velocity has integrable derivative, hence nonsingular characteristic maps. At higher orders the top coefficient besides damping is \(O(V^{-2-\epsilon_K})\). Compactness as \(V_f\to\infty\) gives the graph, unique by backward damping for differences. Applying this estimate to each bounded time derivative at fixed stationary angles gains a power per derivative by \eqref{eq:HJ}. The normal gives the stated velocity.

For the outgoing null normal to the spheres at fixed \(V,\zeta=r-r_+-f\), the same implicit equation gives \(\dd\zeta/\dd V=(\kappa_H+o(1)+O(\zeta))\zeta\). Exterior points escape the collar. Farther out a timelike perturbation of the outgoing Kerr rays reaches large radius, where outward null rays have \(\dd u_0/\dd r=O(1/r)\) by \cref{prop:H} until they reach the optical generators of \(\scri^+\). The graph forbids outward crossing and the backward domain of dependence excludes return through the inner wall. This identifies the event horizon. Nonaffinity \(\kappa_H+o(1)\) gives future affine completeness, and integration after constant rotation gives limiting labels with \(O(V^{-1-\epsilon_K})\) errors.

Write a multiple of \(k_H\) as \(K=l+\bar z m+z\bar m+|z|^2 n\) in the rotated frame. Initially \(z=\Ob(V^{-2-\epsilon_K})\). By \cref{lem:exactT,prop:static}, \(b_l=\Ob(V^{-\Re q})\), while \(b_m,b_{\bar m}=\Ob(V^{-2-\epsilon_K})\) since the Kerr horizon has zero second form. Geodesicity in \eqref{eq:connrot} gives
\[
       Kz-2a_Kz=-b_l-\bar z b_m-z b_{\bar m}+z^2 c_K .
\]
Here \(KV=2+O(V^{-2-\epsilon_K})\) and \(\Re(2a_K)/(KV)=\kappa_H+o(1)\). Backward damping thus gives \(z=\Ob(V^{-\Re q})\), with derivatives as for \eqref{eq:HJ} since the imaginary part gives unitary transport. Now \(m_{\Hor}=m+zn\) modulo \(K\) up to phase alignment and \(\Psi_1^\qq=0\) kills the linear term in \eqref{eq:Q0}. Phase, normalization and the shift of radius cost \(O_{\mathrm b}(V^{-\Re q-2-\epsilon_K})\) by \cref{prop:static}. This proves \eqref{eq:realH}.
\end{proof}

\begin{proof}[Proof of the horizon formulas]
Equation \eqref{eq:Hlaw} follows from \cref{prop:static,lem:actualH}. For \(am=0\), put \(S=\Ls_+U\). At \(r_+\) the second derivatives cancel in \(\p_r S\), yielding
\begin{equation}\label{eq:horizonid}
 U_{\ell m}(r_+)=
 \lambda_\ell^{-1}\left(S_{\ell m}(r_+)-
     \frac{2d_*}{\lambda_\ell+2}\p_r S_{\ell m}(r_+)\right).
\end{equation}
On these modes \(p_m=\Delta^2\). The Kerr time terms preserve \(m\) and \((\Delta^2)''(r_+)=8d_*^2\), so only \(2\Kr\p_V\p_r U\) in \(S=-B_VU\) contributes after one radial derivative. By \eqref{eq:pertT}, after projection by \(\Pi\),
\[
 S|_{r_+}=O(V^{-\Re q-1-\delta}),\qquad
 \p_r S|_{r_+}=-16q\Kr_+d_*^2 V^{-q-1}
       \sum_{am=0}\aaamp_m\,{}_2Y_{2m}+O(V^{-\Re q-1-\delta}).
\]
Sum the leading terms for multiple powers. Taking \(\lambda_2=4\) in \eqref{eq:horizonid} and using \eqref{eq:realH} gives \eqref{eq:H0law}.
\end{proof}

\section{Incoming radiation and the spatial expansion}\label{sec:spatial}

To choose among the laws of \cref{prop:nonpeel,thm:boundary} we transport the incident wave to spatial infinity in its initial rest frame. We first compute the null jets, then propagate them in an inversion chart.

\subsection{The past null jets}

At \(\scri^-\) use \(\tilde u=-\vin,\ \tilde w=1/r_{\rm aff}\) with the orientation of \cite[Sec.~17.1]{CollapseII}. In \eqref{eq:NU} the angular metric is \(\gamma+\tilde w S+\cdots\). Put \(L_-=\p_{\tilde u}, V_-=\p_{\tilde w}\) and write the divided Weyl data as
\begin{equation}\label{eq:Wnotation}
 (W_0,W_1,W_2,W_3,W_4)=
 (W_{L_-aL_-b},W_{L_-V_-L_-a},(W_{L_-V_-L_-V_-},W_{L_-V_-ab}),
       W_{L_-V_-V_-a},W_{V_-aV_-b}).
\end{equation}
By \cite[(17.7)]{CollapseII}, with zero constants at the flat end,
\begin{equation}\label{eq:ptransport}
 W_0=-\p_{\tilde u}^2 S/2,\qquad
 \p_{\tilde u}W_{i+1}=D_i W_i+S*W_{i-1},\quad 0\le i\le3 ,
\end{equation}
where \(W_{-1}=0\) and the first-order operators and contractions are those of \eqref{eq:boundarysystem} with time and dyad reversed. In particular \(W_{1,a}=\tfrac12 D^b\p_{\tilde u}S_{ba}\) and, dropping minus signs on the slots,
\begin{equation}\label{eq:pW3}
 \p_{\tilde u} W_{3,a}=D^b W_{bLV a}+S_a{}^b W_{1,b}.
\end{equation}

After the pulse \(W_0=W_1=0\). A nonzero smooth pulse has future timelike flux. In its rest frame \cite[(17.9)--(17.12)]{CollapseII} gives \eqref{eq:memory}. The cut shift removes \(2\tf{\Hess_\gamma\alpha}\), leaving \(W_2=(-2\mi,0)\) plus the linearized value for \eqref{eq:plane}. Its first entry is \(-2\mi-\tfrac12 D^aD^b B^-_{ab}\) and its curl entry is linear in the constant shear.

If \(B^-=0\), \(W_3\) is constant. Spin adds \(3\mi(a_0\times\omega)\cdot\dd\omega\) by \cite[(16.5)]{CollapseVI}. A first-harmonic cut translation adds \(3\mi\) times its gradient up to orientation, by a single slot change in the mass field. These span the six dipole coefficients. Once \(W_3\) matches an asymptotic Kerr metric, \(\delta W_4\) is constant by \eqref{eq:ptransport} and independent of time translation.

A tangential metric coefficient of \(\tilde w^k\) with \(h\) time slots has weight \(k-h\). In length units \(1/d\) it acquires factor \(d^{k-h}\) at \(\tilde u=\tilde u_{\rm scaled}/d\). For \(W_i\) the factor is \(d^{i-1}\) \cite[(17.8)]{CollapseII}.

\begin{lemma}\label[lemma]{lem:jets}
After the pulse the nonflat coefficients of weight \(j\) are polynomials of degree at most \(j-1\) in \(\tilde u\), hence start at order \(d\) after scaling. At weight one the first variation is Schwarzschild plus \eqref{eq:plane}. For \(B^-=0\), matching \(W_3\) to Kerr gives agreement through weight two and matching \(W_4\) as well through weight three.
\end{lemma}

\begin{proof}
The recursion \cite[Sec.~17.2, (17.4)]{CollapseII} fixes the angular trace, then the time derivatives of the time-time, mixed and trace-free angular entries with factors \(-1,-k/2,-(k-1)\) at \(k\ge2\). Weight zero is flat, including the time-time coefficient \(-1\) at \(k=2\). Inversion at the fixed face metric is polynomial order by order. Starting with constant shear, each nonflat monomial of weight \(j-1\) on a derivative right side has degree at most \(j-2\) by induction, since time differentiation lowers weight and degree together. Integration and algebraic trace recovery give the claim. With one difference factor, the bound becomes \(j-j_0\) at weight \(j\) if differences start at \(j_0\).

Regularity of the divided curvature forces the order-two trace-free angular term to vanish. The shear, its divergence and \(W_2\) fix weight one by \cite[Sec.~17.3.1]{CollapseII} and \eqref{eq:memory}. At order three \(W_3,W_4\) fix the mixed and trace-free angular entries by radial differentiation of the curvature formulas. For \(k\ge4\) the order \(k-2\) trace and transverse-angular equations fix the time slots with factors proportional to \(3-k,\ k(k-3)\) by \cite[Sec.~16.4.4.1]{CollapseVI}. This gives the stated matching.
\end{proof}

\subsection{Ordinary derivatives at the incoming corner}

In the inversion chart of \cite[Secs.~16.4--16.5]{CollapseII} put
\begin{equation}\label{eq:inversion}
 R_c=|X|,\qquad \Omega_c=R_c^2-T_c^2,\qquad
 (t_i,x)=(T_c,X)/\Omega_c,\qquad
 y=\frac{t_i+r}{2r}=\frac{T_c+R_c}{2R_c}.
\end{equation}
Thus \(v_i=t_i+r=(R_c-T_c)^{-1}\), \(r=|x|\). Write \(g_c=\Theta^2g\), with Schouten tensor \(P_c\), divided Weyl tensor \(W_c\), conformal scalar \(s_c\) and coordinate and curvature sources \(H_c,J_c\). On \(\theta_c=T_c-0.4R_c=-d\), \(0\le y\le0.55\), the scaled fields \cite[(16.8)]{CollapseII} are
\begin{equation}\label{eq:units}
 g_c,\quad d^{-2}\Theta,\quad d^2P_c,\quad d^4 W_c,\quad s_c,\quad
 dH_c,\quad d^2J_c .
\end{equation}

\begin{proposition}\label[proposition]{prop:expansion}
In suitable inversion gauges \eqref{eq:units} has an integer-power expansion in \(d\) on compact scaled annuli, smooth up to \(y=0\) with ordinary scaled derivatives through any fixed finite order. The first physical metric term is
\begin{equation}\label{eq:firstin}
             \frac{2\mi}{r}(\dd t_i+\dd r)^2+ f(t_i,x).
\end{equation}
On closed subintervals of \(0<y\le0.55\) the difference from Kerr begins at \(r^{-2}\) for \(B^-=0\), at \(r^{-3}\) after also matching \(W_3\), and at \(r^{-4}\) after also matching \(W_4\). The bounds hold for data differences on a fixed regular incoming collar and uniformly relative to the matched background for the families in \cref{sec:pulses}.
\end{proposition}

\begin{proof}
Compact support gives access to all transverse jets, beyond the low-order estimates of \cite[Proposition~16.6]{CollapseII}. We extend the gauge jets, estimate ordinary derivatives by a weighted wave energy and then extract homogeneous terms by dilation.

On the cone take the stationary change from inversion to affine coordinates with the linear variation for \(f\) at flat space \cite[Sec.~17.7.3]{CollapseII}, or the matched Kerr change \cite[Sec.~16.5.2]{CollapseVI}. Use scale \(\Omega_c\), center the chart on the comparison field and remove the flat azimuthal shift \(\Lambda\) at large radius. By \cref{lem:jets} the prescribed jets on scaled annuli are smooth down to \(d=0\). Derived fields use finite differentiation and Taylor division at the cone. Differences of order \(d^{j_0}\) retain that factor, including after the linear change by Taylor's formula. Thus the first compact terms are the flat inversion followed by the stationary and linearized fields.

Extend the source jets in \((d,y,\omega)\) after subtracting the comparison and dividing by \(d^{j_0}\). In the Taylor extension in \(y\) choose shrinking cutoffs so the \(k\)-th term is bounded by \(2^{-k}\) through \(\lfloor k/2\rfloor\) derivatives for large \(k\), uniformly down to \(d=0\). A fixed cutoff on the finite initial polynomial gives uniform bounds to any prescribed order. This extends \cite[Sec.~17.8]{CollapseII} to all jets. On a given regular collar extend the coordinate and multiplier jets and use their induced sources near the initial cut, joining to the extended sources away from \(d=0\). Their cone jets agree. The conformal reduction, constraint propagation and restart in \cite[Sec.~18.1]{CollapseII} then give the same physical solution by uniqueness.

Work first on \(0\le y\le c\le0.55\). For the differences \(Z_F\) from the comparison, \(F=g_c,P_c,W_c\) of weights \(b_F=0,2,4\), use the square root of the sum of \(\p_{T_c}\) wave energies of the Cartesian derivatives of large order \(p\), scaled to be equivalent to
\begin{equation}\label{eq:cornerenergy}
 E_F(d)=d^{p+b_F-1/2}
       \|\p^{p+1}Z_F\|_{L^2(\theta_c=-d)} .
\end{equation}
The scaled radial intervals have bounded length uniformly in \(c\). Integration from their prescribed cone jets controls lower \(L^2\) derivatives and, with three derivatives in reserve, supremum norms by \(H^2(\sph)\) embedding. The system
\[
 \nabla^2\Theta=-\Theta P_c+s_c g_c,\qquad
 \dd s_c=-P_c(\nabla\Theta,\cdot)
\]
is a bounded first-order radial system for \(\Theta,\dd\Theta,s_c\) in scaled units. Differentiation gives the higher estimates without division by \(\Theta\).

Write \(\mathcal D_c=g_c^{ab}\p_a\p_b,\ D_1=(\p g_c,H_c),\ D_2=(P_c,J_c,\p H_c,D_1^2)\). Up to contractions and smooth metric factors \cite[(18.1)]{CollapseII} gives
\begin{align*}
 \mathcal D_c g_c&=D_2,\\
 \mathcal D_c P_c&=D_1\p P_c+D_2P_c+\Theta W_cP_c+\p^2J_c+D_1\p J_c,\\
 \mathcal D_c W_c&=D_1\p W_c+D_2W_c+\Theta W_cW_c .
\end{align*}
The nonflat comparison entries of \(D_1,D_2,P_c,W_c\) are \(O(d)\) in scaled units and scaled \(\Theta\) is bounded. Commuting \(p\) derivatives with the true principal part costs at most \(p+1\), with top metric derivatives multiplying low derivatives. Placing one high factor in \(L^2\) therefore bounds the scaled commuted sources by
\begin{equation}\label{eq:cornerRHS}
 C\big(A(d)+(d+E)E+\mathbf1_{F=g_c}E_{P_c}\big),\qquad E=\sum_F E_F .
\end{equation}
Here \(A(d)=C_0d^{j_0}\) controls the prescribed jets and comparison errors. Use \(j_0=1\) for flat comparison and \(j_0=2\) for stationary plus linear by \cite[(16.9)]{CollapseII}. Only \(P_c\) in the metric equation is linear without a small factor.

Integrating the energy inequality from \(d_{\rm in}\) down to \(d\) and multiplying by \(d^{a_F}\), with \(a_F=p+b_F-\tfrac12\), gives
\begin{align}
 E_F(d)\le C\bigg[&
 (d/d_{\rm in})^{a_F} E_F(d_{\rm in})+
 \left(\int_d^{d_{\rm in}}(d/s)^{2a_F} A(s)^2\frac{\dd s}{s}\right)^{1/2}\nonumber\\
 &+\int_d^{d_{\rm in}}(d/s)^{a_F}
    \big(A(s)+(s+E(s))E(s)+\mathbf 1_{F=g_c} E_{P_c}(s)\big)
                          \frac{\dd s}{s}\bigg].\label{eq:sum}
\end{align}
Indeed on a slab of scale \(s\) the cone measure is \(O(s^3)\) and the differentiated trace \(O(s^{-p-1-b_F}A(s))\), giving the square root term. The deformation tensor has scaled size \(O(s+E(s))\). The side \(y=c\) is outflow even for small \(c\), by vanishing of \(g_c^{-1}(\dd y,\dd y)\) at zero and scaled \(C^1\) closeness to \(R_c^2\eta^{-1}(\dd y,\dd y)=-y(1-y)\).

For \(a_F>j_0\) the integral is bounded in the supremum norm divided by \(A\). Substitute the \(P_c\) estimate into that for \(g_c\) and include \(\sum_F E_F(d_{\rm in})d_{\rm in}^{-j_0}\) in \(C_0\). Small \(d_{\rm in}+C_0d_{\rm in}^{j_0}\) gives \(E=O(d^{j_0})\) by continuity. Take the initial cut late for small scaled jets, then \(c\) small by continuity there, including in the transition of sources whose jet differences vanish. The wave continuation theorem applies on each closed truncation \(d>0\). Higher derivatives enter linearly with small coefficients on a possibly shorter end. To reach \(0.55\) from \(c\), bound \(R_c\pm T_c\) on flat backward cones. They meet the spacelike surface \(y=c\) at comparable scales, a property stable under small scaled perturbations. Finite-time Cauchy estimates on enlarged scaled annuli propagate the bounds.

For the identification in the marked development take a thin initial segment at \(d_{\rm in}\) inside the original collar. Retain its past in the past of a thin spacelike surface along the boundary as in \cite[Sec.~19.5]{CollapseII} and attach the evolved wedge using local uniqueness on their overlap. For \(y>c\) restrict to the open region whose past cones meet the constructed part of \(y=c\). Past causal curves there reach the initial segment or prescribed cone since \(d\) increases, speeds are bounded on closed truncations and the remaining sides are outflow. The earlier region inherits the past endpoint property. This realizes the same marked news and embeds by \cite[Theorem~19.2]{CollapseII}.

Finally, after subtracting orders below \(n\), let \(Z_F=O(d^n)\) in scaled units. Replacing the principal part on this remainder by the flat wave operator costs two controlled derivatives and gains a power of \(d\) in the error. For \(P_c,W_c\) the order-\(n\) source is known and homogeneous of degree \(n-b_F-2\), since \(\p^2 J_c\) is prescribed and all unknown products carry a small factor. By the flat dilation commutator the source for
\[
 (T_c\p_{T_c}+X\cdot\p_X+b_F-n)Z_F
\]
gains one order, as do the cone jets by Taylor expansion. Applying \eqref{eq:sum} with \(a_F>n+1\) gives \(O(d^{n+1})\) in scaled units. Integration along dilations gives a smooth limit of \(d^{b_F-n}Z_F\) with \(O(d)\) error in the required derivatives. Now \(P_c\) is known through this order, so the argument applies to \(g_c\), then the first-order equations recover the scale fields. The higher comparison weights identify the initial terms. Undoing inversion away from the cone proves \eqref{eq:firstin} and the stated orders. Differences and parameter derivatives use two extra derivatives on the factor varied in the principal part.
\end{proof}

\subsection{Comparison of the two time coordinates}\label{sec:time}

Ingoing and outgoing Schwarzschild times \(t_i=\vin-r,\ t_o=u_0+r\) satisfy up to choice of origin
\begin{equation}\label{eq:Schshift}
                t_i=t_o+4\mi\log(r-2\mi).
\end{equation}
For Kerr the correction has radial derivative \(O(r^{-3})\) with common Boyer--Lindquist angles at infinity. The Cartesian spin terms start at \(r^{-2}\), so changing time adds integer translates and logarithms to \cref{prop:expansion}. The transverse pair on a slice is \(d_B\) of \eqref{eq:plane} since its flat lapse and shift variations vanish.

We compare at fixed \(0<y<1\) in the initial rest frame, using \cref{prop:expansion} at zero and the joint expansion of \cref{prop:H,lem:affreg} at one. On compact subintervals Cauchy uniqueness identifies the calculations on scaled annuli. Continue the initial coordinates in wave gauge relative to the comparison metric. Smooth dependence on the scaled jets gives the expansion after \eqref{eq:Schshift}, choosing sources for first term \eqref{eq:firstin} since it solves the linearized equations. If the first difference has order \(n\ge2\), the coordinate wave equation gives gauge change of that order after stationary identification. Acting on the mass at order \(n+1\) this and a frame change vanish in the extreme slots by \cref{lem:masslimit}.

At \(n=1\) the first terms agree after stationary identification and transverse projection. Undo any exact boost near the early corner. The additional order-zero vector in \cref{prop:H} tends to zero at \(y=1\) with bounded first scaled derivatives. Its Lie derivative of mass has zero extreme component. For the transverse wave the extreme vanishes quadratically there and its neighbor vanishes by \cref{lem:mass}, so the boundary value is unchanged. We can therefore take the \(1-y\) expansion of the open-face coefficients, retaining the logarithm in \eqref{eq:Schshift}.

\section{Computation of the incoming coefficients}\label{sec:matching}

In ingoing coordinates put \(y=v_i/(2r)\). For \(r^4\) times the extreme curvature with outgoing vector \(2\p_{v_i}+(1-2\mi/r)\p_r\), \eqref{eq:Tpm} gives
\begin{equation}\label{eq:Tin}
 \cT_{+;\mi,0}\big(r^p F(y)\big)
   =r^p L_p F+2\mi r^{p-1}(p-X_y)(p-2-X_y)F.
\end{equation}
Outgoing affine normalization multiplies this variable by \((1-2\mi/r)^{-2}\).

At metric order \(n\) we have \(p=2-n\). The indicial power \(y^{-1-n}\) at zero is excluded as follows. Under \eqref{eq:inversion} the flat vector \(L=\p_{t_i}+\p_r\) goes to \(v_i^{-2}K,\ K=\p_{T_c}-\p_{R_c}\), and the unit angular vector to \(\Omega_c m_X\), with \(m_X\) unit in \(X\). Thus
\begin{equation}\label{eq:slot}
 r^4\operatorname{Weyl}(g)_{LmLm}=(2y)^{-4}\Omega_c^2\Theta^{-1}
                         (W_c)_{K m_X K m_X}.
\end{equation}
The contraction vanishes at the incoming face because \(K\) is tangent to the generators and \(W_0=0\). Since \(\Theta/\Omega_c\) is smooth and \(1+O(d^2)\) for the first-order comparison, \(R_c=1/(4ry(1-y))\) bounds the coefficient of \(r^{2-n}\) by \(O(y^{-n})\). The Schwarzschild vector correction is \(O(dy^3)\) relative to \(K\) in compact units. This leaves only the regular branch, analytic for analytic source by the divisors \(k(k+3-p)\), \(k\ge1\).

Take \(j=\ell-2\) unless stated otherwise. In integrals we suppress the argument \(1-2y\) of Jacobi polynomials normalized by \(P_j^{(\alpha,\beta)}(1)=\binom{j+\alpha}j\). For \(\alpha,\beta>-1\), Rodrigues' formula gives
\begin{equation}\label{eq:moment}
 \int_0^1 y^\alpha(1-y)^\beta P_h^{(\alpha,\beta)}\,y^k\,\dd y
 =(-1)^h\binom{k}{h}\mathrm B(k+\alpha+1,h+\beta+1)
 \quad(h,k\in\mathbb N_0).
\end{equation}
Thus only the top two coefficients of a polynomial of degree \(h+1\) contribute. For \(P_j^{(\alpha,\beta)}(1-2y)\) the leading coefficient is \((-1)^j\binom{2j+\alpha+\beta}j\). For \(j\ge1\) the coefficient of \(y^{j-1}\) is \(-j(j+\alpha)/(2j+\alpha+\beta)\) times the leading coefficient.

\subsection{The conserved order-four curvature}

\begin{lemma}\label[lemma]{lem:mass}
The log-free limit \(D\) exists and satisfies \eqref{eq:Dsummary} with \(\|\BB(B^-,B^-)\|_{L^2}\le C\|B^-\|_{H^k}^2\) for fixed finite \(k\). Under \eqref{eq:finite}, \(D=0\) if and only if \(B^-=0\). In the initial rest frame
\[
 R_\ell=\frac{4(\BB_\ell-D^{\rm mix}_\ell)}{\ell(\ell+1)}\uB^{-3}
                +O(|\uB|^{-3-\delta})\qquad(\uB\longrightarrow-\infty),
\]
where \(D^{\rm mix}\) is the first summand of \eqref{eq:Dsummary}.
\end{lemma}

\begin{proof}
At the observation pole \(\omega\) put \(z=t_i/r,\ \mu=\omega\cdot\omega'\) and write \(\varphi'\) for the incident azimuth. Differentiating \eqref{eq:plane}, the \(r^{-3}\) coefficient in \(\Psi_0\) is \(-\tfrac12\p_z^2\) of the circle average of \(B(q,q)\) at \(\mu=z\), with \(q=(1-\mu)m+(m\cdot\omega')\omega\). Its incident tangent projection is \(-(1-\mu)\e^{\ii\varphi'}\bar m_{\omega'}\). For \(b_\ell=(B^-_{mm})_\ell\) the average is
\[
           \frac{(-1)^j}{4}(1-z)^4 P_j^{(4,0)}(z)\,b_\ell .
\]
Indeed the antipodal dyad is \(\bar m_{\omega'}\) and the remaining rotation multiplier is \(d^\ell_{22}(\pi-\arccos z)=(1-z)^2P_j^{(0,4)}(-z)/4\) by the spin harmonic equation normalized at \(z=-1\). Equivariance and differentiation give first term \(r F_\ell(y)\) in \(r^4\Psi_0\), with
\begin{equation}\label{eq:firstF}
 F_\ell(0)=-E_\ell b_\ell,\qquad
 F_\ell(y)=F_\ell(0) f_j(y),\qquad
 f_j(y)=(1-y)^2\frac{P_j^{(2,2)}(1-2y)}{\binom{j+2}j}.
\end{equation}
The double zero at one also forces the neighboring component to vanish by \eqref{eq:V}, since \(\eth\) is injective on spin one in degrees \(\ell\ge2\).

At second order mass squared gives zero. The mixed term is the linearization in the transverse field at Schwarzschild, retaining one mass factor. Principal-frame changes vanish to first order by type D, and changing the flat \(L\) by a multiple of the other normal contributes the zero flat Weyl contraction \(C_{nmlm}\). Thus \cref{lem:exactT} and \eqref{eq:Tin} give for the constant-order coefficient
\begin{equation}\label{eq:mix}
                       L_0 G_\ell=2\mi(1-X_y^2)F_\ell .
\end{equation}
The homogeneous solution regular at zero is proportional to \(V=(1-y)P_j^{(3,1)}(1-2y)\). For \(L_0G=S_0\) with smooth source, integration of the Wronskian \(y^4(VG'-GV')\) gives
\begin{equation}\label{eq:Gintegral}
 (-1)^j(j+1)G(1)=\int_0^1 y^3 P_j^{(3,1)}(1-2y) S_0\,\dd y,
\end{equation}
and \(G=G(1)+O((1-y)\log(1-y))\) by the simple zero of \(V\).

For \eqref{eq:mix} divide \((1-X_y^2)f_j\) by \(1-y\). The pole \(-2(-1)^j/(1-y)\) contributes \(-2/(j+4)\) by \(j\) integrations by parts. With \(a=(-1)^j\binom{2j+4}j/\binom{j+2}j\) the polynomial part has top coefficients
\[
 q_{j+1}=(j+1)(j+3)a,\qquad q_j=q_{j+1}-j(j+2)(j+4)a/2.
\]
Its contribution by \eqref{eq:moment} is
\[
 (-1)^j\mathrm B(j+4,j+2)
 \left(q_j+(j+1)q_{j+1}\frac{j+4}{2j+6}\right)=\frac1{j+4}.
\]
Restoring \(2\mi F_\ell(0)\) gives \(D_\ell^{\rm mix}=2\mi(-1)^{\ell+1}F_\ell(0)/((\ell-1)(\ell+2))\).

For the purely quadratic term take \(h=f,\ C_1=\Riem'_\eta[h]\) in flat slots. Split the all-lowered second curvature into its flat Weyl projection \(C_2^0\) and the unique metric--Schouten product \(T_2\) with \(\eta^{ac}(T_2)_{abcd}=h^{ac}(C_1)_{abcd}\). The latter vanishes on \(LmLm\). The divergence identity gives \(\p^a(C_2^0)_{abcd}=J_{bcd}\), where
\begin{equation}\label{eq:quadraticJ}
 J_{bcd}=h^{ae}\p_e(C_1)_{abcd}
   +\eta^{ae}\sum_{\rm slots}\Gamma[h]^i_{e\,{\rm slot}}\,
        (C_1)_{abcd\,[{\rm slot}\to i]}-\p^a(T_2)_{abcd},
\end{equation}
with linearized connection and each slot replaced once. For \(V_i=r^4(C_2^0)_i\) the projections \(J_0=r^5J_{llm},\ J'_0=-r^5J_{mlm}\) are the sources of \(B_l(1)-B_{\bar m}(0), B_n(0)-B_m(1)\) in \eqref{eq:Bianchi}, hence
\[
  (1-y)V_1'-\eth' V_0=J_0,\qquad
  (X_y+3)V_0/2-\eth V_1=J'_0 .
\]
Elimination gives
\begin{equation}\label{eq:quadsource}
              L_0 V_0=2\eth J_0+2(1-y)\p_y J'_0 .
\end{equation}
Define \(\BB_\ell\) by \eqref{eq:Gintegral} for this source. It depends only on \(B^-\). The circle average and fixed derivatives are smooth to both endpoints by angular Taylor expansion at the poles, bounded by finite smooth norms. Jacobi factors grow at most polynomially in \(j\) by the rotation formula outside endpoint layers of size \(j^{-2}\) and Taylor expansion within. Parseval after finitely many sphere derivatives gives the bound.

The normalization and \eqref{eq:Schshift} add \(4\mi F+2\mi\log(r-2\mi)F'\), with both coefficients zero at one. Other first-order displacements differentiate a double zero and frame changes use the vanishing neighbor. Indeed the optical displacement from \(f_{00},f_{0A}\) in \eqref{eq:fgood} has bounded scaled derivatives at the face. After removing the Lorentz factor, inertial directions differ by \(O(1-y)\). At second order \eqref{eq:V} with smooth sources gives \(V_1=O(1+|\log(1-y)|)\), \(V_i=O((1-y)^{1-i})\) for \(2\le i\le4\), multiplied by \(O((1-y)^i)\) in the extreme projection. Thus only \eqref{eq:boost} survives. The order-zero polynomial in \(\log r\) is conserved by \cref{lem:affreg}, so the early joint expansion with \(\log r=\log|u_0|-\log W\) gives \eqref{eq:Dsummary} without logarithm. Interpolation bounds \(\|\BB\|_2\le C\|B^-\|_2\|B^-\|_{H^{2k}}\), while the linear multiplier has modulus at least \(3\mi\).

For early radiation the endpoint expansion in ingoing variables is
\[
 G=D+\big(\lambda_\ell D-S_0(1)\big)(y-1)\log|y-1|+O(y-1).
\]
In \eqref{eq:mix}, \(S_0(1)=-2\mi F''(1)=2\lambda_\ell D_\ell^{\rm mix}\). For \eqref{eq:quadsource} we have \(J_0(1)=0\). Indeed \(f\) there is purely angular, so we may orthonormalize with zero variation of \(L\), whose screen acceleration also has zero variation by \eqref{eq:fgood}. In \(B_l(1)-B_{\bar m}(0)\) all connection variations then multiply the vanishing first extreme or its neighbor, and the angular vector varies tangentially. Flat Weyl projection changes \(V_0\) by a term vanishing there and \(V_1\) by a smooth term differentiated with factor \(1-y\). This proves the vanishing. Four derivatives in \eqref{eq:V} now give \((\lambda_\ell D-S_0(1))/E_\ell\) at \(\uB^{-3}\) as in \eqref{eq:coeff04}. Time and frame changes on the smooth first field cost at most logarithms, so cannot contribute to the cubic pole.
\end{proof}

\subsection{The next three orders}

\begin{proposition}\label[proposition]{prop:incoming}
Suppose \(B^-=0\). The following formulas are in the initial rest system, with conversion to the final one given by \eqref{eq:boost}--\eqref{eq:logshift}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Write \(g_\ell=(\tfrac23\eth^3 (W_3)_{\bar m})_\ell\) and \(j=\ell-2\). Then
\begin{equation}\label{eq:W3result}
 d_{0,\ell}=\mi G_\ell'(1),\qquad
 G_\ell=g_\ell(1-y)P_j^{(3,1)}(1-2y)/\binom{j+3}j .
\end{equation}
\item If \(d_0=0\), match the center and spin as in \cref{sec:spatial}, and let \(h_\ell=(-1)^\ell(\delta W_{4,\bar m\bar m})_\ell\). Then
\begin{equation}\label{eq:W4result}
          d_{1,\ell}=\mi K_\ell h_\ell,\qquad
                 \Pi_2 A_1=5\mi h_2 .
\end{equation}
\item If also \(\delta W_4=0\), write \(J_\ell(y)\) for the coefficient of \(r^{-2}\) in the ingoing \(r^4\) extreme curvature difference from Kerr. Then
\begin{equation}\label{eq:W5result}
       d_{2,\ell}=\mi J_\ell'(1),\qquad
               \Pi_2 d_2=\Pi_3 d_2=0 .
\end{equation}
\end{enumerate}
All the indicated logarithms are at most simple, and the absence of the indicated coefficients before each order implies the regularity used in \cref{thm:boundary}.
\end{proposition}

\begin{proof}
For the three cases let \(n=2,3,4\) denote the first possible metric order relative to Kerr. The first curvature difference is a flat spin-two field of order \(r^{-2-n}\). Through the next order \eqref{eq:Tin} applies since \(2n>n+1\) and spin and center corrections start at order two. If the initial profile is \(F\), the next coefficient gains
\begin{equation}\label{eq:shiftprofile}
 4\mi F+2\mi\log(r-2\mi)F'
\end{equation}
on passage to outgoing coordinates. Thus a term \(c\log(1-y)\) in that coefficient gives log coefficient \(2\mi F'(1)-c\) since \(\log(1-y)=\log(|u_0|/2)-\log r\) in the outgoing argument.

At zero the reversed radial frame \((-2n_{\rm flat},-l_{\rm flat}/2,\bar m)\) gives neighboring and extreme components \(-2\Psi_3,4\Psi_4\), with corresponding conformal legs \(-V_-,L_-,\bar m\). Hence \(V_3(0)=(\delta W_3)_{\bar m}/2\) for \(n=2\), and \(V_4(0)=(\delta W_4)_{\bar m\bar m}/4\) for \(n=3\). Higher jets carry positive powers of \(y\) by \cref{lem:jets} and \eqref{eq:slot}.

For \(n=2\) write the ingoing variable as \(G+r^{-1}H+\cdots\). Equation \eqref{eq:V} at \(p=0\) gives \(G(0)=\tfrac43\eth^3 V_3(0)\), so regularity in \(L_0 G=0\) gives \eqref{eq:W3result}. Pair \(L_{-1}H=-2\mi(X_y^2+2X_y)G\) with \(P_j^{(4,0)}\) at weight \(y^4\). The boundary coefficient \(y^5(1-y)\) and \eqref{eq:moment} give for \(H=c\log(1-y)+O(1)\)
\[
 -(-1)^j c=-2\mi\int_0^1 y^4 P_j^{(4,0)}(1-2y)(X_y^2+2X_y)G\,\dd y
             =\frac{\mi g_\ell(j+1)}{\binom{j+3}j}.
\]
In \(G\) the coefficient of \(y^j\) is \(-(j+1)(j+4)/(2j+4)\) times that of \(y^{j+1}\). Thus \(c=\mi G'(1)\) and \eqref{eq:shiftprofile} gives (i). The multiplier \(G_\ell'(1)/g_\ell=(-1)^{j+1}(j+1)/\binom{j+3}j\) is nonzero, and the kernel of \(\eth^3\) on spin \(-1\) is precisely the dipole.

For \(n=3\) write \(r^{-1}H+r^{-2}J+\cdots\). Now \eqref{eq:V} gives \(H(0)=\eth^4\delta W_{4,\bar m\bar m}/6\). Since \(6\binom{j+4}j=E_\ell\),
\[
    H=bP_j^{(4,0)}(1-2y),\quad H(1)=h_\ell,\quad
    H'(1)=K_\ell H(1),\qquad
    L_{-2}J=-2\mi(X_y+1)(X_y+3)H .
\]
For \(j\ge1\), \eqref{eq:moment} gives
\begin{equation}\label{eq:intJ}
 -2\mi\int_0^1 y^5(1-y)P_{j-1}^{(5,1)}(1-2y)
             (X_y+1)(X_y+3)H\,\dd y=\mi b j .
\end{equation}
The Wronskian with boundary factor \(y^6(1-y)^2\) fixes the pole and the equation then gives
\begin{equation}\label{eq:Jpole}
 J=-\frac{\mi H(1)}{1-y}+\mi H'(1)\log(1-y)+O(1).
\end{equation}
For \(j=0\), \(H\) is constant and \(J=\mi H+c/(1-y)\). Thus \eqref{eq:shiftprofile} gives log coefficient \(\mi H'(1)\) and degree-two constant \(5\mi H\) at \(w\) in \(r^5\delta\Psi_0\), the pole contributing only at \(w^0\). The Kerr quadrupole of \(A_1\) vanishes by \cref{lem:shear} and the full quadrupole is conserved by \cref{lem:np}.

For \(n=4\) write \(r^{-2}J+r^{-3}K_*+\cdots\). Since the incoming divided extreme difference vanishes at zero, \(V_4(0)\) now equals one quarter of its first transverse coefficient by the same frame calculation. The incoming quadrupole of this coefficient is conserved by \cref{lem:np} and zero for the flat past and Kerr. Hence by regularity and \eqref{eq:V} at \(p=-2\) the quadrupole of \(J\) vanishes. For \(j=\ell-3\ge0\),
\[
 J=bP_j^{(5,1)}(1-2y),\qquad
 L_{-3}K_*=-2\mi(X_y+2)(X_y+4)J.
\]
When \(j\ge1\), pairing the source with \(P_{j-1}^{(6,2)}\) at weight \(y^6(1-y)^2\) gives \(\mi b j(j+1)/(j+6)\) by \eqref{eq:moment}. The test polynomial at one is \((-1)^{j-1}j(j+1)/2\). Taking the Wronskian with factor \(y^7(1-y)^3\) and comparing the next two orders gives
\[
 K_*=-\frac{\mi J(1)}{(j+1)(j+6)(1-y)^2}
        -\frac{\mi J(1)}{1-y}+\mi J'(1)\log(1-y)+O(1).
\]
For \(j=0\) the solution is a constant plus a multiple of \((1-6y/7)/(1-y)^2\). In degree two the regular homogeneous solution is proportional to \((1-y)^{-2}\). Neither gives a log, proving (iii) by \eqref{eq:shiftprofile}.

In these comparisons \(r^{-i}=|u_0|^{-i}W^i,\ 1-y=W/2\) at the early corner. A time-independent \(w^k(\log r)^b\) coefficient of the divided field therefore comes from spatial order \(i=k\). Poles contribute only to lower radial powers. The first logarithm and the quadrupole at \(k=1\) are constant by \cref{lem:affreg,lem:np}. Schwarzschild outgoing radius is already affine and trace normalized. Kerr corrections start at relative order two and the dynamic optical change of order \(n\) acts trivially on the mass in extreme slots by \cref{sec:time}. Cut independence and \eqref{eq:boost}--\eqref{eq:logshift} preserve the vanishing of the required low modes. Radial induction in \cref{lem:affreg} gives the asserted regularity.
\end{proof}

\begin{proof}[Proof of \cref{thm:law}]
For pulses, \cref{lem:mass,prop:incoming} select the case of \cref{prop:nonpeel,thm:boundary}. The multiplier in \eqref{eq:W3result} off the dipole and the pair in \eqref{eq:W4result} on complementary degrees give \(\nn\ne0\) for \(q<7\). Indeed boosts preserve nonzero \(d_1\) with zero quadrupole, and when \(d_1=0\) act invertibly on the weight \(-4\) quadrupole quotient for \(A_1\). An exact spatial end gives Kerr on early \(\scri^+\) by domain of dependence, hence zero logs and quadrupole constant. By \cref{lem:np} and radial Taylor propagation this is case (iii) of \cref{thm:boundary} with \(d_2=0\). In all cases \cref{prop:static,lem:actualH} and \eqref{eq:horizonid} conclude the proof.
\end{proof}

\section{Recovery of the opposite spin}\label{sec:exterior}

From here through \cref{sec:weak} we work under the hypotheses of \cref{thm:transfer}, in particular \(0<|a|<M\). We recover \(\Wm\) by comparing the two spins on annuli where the scaled metric tends to the flat metric. An error measured only by the deviation from Kerr could hide the faster laws. We derive an angular identity, related to \cite[(A5a)]{AAB}, whose error is proportional to the extreme components themselves.

Write \(Y=r/V\) in the narrow cone where \(V\asymp u_0\), and let \(\eta>0\) decrease as needed. Put
\[
 P=P[\aaamp]=\sum_{m=-2}^2\aaamp_m p_m(r)\,{}_2Y_{2m}(\vartheta,\phip).
\]
For \(V\asymp T,\ r\asymp R=T^\beta\), choose \(\beta<1\) close enough to one that \(T^{-\gamma}\) absorbs the loss \(Y^{2+\epsilon'-q-\gamma}\) in \eqref{eq:Vbound}. As \(r^{-4}p_m=1+O(r^{-1})\),
\begin{equation}\label{eq:ann}
       r^{-4}U=V^{-q}\sum \aaamp_m\,{}_2Y_{2m}+
                                     O_{\mathrm b}(T^{-q-\eta}).
\end{equation}

\begin{proposition}\label[proposition]{prop:minus}
On the bounded radial intervals of \eqref{eq:Ulaw},
\begin{equation}\label{eq:minuslaw}
 \Wm=V^{-q}\negamp_*+\Ob(V^{-q-\eta}),\qquad
 \negamp_*=\sum_{m=-2}^2 \negamp_m\,{}_{-2}Y_{2m}(\vartheta,\phip),\qquad
 \negamp_m=\aaamp_m/4 .
\end{equation}
\end{proposition}

\subsection{An angular identity in scaled annuli}

On this annulus take \(x=r/R,\ \widehat V=V/R,\ \widehat g=g/R^2\). After division by the Coulomb component, the implicit function theorem gives two null rotations that set both odd components to zero. In a unit frame for \(\widehat g\) put \(P_j=R\Psi_j[\widehat g]\) (\(R^3\) times physical curvature), \(P_c=P_2\). By \eqref{eq:Kbound},
\begin{equation}\label{eq:scaled}
 P_1=P_3=0,\qquad P_c=-M/x^3+\Ob(T^{-\nu}),\qquad
 P_0,P_4=\Ob(T^{-\nu})
\end{equation}
where \(R^{-1}+Y^{2+\eta}=O(T^{-\nu})\) also bounds errors of metric, frame and connection relative to flat spherical ones. On symbols \(\p_{\widehat V}\) costs \(R/T\).

For nearby dyads with \(P_1=P'_1=0\), write \(o'=c o+z\iota,\ \iota'=b o+e\iota\). The equation \(P'_1=0\) has constant term \(c^3 bP_0\) in \(z\) and linear coefficient near \(3P_c\). Hence \(z\) is \(bP_0\) times a smooth bounded factor and \(P'_0\) is \(P_0\) times a factor near one, also after differentiation. This and its spin interchange give
\begin{equation}\label{eq:scaledU}
 P_0=R^3 V^{-q}\sum \aaamp_m\,{}_2Y_{2m}+\Ob(R^3 T^{-q-\eta}),
\end{equation}
and \(P_4=R^3\Wm(1+\Ob(T^{-\nu}))\).

Write \(O_k\) for bounds through \(k\) derivatives by \(V\p_V,\p_x,\p_\omega\), and \(N_k=\|(P_0,P_4)\|_{C^k_{\mathrm b}}\). We claim
\begin{equation}\label{eq:angularid}
 \eth^4 P_4=
  \left(n_f-\frac1{2x}\right)^3
       \left[x^4\left(n_f-\frac1{2x}\right)P_0\right]
                    +O_k(T^{-\nu}N_{k+4}),\qquad
                   n_f=-\tfrac12\p_x\big|_{\widehat V}.
\end{equation}

For \(\widehat g\) use the symmetric spinor \(K_{00}=K_{11}=0,\ K_{01}=k_c=P_c^{-1/3}\) in the dyad \(o,\iota\), choosing a local branch. Put
\[
 J_{ABCA'}=\nabla_{(A|A'|}K_{BC)},\qquad
 \xi_{BA'}=\nabla^A{}_{A'}K_{AB}.
\]
Contracting one unprimed index with a derivative and symmetrizing the primed indices defines \(\cD\). Then
\begin{equation}\label{eq:spinlie}
          \diver\xi=0,\qquad \lie_\xi\widehat g=3\cD J .
\end{equation}
Indeed a vacuum commutator on an unprimed spinor contains \(\epsilon_{A'B'}\). Symmetrization in \(\nabla^C{}_{A'}J_{ABC B'}\) cancels the contracted double derivative on \(K_{AB}\), leaving \(2\nabla_{(A|(A'}\xi_{|B)|B')}/3\). The divergence commutator traces the symmetric Weyl spinor.

Applying \eqref{eq:Bianchi} to \(P_j\) yields
\begin{align}
 3P_c b_m&=-(n-4a_n+c_m)P_0,&
 3P_c c_n&=-(m+4a_m+b_n)P_4,\label{eq:spinB}\\
 m k_c/k_c&=b_n+c_nP_0/(3P_c),&
 n k_c/k_c&=c_m+b_mP_4/(3P_c).\nonumber
\end{align}
The \(1'\) components of \(J\) in increasing number of \(1\)'s are
\[
 -2k_c b_m,\qquad
 \tfrac23(m k_c-k_c b_n),\qquad
 \tfrac23(n k_c-k_c c_m),\qquad
 -2k_c c_n .
\]
The middle two are \(O_k(T^{-\nu}N_{k+1})\). The \(l,\bar m\) equations give the analogous \(0'\) bounds, so \(J=O_k(N_{k+1})\).

Apply the linearization of the all-lowered Riemann tensor to \eqref{eq:spinlie} in slots \((m,n,m,n)\). For trace-free \(h\) the second derivative part is, up to sign,
\[
 \tfrac12\big(\nabla_n\nabla_n h_{mm}+\nabla_m\nabla_m h_{nn}
       -\nabla_m\nabla_n h_{mn}-\nabla_n\nabla_m h_{mn}\big)
          =\tfrac12(\cD^2 h)_{1'1'1'1'} ,
\]
modulo \(\Riem*h\), by contraction in a parallel frame before evaluating slots. For \(h=\lie_\xi\widehat g\) naturality gives the Lie derivative of curvature. In each single slot change an identical primed pair remains, so the unprimed Weyl spinor makes no contribution. The primed one contributes only \(\bar P_4/R\) or \(\bar P_3/R=0\). Differentiating the frame gives the same restriction on the curvature derivative. Since \(\xi\) and its derivatives are bounded, \(\Riem=O_k(R^{-1})\) gives
\[
               (\cD^3J)_{1'1'1'1'}=O_k(R^{-1}N_{k+4}).
\]

We can now use the flat advanced frame at cost \(O_k(T^{-\nu}N_{k+4})\). There \(a_n=b_n=c_n=b_m=\bar c_m=0,\ c_m=-1/(2x),\ a_m=-\bar a_m,\ m-2s a_m=x^{-1}\eth_s\). For a separately symmetric four-index field \(F\), denote the component with \(j\) indices \(1\) and all primed indices \(1'\) by \(F_j\). Choosing the sign giving \(n_f\) first,
\[
 (\cD F)_j=\left(n_f-\frac{j+1}{2x}\right)F_j
                    -x^{-1}\eth_{1-j}F_{j+1},
\]
since the \(j+1\) slots in the \(-m\) term supply \((j+1)c_m F_j\). By \eqref{eq:spinB} the two extreme entries of \(J\) are to first order
\[
 \frac{2k_c}{3P_c}\left(n_f-\frac1{2x}\right)P_0,\qquad
 \frac{2k_c}{3P_c}\,x^{-1}\eth_{-2}P_4 .
\]
The common factor is a nonzero constant times \(x^4\) to this accuracy. Three contractions give \eqref{eq:angularid}.

The radial expression on an \(x\)-independent field multiplies it by \(3/2\). Since \(E_2=6\), inversion of \(\eth^4\) gives \(\negamp_m=\aaamp_m/4\) and, by elliptic estimates with parameter derivatives,
\[
 \|P_4-R^3 V^{-q}\negamp_*\|_{C^k_{\mathrm b}}
 \le C_k\left(R^3T^{-q-\eta}+T^{-\nu} N_{k+6}\right).
\]
Iteration at higher orders with \eqref{eq:scaledU} and finally \eqref{eq:scaled} gives \eqref{eq:minuslaw} on \(r\asymp R\).

\begin{proof}[Completion of the proof of \cref{prop:minus}]
Cut \(F=\Wm-V^{-q}\negamp_*\) off by \(\zeta(r/R)\) equal to one below \(R\) and zero above \(2R\). Let \(M_k\) be the supremum over \(V\asymp T\) of the sum of \(\mathfrak H_{-\omega}^k\) norms of its first \(k\) logarithmic time derivatives including order zero. Apply \eqref{eq:static} with the minus sign, \(0<\omega<1,\ k\ge6\). The commutator lies on the annulus just estimated, \(\Ls_-\negamp_*=0\), and \(\cT_--\Ls_-\) with the error \eqref{eq:extr} costs \(O_{\mathrm b}(R/T)\) throughout the support. Thus
\[
 M_k\le C_k\left(R^\omega T^{-q}(T^{-\eta}+R/T)+(R/T)M_{k+2}\right).
\]
Take \(\beta\omega<\min(\eta,1-\beta)\). By \eqref{eq:Kbound} all \(M_j\) have a common polynomial bound. Iteration and Sobolev embedding prove \eqref{eq:minuslaw}.
\end{proof}

\subsection{A fixed interior slab}\label{sec:slab}

Take \(r_a<r_+\) in the region just treated and \(r_b=r_-+\varrho_0<r_a\) for small fixed \(\varrho_0>0\). For fixed \(M,a\), estimates \eqref{eq:Kbound}, \eqref{eq:Ulaw} and \eqref{eq:minuslaw} extend with symbol derivatives to
\[
 r_b\le r\le r_a,\qquad V>V_0+C(r_a-r)
\]
for large \(V_0,C\). Indeed \(-r\) is temporal for Kerr on this interval. Use wave map gauge into Kerr with contracted connection difference prescribed by the known metric in a collar of \(r_a\), cut off to zero within it. Matching the metric and first derivatives at \(r_a\) gives vanishing gauge constraints and normal derivatives and agreement in the initial collar by uniqueness.

Choose \(C\) above the speeds in \(V\). Finite-time wave estimates on translated \(V\)-intervals of sufficiently large fixed length have uniform constants by stationarity. Finitely many steps at a Sobolev order above local existence propagate smallness, with higher orders linear at the top. Since \(\p_V\) commutes with Kerr and lower products distribute all \(j\) derivatives, induction gives \(\p_V^j(g-g_{M,a})=O(V^{-2-\eta-j})\) from the same data and gauge source bounds. In \eqref{eq:Tpm} with \eqref{eq:extr} the leading profiles are stationary solutions times \(V^{-q}\), leaving \(\Ob(V^{-q-1})\) sources. The scalar wave estimates give both curvature bounds.

\Needspace{11\baselineskip}
\section{Transmission between the horizons}\label{sec:match}

The stationary error \(O(T^{-q-\eta})\) can exceed the entire second flux. We keep the stationary data at time \(T\) exactly and interpolate the time dependence by affine solutions of the Kerr equations.

\subsection{Stationary and affine solutions}

Let \(H_\pm f\) solve \(\Ls_\pm H_\pm f=0\) smoothly at \(r_+\), with \(\p_r^4 H_+ f=f\) and \(H_-f=f\) there.

\begin{lemma}\label[lemma]{lem:Jac}
The maps \(H_\pm\) are continuous on smooth sections into \(C^\infty([r_-,r_+]\times\sph)\), polynomial on each harmonic, and
\begin{equation}\label{eq:staticminuszero}
 (\Delta^2 H_- f)|_{r_-}=0,\qquad
                 \Pi (H_+ f)|_{r_-}=0.
\end{equation}
Here \(\Pi\) retains \(m=0\) since \(a\ne0\). On \([r_b,r_+]\) each \(C^k\) norm of a smooth solution of \(\Ls_\pm F=S\) is controlled by finitely many \(C^j\) norms of \(S\) and the respective datum.
\end{lemma}

\begin{proof}
Put \(x=(r-M)/d_*,\ \mu=h_m/d_*\). The normalized negative-spin solution and equation are
\[
 H=\frac{P_{\ell-2}^{(2+\ii\mu,2-\ii\mu)}(x)}{P_{\ell-2}^{(2+\ii\mu,2-\ii\mu)}(1)},\qquad
 (1-x^2)H''-(6x+2\ii\mu)H'+K_\ell H=0.
\]
The denominator is nonzero, \(|H(\pm1)|=1\), and \(((1-x^2)|H'|^2+K_\ell |H|^2)'=10x|H'|^2\). Hence \(|H|\le1\), including the constant solution, and Markov's inequality bounds all derivatives polynomially in \(\ell\).

For a source, differentiating \(j\) times replaces \(6,K_\ell\) by \(6+2j,K_\ell-j(j+5)\). Jets at one have divisors \(6+2j+2\ii\mu\) and polynomial loss. For positive new energy coefficient integrate the square-root energy from one to zero against the source with weight \((1-x^2)^{-1/2}\), then apply Gronwall down to \(x_b=(r_b-M)/d_*>-1\). For the finitely many other degrees replace the coefficient by one, adding an integrable multiple of the energy square root. Summing with angular weights proves uniqueness and the bound.

Identifying harmonic lists gives \(\p_r^4\Ls_+=-\Ls_-\p_r^4\). Integrate four times using the jets at \(r_+\) in descending order \(j=3,2,1,0\),
\begin{equation}\label{eq:jets}
 [\lambda_\ell+j(3-j)]F^{(j)}(r_+)
  +[2(1-j)d_*-2\ii h_m]F^{(j+1)}(r_+)=S^{(j)}(r_+).
\end{equation}
The first coefficient is positive. The residual polynomial of degree at most three has four zero jets. For \(m=0\), \(\Ls_+(\Delta^2 H)=-\Delta^2\Ls_-H\), proving \eqref{eq:staticminuszero}.
\end{proof}

Let \(G_\pm\) be the regular radial solutions at \(r_+\) of
\begin{equation}\label{eq:G}
 \begin{aligned}
 \Ls_+G_+&=q C_+P,\qquad &&\p_r^4G_+|_{r_+}=0,\\
 \Ls_-G_-&=q C_-\negamp_*,&&G_-|_{r_+}=0 .
 \end{aligned}
\end{equation}
Only degrees two and three occur. The preceding nonzero divisors give convergent regular singular solutions for \(G_-\) and \(\p_r^4G_+\). Define
\begin{align}
 U^a_T&=H_+[\p_r^4 U(T,r_+)]+T^{-q-1}\big(G_+-q(V-T)P\big),\label{eq:affine}\\
 \Wm^a_T&=H_-[\Wm(T,r_+)]+T^{-q-1}\big(G_--q(V-T)\negamp_*\big),\qquad
 Z^a_T=\Delta^2 \Wm^a_T .\nonumber
\end{align}
Then \(\cT_+U^a_T=\cT_-\Wm^a_T=0\). For the related linear spin \(-2\) calculation see \cite[(2.29)--(2.30)]{Gminus}.

\begin{lemma}\label[lemma]{lem:match}
On \(r_b\le r\le r_+,\ |V-T|\le C\log T\), we have \(U-U^a_T,\ \Wm-\Wm^a_T=O(T^{-q-1-\delta})\) for some \(\delta>0\) with all fixed ordinary derivatives at fixed \(T\).
\end{lemma}

\begin{proof}
Time derivatives of positive order satisfy this by \eqref{eq:Ulaw} and \eqref{eq:minuslaw}. At \(V=T\) the data in \cref{lem:Jac} vanish and \eqref{eq:Tpm}, \eqref{eq:extr} bound the stationary sources with spatial derivatives at that order. Apply the lemma and integrate in time, absorbing the logarithm.
\end{proof}

\subsection{The two inner signals}\label{sec:signals}

Between horizons set \(\Lambda=\frac{a}{2d_*}\log((r_+-r)/(r-r_-)),\ \varphi_-=\phi-\Lambda\) and here \(y=r-r_-\). Errors admit \(y\p_y\) and angular derivatives in the stated coordinates. For spin \(-2\),
\begin{equation}\label{eq:negtrans}
 \Delta^2 G_-(r,\vartheta,\phip)
   =\sum_{m=-2}^2 \mathfrak b_m\,{}_{-2}Y_{2m}(\vartheta,\varphi_-)+O(y),\qquad
 \mathfrak b_m=\frac{10q M \negamp_m}{2(-2d_*+\ii h_m)}
       \,32d_*^5\,\mathrm B(3+\ii\mu,3-\ii\mu).
\end{equation}
Here \(\mu=h_m/d_*\), so \(\mathfrak b_m\ne0\) whenever \(\aaamp_m\ne0\). Indeed the degree-two projection of \(\cos\vartheta\,{}_{-2}Y_{2m}\) has multiplier \(m/3\) by the spin harmonic recurrence. The degree-three source in \eqref{eq:G} has constant particular solution and polynomial homogeneous correction. The degree-two radial coefficient \(F\) satisfies
\[
       (\Delta^3\e^{2\ii m\Lambda} F')'
        =\Delta^2\e^{2\ii m\Lambda}\,q(10r+\tfrac{10}3\ii h_m)\negamp_m .
\]
With \(z=y/(2d_*)\) the weight becomes \(32d_*^5 z^{2-\ii\mu}(1-z)^{2+\ii\mu}\dd z\). Its integral is positive by conjugacy of gamma factors and its normalized first moment in \(r\) is \(M-\ii h_m/3\). The right side therefore integrates to \(I_m=10qM\negamp_m\) times that integral. The primitive vanishes at \(r_+\), so
\[
 F'=-\Delta^{-3}\e^{-2\ii m\Lambda}\big(I_m+O(y^3)\big),\qquad
 \Delta^2 F=\frac{I_m\e^{-2\ii m\Lambda}}{2(-2d_*+\ii h_m)}+O(y),
\]
which gives \eqref{eq:negtrans}.

For spin \(2\), in \(\vartheta,\phip\), put
\begin{equation}\label{eq:Hdata}
 D_T=(H_+[\p_r^4 U(T,r_+)])|_{r_-},\qquad
 P_-=\sum_{m=-2}^2 \aaamp_m p_m(r_-)\,{}_2Y_{2m}.
\end{equation}
By \cref{lem:Jac}, also with angular and \(T\p_T\) derivatives,
\begin{equation}\label{eq:posstat}
 \Pi D_T=0,\qquad D_T=T^{-q}P_-+O(T^{-q-\delta}).
\end{equation}
Furthermore
\begin{equation}\label{eq:posdyn}
 G_+=G_+|_{r_-}+O(y),\qquad
 \Pi G_+|_{r_-}=-\tfrac83 q M^2 d_*^3 \aaamp_0\,{}_2Y_{20}.
\end{equation}
Indeed \(\p_r^4G_+\) satisfies a negative-spin equation with polynomial source. Near \(r_-\) divide by the Jacobi solution \(H\ne0\). The integrating factor \(\Delta^3\e^{2\ii m\Lambda}H^2\) gives an \(O(y^2)\) right side, hence \(\p_r^4G_+=O(y^{-2})\) with symbol derivatives. Four integrations give the first estimate.

For \(m=0\) the degree-three source and a particular solution are multiples of \(\Delta^2\), and the homogeneous correction vanishes at \(r_-\) by \eqref{eq:staticminuszero}. In degree two the coefficient \(F\) of \(G_+\) obeys
\[
       (-\Delta F'+4(r-M)F)'=q \aaamp_0\big(-2\Kr(\Delta^2)'+6r\Delta^2\big).
\]
By \eqref{eq:jets} at \(j=0,1\), \(F(r_+)=4q\Kr_+d_*^3\aaamp_0/3\). Integration gives
\[
             4d_*(F(r_+)+F(r_-))=10q \aaamp_0\int_{r_-}^{r_+}r\Delta^2\,\dd r
                         =\tfrac{32}3 q M d_*^5 \aaamp_0 ,
\]
proving \eqref{eq:posdyn}.

\Needspace{9\baselineskip}
\section{The one-ended optical development}\label{sec:optical}

\subsection{Normalization}

On \(\mathcal S=\{r=r_b\}\) of \cref{sec:slab} set \(x=t\) and \(\theta=(\vartheta,\phi-\Omega t)\). The future increasing optical functions \(u,v\) have initial values \(-x,x\), respectively. We transport \(\theta\) along the generators of \(u=\mathrm{const}\). In the double null gauge of \cite[Sec.~7]{OAK} we write
\begin{equation}\label{eq:gauge}
 \begin{gathered}
 y_0=u,\quad y_1=v,\qquad \sigma=u+v,\qquad x=(v-u)/2,\qquad
 \varrho=\varrho_0\e^{-\kappa\sigma},\\
 g=-2\an\,\dd u\,\dd v+
   \gamma_{AB}(\dd\theta^A-\shB^A\dd u)(\dd\theta^B-\shB^B\dd u),\qquad
 \an=\varrho A ,\\
 \shB_0=\shB,\quad \shB_1=0,\qquad L_i=\p_{y_i}+\shB_i,\quad
 \mathcal L_i=\p_{y_i}+\lie_{\shB_i}.
 \end{gathered}
\end{equation}
Here \(i\ne j\) in two-direction equations. Angular operations use \(\gamma\), including the index raised between two covariant forms. Write \(K\) for Gaussian curvature and set
\begin{equation}\label{eq:geom}
 \begin{gathered}
 \chi_i=\tfrac12\mathcal L_i\gamma,\quad \tau_i=\tr_\gamma\chi_i,\quad
 \ell_i=L_i\log\an,\qquad \beta_i=\diver\chi_i-\dd\tau_i,\\
 \xi_0+\xi_1=\dd\log A,\qquad
 \xi_0-\xi_1=-\an^{-1}\gamma\,\p_v \shB .
 \end{gathered}
\end{equation}

To determine the phases take on Kerr \(u=f-t,\ v=f+t,\ f|_{r_b}=0\) with
\[
 f_r=\frac \Kr\Delta
        \sqrt{1-\frac{\Delta}{\Kr^2}(a^2\sin^2\vartheta+f_\vartheta^2)} .
\]
Rationalization after subtracting \(r_*(r)-r_*(r_b)\) gives a smooth first-order equation down to \(r_-\). Characteristics on this short interval give \(f=-(2\kappa)^{-1}\log((r-r_-)/\varrho_0)+F\), with smooth axisymmetric \(F\) vanishing at \(r_b\) and uniformly bounded as \(\varrho_0\) decreases. Thus \(r-r_-\) is \(\varrho\) times a smooth positive factor. Both corotating shifts are \(O(\varrho)\) since \(g^{t\phi}-\Omega g^{tt}=O(1)\), \(f_\vartheta\) is bounded and \(\an=(2g^{tt})^{-1}\). Transport by \(L_1\) is smooth in \(\varrho\) and the limiting metric positive since \(r_\vartheta=O(\varrho)\) on cuts. The Kerr profiles depend only on \(\varrho,\theta\), with angular and optical bounds \cite[Lemma~7.1]{OAK}
\begin{equation}\label{eq:optprofile}
 \begin{split}
 A^\bgK,\gamma^\bgK,\ (A^\bgK)^{-1},(\gamma^\bgK)^{-1},\xi_i^\bgK
       &\text{ are smooth and bounded},\\
 \shB^\bgK,\quad\ell_i^\bgK+\kappa,\quad\chi_i^\bgK,\quad\beta_i^\bgK
       &=O(\varrho).
 \end{split}
\end{equation}
Since \(r_*-f,\ \Lambda-\Omega f\) are smooth and the angular transport axial, there are axial diffeomorphisms \(\Theta_\pm\) with
\begin{equation}\label{eq:phases}
 \begin{split}
 V&=v+\psi(\varrho,\theta),\\
 (\vartheta,\phip)&=\mathsf R_{\Omega v}\Theta_+(\theta)+O(\varrho),\\
 (\vartheta,\varphi_-)&=\mathsf R_{-\Omega u}\Theta_-(\theta)+O(\varrho),
 \end{split}
\end{equation}
on Kerr, where \(\mathsf R_s\) rotates by \(s\), and \(\psi\) and the errors after undoing the rotations are smooth.

\subsection{The null equations}

For angular vectors \(E,H\), Koszul's formula gives
\begin{equation}\label{eq:koszul}
 \begin{aligned}
 \nabla^g_{L_i}L_i&=\ell_i L_i,&
 \nabla^g_E L_i&=\chi_i(E)^\sharp+\xi_i(E)L_i,\\
 \nabla^g_{L_i}L_j&=\an\xi_i^\sharp,&
 \nabla^g_E H&=\nabla_E H+
       \an^{-1}\big(\chi_i(E,H)L_j+\chi_j(E,H)L_i\big).
 \end{aligned}
\end{equation}
Thus \([L_i,L_j]=\an(\xi_i-\xi_j)^\sharp\). For the trace-free tidal tensor \(\alpha_i(E,H)=g(R^g(L_i,E)L_i,H)\) the null equations are \cite[(7.12)--(7.15)]{OAK}
\begin{align}
 \mathcal L_i\chi_i&=\alpha_i+\ell_i\chi_i+\chi_i\chi_i,\qquad
   (L_i+\kappa)(\tau_i/A)=-|\chi_i|^2/A,\label{eq:ray}\\
 \mathcal L_j\chi_i&=\mathcal M_j\chi_i+\varrho F_j,\qquad
 \mathcal M_j H=-\tfrac12((\tr_\gamma H)\chi_j+\tau_j H)+H\chi_j+\chi_j H,
                                                        \label{eq:cross}\\
 F_j&=A(\sym\nabla\xi_j+\xi_j^{\otimes2}-\tfrac12 K\gamma),\nonumber\\
 L_j\ell_i&=\an(K+2\xi_i\cdot\xi_j-|\xi_i|^2)-\chi_i:\chi_j+\tau_i\tau_j,
                                                     \label{eq:ell}\\
 \mathcal L_i\xi_j&=\beta_i+\tau_i\xi_i,\qquad
 L_i K=\diver\beta_i-\tau_i K .\label{eq:xi}
\end{align}
Here \(\sym\) averages. We also have
\begin{equation}\label{eq:alphacross}
       \mathcal L_j\alpha_i=\mathcal M_j\alpha_i+\varrho S_i+
                               \chi_i*\chi_i*\chi_j,
\end{equation}
where \(*\) denotes angular contractions and \(S_i\) is smooth in \(\gamma^{\pm1},A,\xi_k,\chi_k,\ell_k\) with up to two angular derivatives (three on \(\gamma\)). Indeed apply \(\mathcal L_j\) to \(\mathcal L_i\chi_i-\ell_i\chi_i-\chi_i\chi_i\). The bracket carries \(\varrho\), the \(\ell_i\mathcal M_j\chi_i\) terms cancel and \(\mathcal L_i\gamma^{-1}=-2\chi_i^{\sharp\sharp}\). Equations \eqref{eq:cross} and \eqref{eq:ell} then leave the cubic type modulo \(\varrho\), while \eqref{eq:xi} controls \(\mathcal L_i F_j\).

\subsection{Estimates from one end}\label{sec:oneend}

Let \(\delta\) denote actual minus Kerr in the labels of \eqref{eq:gauge}. We apply the local estimates of \cite{OAK} on a half-cylinder.

\begin{proposition}\label[proposition]{prop:wedge}
For \(\varrho_0\) sufficiently small and \(R_0\) sufficiently large the development contains
\begin{equation}\label{eq:wedge}
                    \sigma\ge0,\qquad u<-R_0,\qquad \theta\in\sph .
\end{equation}
In these coordinates \(A^{\pm1},\gamma^{\pm1}\) are uniformly bounded in angular \(H^6\), \(\xi_i\) in \(H^5\). There are bounded functions \(g_i(y_i)\), with summable unit-interval suprema, such that
\begin{equation}\label{eq:envel}
 \|\chi_i,\ell_i+\kappa\|_{H^4}+\|\shB_i\|_{H^5}
 +\|\mathcal L_i\chi_i,L_i\ell_i,\p_{y_i} \shB_i\|_{H^2}
                                      \le C(\varrho+g_i(y_i)).
\end{equation}
On \(v\le T\) every fixed derivative of \(A^{\pm1},\gamma^{\pm1},\shB,\xi_i,\chi_i,\ell_i\) is \(O(\e^{o(T)})\). For any fixed \(C>0\), on
\begin{equation}\label{eq:log}
 0\le\sigma,\qquad u\le -T+C\log T,\qquad v\le T+C\log T ,
\end{equation}

the differences are \(O(E_T)\) in every fixed \(C^k\) norm with \(E_T=T^{-2-\epsilon}\) for a common \(\epsilon>0\).
\end{proposition}

\begin{proof}
The past base of \((u,v)\) on \(\mathcal S\) lies in \(-u\le x\le v\). By \cref{sec:slab} all fixed difference jets there are \(O(x^{-2-\eta})\). The optical equations determine normal derivatives noncharacteristically at fixed \(\varrho_0\), and differentiation at fixed rotating angle adds bounded angular derivatives. Hence the base sum \cite[(7.10)]{OAK} is arbitrarily small on \(x>R_0\) with no parameter defects.

Apply \cite[Propositions~7.4--7.5]{OAK} on finite diamonds \(u\le C_0<-R_0,\ v\le C_1,\ 0\le\sigma\le\sigma_*\). The characteristic norms (7.17)--(7.20) there restrict to the diamond. Their estimates (7.19), (7.20), (7.32) use only the base sum, vacuum equations and profile bounds (7.3), supplied here by \eqref{eq:optprofile}. The sums are uniform in the diamond. For continuation enlarge each compact diamond slightly and tilt its upper sides to \(y_i\le C_i-\epsilon'\sigma\) with small positive \(\epsilon'\), making them exiting. On finite \(\sigma\)-ranges \(\an\) stays positive. The fixed-domain bounds and restart in \cite[Propositions~7.6--7.7]{OAK} give a uniform further time from spacelike patches just before any finite terminal time, by wave evolution followed by the optical equations. Constraints propagate in the patch domain of dependence. Uniqueness and monotone exhaustion give \eqref{eq:wedge} and \eqref{eq:envel}.

For high derivatives use \cite[(7.38)--(7.49)]{OAK} with \(s=\sigma/2,\ y_d=u,\ y_l=v,\ U=-R_0\). The damping weight in (7.44) is
\[
 \exp\{-2\delta_h\sigma-2K_0(u+B_{\rm cut})_+-2K_0\min(s,S_0)\}
\]
where for any \(\delta_h>0\) the summable tails give fixed \(B_{\rm cut},S_0\). On \(v\le T\) the base has length \(O(T)\) and the last two losses are bounded independently of \(T\). Recovery in (7.46)--(7.49) uses bounded line integrals of \(\varrho+g_i\) and polynomial path lengths. Arbitrary \(\delta_h\) gives \(\e^{o(T)}\). On \eqref{eq:log} the base and paths have length \(O(\log T)\), \(u+B_{\rm cut}<0\) and \(\sigma\le2C\log T\), giving \(T^{o(1)}\) at each fixed order. The local base sum and angular embedding bound low differences by \(O(T^{-2-\eta}\log T)\). Interpolation with higher orders, one-sided at the base and on a slightly larger diamond elsewhere, gives \(\epsilon=\eta/2\).

To see the inclusion in the maximal development, join the exterior of \cref{sec:outerh} across \(r_a\) to \cref{sec:slab}, then to the wedge at \(\mathcal S\), retaining short spacelike collars of agreement by uniqueness. In the wedge \(\sigma\) is temporal, \(|\dd x/\dd\sigma|\le1/2\), and angular speeds are bounded on compact diamonds. Both \(u,v\) decrease to the past in the weak sense, so past curves reach the stated base interval. Choose \(R_0\) above the slab cutoff, which cannot be crossed to the past by the choice of \(C\). The slab then leads to the exterior and the original data. Leaving unused interface ends open on the past side and adjoining a Cauchy collar elsewhere gives a Cauchy development, hence the required embedding. Past curves from the escaping exterior remain there down to the data and cannot reach the wedge.
\end{proof}

\subsection{The regular boundary coordinates}\label{sec:regular}

Set \(X=\e^{-\kappa v}\), \(\wi=-X\). In \eqref{eq:gauge} replace \(v\) by \(\wi\) and \(\an\) by
\[
                 \ar=\frac{\an}{\kappa X}=\frac{\varrho_0}{\kappa}\e^{-\kappa u}A .
\]
On compact \(u\)-intervals \eqref{eq:envel} makes
\[
 \p_v\gamma=2\chi_1,\qquad\p_v\log A=\ell_1+\kappa,\qquad
 \p_v\shB=\an(\xi_1-\xi_0)^\sharp
\]
integrable through two angular derivatives. Thus \(\ar,\gamma,\shB\) extend continuously to \(\wi=0\), the first two positive, with a common local \(L^1(\dd\wi)\) bound on transverse derivatives. Write \(\infty\) for limits there. In particular \(\shB-\shB_\infty=O(\varrho)\) through two angular derivatives and all \(u,\theta\) derivatives of \(\shB\) converge by subexponential growth. The identities \(\mathcal L_0\gamma=2\chi_0,\ L_0\log A=\ell_0+\kappa\) and \(H^2(\sph)\subset C^0\) bound \(u,\theta\) derivatives of \(\gamma,A\) through order two. Integrating \eqref{eq:cross}, \eqref{eq:ell} gives continuous limits of \(\chi_0,\ell_0\) with first angular derivatives.

On \(u\le-T\) the initial difference sum is \(O(T^{-1-\eta})\). Thus \(\gamma_\infty\) approaches the inner Kerr metric and \(\|\shB_\infty(u)\|_{C^2}\lesssim|u|^{-1-\eta}\). Following the boundary generators \(\p_u+\shB_\infty\) makes \(\shB=O(X)\) locally with two angular derivatives and leaves \(N=\p_\wi\) unchanged. We use these angles for graphs and arbitrary extensions. Attachment to the full development follows in \cref{sec:weak}.

\section{Comparison of the radiative fields}\label{sec:compare}

We compare to the exact Kerr wave solutions of \eqref{eq:affine} on the part of \eqref{eq:log} up to
\begin{equation}\label{eq:time}
        t_T=\frac{q-1}{\kappa}\log T,\qquad
        \sigma=t_T,\qquad \varrho=\varrho_0 T^{1-q},
\end{equation}
using the original labels of \eqref{eq:gauge}, large fixed \(C\) and constants depending on \(\varrho_0\). Beyond this surface the cross equations will propagate the two signals separately.

\subsection{Comparison in the optical frame}

For \(i=1,0\) take optical frames \((L_i,\an^{-1}L_j,m_i,\bar m_i)\) of the same spacetime orientation. Choose the unit complex angular vectors by the positive bundle map from a reference sphere, preserving patch transitions. On Kerr transform these frames to
\begin{equation}\label{eq:adaptK}
 \begin{array}{ll}
 i=1:& (\Delta l_{\kin},\ \Delta^{-1}n_{\kin},\ m_{\kin}),\\
 i=0:& (-2\Sigma n_{\kin},\ -l_{\kin}/(2\Sigma),\ (\rho/\bar\rho)\bar m_{\kin}).
 \end{array}
\end{equation}
The spin lifts are
\begin{equation}\label{eq:matrix}
          o'=\mathfrak c o+\varrho z_0\iota,\qquad
          \iota'=\mathfrak b o+\mathfrak e\iota,\qquad \mathfrak c\mathfrak e-\varrho z_0\mathfrak b=1
\end{equation}
with smooth bounded coefficients and \(\mathfrak c,\mathfrak e\ne0\) down to zero. Indeed \(\Delta f_r=\Kr+O(\varrho)\) and \(a-\Omega\Kr=O(\varrho)\) give first legs \(2\Kr_- L_i+O(\varrho)\), including angular projections \(O(\varrho)\). By nullity their \(L_j\) coefficients are \(O(\varrho)\). The second legs have bounded \(L_i\) and angular parts and \(L_j\) part \(O(\varrho^{-1})\), hence smooth optical frame coefficients. The first angular projection determines \(\varrho z_0\overline{\mathfrak c}\).

In axial polar frames the matrix depends only on \(\varrho\) and latitude. At the poles use the same phase on both sides of each row, multiplying the positive angular vector by \(\e^{\pm\ii\theta^2}\) at north and south respectively, with signs reversed for negative orientation. These phases give smooth frames since \(\phi-\theta^2-\Omega t\) is smooth and axial and the polar map an axial diffeomorphism. The divided first angular projections are smooth as well.

Apply \eqref{eq:matrix} to the actual frames and rotate by \eqref{eq:Q}. Denote the resulting \(\Psi_0^\qq\) by \(Z_i\). The corresponding exact Kerr solutions in profile coordinates are \(Z_1^a=U_T^a,\ Z_0^a=4Z_T^a\) by \eqref{eq:adaptK}.

\begin{proposition}\label[proposition]{prop:comparison}
For all large \(T\) the rotations are defined throughout the indicated region. For some \(\delta>0\),
\begin{align}
 Z_i&=Z_i^a+O(T^{-q-1-\delta}),\label{eq:Zcomp}\\
 Z_i&=-\mathfrak c_i^4\,(\alpha_i-\alpha_i^\bgK)(m_i^\bgK,m_i^\bgK)+O(\varrho E_T),
                                                       \label{eq:Zread}
\end{align}
where \(\mathfrak c_i\) denotes \(\mathfrak c\) in \eqref{eq:matrix} for the corresponding direction. Both estimates hold with any prescribed finite number of derivatives.
\end{proposition}

\begin{proof}
On past caps from \(\mathcal S\) assume for sufficiently high fixed \(k_*\) and small \(\epsilon_*\)
\begin{equation}\label{eq:tmp}
                 |\p^{\le k_*}\delta\chi_i|\le \epsilon_* \varrho,\qquad i=0,1,
\end{equation}
with ordinary coordinate derivatives. Independently \cref{prop:wedge} bounds undivided differences through each fixed order by \(O(E_T)\). We estimate the rotated equation, compare its solutions and then improve \eqref{eq:tmp}.

\paragraph{Frame estimates.}
In the optical frame, evaluated on \(L_i,L_j\) and bounded angular vectors, the connection satisfies
\begin{equation}\label{eq:scales1}
 \begin{array}{c|ccc}
       &a&b&c\\ \hline
 \text{size}&1&\varrho&1\\
 \text{difference}& E_T&E_T&E_T/\varrho .
 \end{array}
\end{equation}
Indeed \(b,c\) use the angular parts of the derivatives of \(L_i,\an^{-1}L_j\), respectively, and \(a\) uses \(\ell,\xi\) and the angular connection by \eqref{eq:koszul}. Similarly
\begin{equation}\label{eq:scales2}
 \begin{array}{c|ccccc}
       &\Psi_0&\Psi_1&\Psi_2&\Psi_3&\Psi_4\\ \hline
 \text{size}&\varrho&\varrho&1&1&\varrho^{-1}\\
 \text{difference}&E_T&E_T&E_T&E_T/\varrho&E_T/\varrho^2 .
 \end{array}
\end{equation}
through order \(k_*-2\). For the extremes use \eqref{eq:ray}, for the odd components Codazzi, giving \(\nabla\chi_i+\xi_i*\chi_i\) or its \(j\) analogue divided by \(\an\). In the middle only \(\chi_i*\chi_j/\an\) is divided by \eqref{eq:koszul} and \eqref{eq:cross}, with both factors \(O(\varrho)\).

These bounds persist under \eqref{eq:matrix} by differentiated conjugation and expansion in the four slots, each increase of the curvature index costing a factor \(\varrho\). Now Kerr has only a nonzero middle component bounded away from zero. Moreover \(\delta\Psi_1/\varrho\) is small by \eqref{eq:tmp}, including the contribution of \(\Psi_0\) by \eqref{eq:ray}. Set \(z=\varrho\zeta\) in \eqref{eq:Q} and divide by \(\varrho\). The uniformly simple root satisfies \(\zeta=O(\epsilon_*+E_T),\ z=O(E_T)\) also with derivatives, since the scaled coefficients are bounded and the constant term is also \(O(E_T/\varrho)\). Thus \eqref{eq:scales1} persists and \(\delta P_*=O(E_T)\). Only \(\mathfrak c_i^4\delta\Psi_0\) in the optical frame lacks an extra \(\varrho\). Replacing \(m_i\) by \(m_i^\bgK\) costs \(O(\varrho E_T)\), proving \eqref{eq:Zread}.

\paragraph{The equation.}
Multiply \eqref{eq:exactT} by \(\an\) in the final frame and write \(\mathcal P_i\) for the corresponding Kerr operator. In ordinary optical derivatives,
\begin{equation}\label{eq:operator}
                \mathcal P_i Z_i=O(E_T)\,\mathrm{Diff}^2 Z_i
\end{equation}
with \(k_*-5\) coefficient derivatives. The bounded vectors \(l,\varrho n\) have errors \(O(E_T)\), while \(m\) has error \(O(E_T/\varrho)\) since the rotation fixes \(n\) and adds \(zn\) to \(m\). In the first product \(a_l,b_{\bar m},\bar b_m,l\log P_*\) have errors \(O(E_T)\) by \eqref{eq:scales1}, using the factor \(\varrho\) on \(b\). So do \(\varrho a_n,\varrho c_m\) and \(l\log\varrho\) from commuting the multiplier. In the angular product each factor is bounded with error \(O(E_T/\varrho)\), including \(b_n,c_l\), absorbed by the outside \(\varrho\).

For any fixed angular spin connection with parallel optical identification,
\begin{equation}\label{eq:optprofileT}
 \mathcal P_i=(L_i^\bgK+2\kappa)L_j^\bgK
       -\tfrac12\an^\bgK\Delta_{\gamma^\bgK}
                         +\varrho\,\mathrm{Diff}^1
\end{equation}
with smooth coefficients down to zero. Since the unmultiplied principal symbol is \(-g^{-1}/2\), for \(i=1\) the operator is \(\an^\bgK\cT_+/(2\Sigma)\). In polar coordinates
\[
  \p_r\big|_{V,\vartheta,\phip}=\frac{2\Kr}{\Delta}\p_u+O(1),\quad
  \p_V=-\p_u+\p_v-\Omega\p_{\theta^2},\qquad
  \p_{\phip}=\p_{\theta^2}
\]
with smooth remainder in \(\varrho,\theta\). The multiplier is \(-\Delta/(4\Kr^2)+O(\varrho^2)\). The only singular first-order coefficient before multiplication is \(4\Kr\Delta'/\Delta\) on \(\p_u\), half from differentiating the radial coefficient and half from \(\Delta'\p_r\). This gives \(2\kappa\p_u\) at the limit. Replacing coordinate derivatives by \(L_i^\bgK\) changes lower terms by \(O(\varrho)\). Reflection in \eqref{eq:adaptK} interchanges \(u,v\), with axial identifications differing by maps of longitudinal derivatives \(O(\varrho)\). The pole phases are constant along limiting generators, so \eqref{eq:scales1} in smooth frames extends the formula across the axes.

\paragraph{Energy on the Kerr profile.}
For smooth sections on these caps,
\begin{equation}\label{eq:optprofileest}
 \|h\|_{C^k}\le C_{k,\nu}\e^{\nu\sigma_{\max}}
       \left(\|\p^{\le k+4}h|_{\mathcal S}\|_{C^0}
                       +\|\mathcal P_i h\|_{C^{k+3}}\right),
                  \qquad \nu>0,
\end{equation}
where initial jets precede restriction. Suppress \(\bgK\), write \(\varrho c L_i\) for the \(L_i\) term in the remainder of \eqref{eq:optprofileT}, and set \(H=L_j h+\varrho c h\). Then
\begin{align*}
 (L_i+2\kappa)H-\tfrac12\an\Delta_\gamma h
       &=\mathcal P_i h+O(\varrho)(H,\nabla h,h),\\
 L_j h&=H-\varrho c h .
\end{align*}
Commute the system through \(m=k+2\) coordinate and angular covariant derivatives. Each differentiated shift carries \(\varrho\), so new errors are \(O(\varrho)\) times derivatives through \(m\) of \(H,h,\nabla h\) in the first equation and of \(h\) in the second. The angular derivative of the latter error is bounded using \(h,\nabla h\) at the same orders.

Pair the first equation for each commuted pair \(H',h'\) with \(2H'\) and use the second in angular integration by parts. The currents in directions \(i,j\) are \( |H'|^2,\ \tfrac12\an|\nabla h'|^2+\epsilon_0^2|h'|^2\). Damping is \(4\kappa\) for the first and \(\kappa+O(\varrho)\) on the angular energy from \(L_j\an\). Longitudinal metric derivatives and angular \(\dd\an\) cost \(O(\varrho)\). With \(\mathcal E\) the sum of integrated currents, the cost is at most
\[
       (C\epsilon_0+C_{m,\epsilon_0}\sqrt \varrho)\mathcal E
          +C_{\epsilon_0}\|\p^{\le m}\mathcal P_i h\|_{L^2(\sph)}^2 ,
\]
including \(C\epsilon_0\) for the mixed \(\epsilon_0^2 h'H'\) term. Integrate over the past triangle after weighting by
\(
 \exp(-C'\epsilon_0\sigma-C'_{m,\epsilon_0}\int_0^\sigma\sqrt{\varrho_0\e^{-\kappa s}}\dd s)
\)
with sufficiently large constants. All upper fluxes are nonnegative and the flux at fixed \(y_i\) controls \(H'\) in \(L^2(\dd y_j\,\dd\theta)\). Integrating the second equation along \(j\) costs an integrable \(O(\varrho)\) coefficient and at most \(\sqrt{\sigma_{\max}}\) on this flux. Angular embedding and arbitrary small \(\epsilon_0\) give \eqref{eq:optprofileest}.

\paragraph{Initial comparison and continuation.}
On \(\mathcal S\) the charts and the frames \eqref{eq:adaptK}, \eqref{eq:UW} after boosts and phases agree to \(O(E_T)\) in fixed jets. Since \(\varrho=\varrho_0\) there, the relative frame estimate following \eqref{eq:scaled} applies to both rotations that eliminate the odd component. The frame and differentiation changes on the initial fields thus cost \(O(E_T T^{-q})\) by \eqref{eq:Ulaw} and \eqref{eq:minuslaw}. Since \(V=T+O(\log T)\), \cref{lem:match} gives
\begin{equation}\label{eq:initialZ}
                   \p^{\le k}(Z_i-Z_i^a)|_{\mathcal S}
                                  =O_k(T^{-q-1-\delta}).
\end{equation}
Throughout the cap \(Z_i^a=O(T^{-q})\) with fixed derivatives by \eqref{eq:affine}--\eqref{eq:posdyn} and \eqref{eq:phases}. For arbitrary \(\nu'>0\), \eqref{eq:optprofileest} and \eqref{eq:operator} yield
\[
       \|Z_i\|_{C^k}\le C_{k,\nu'} T^{\nu'}
               \big(T^{-q}+ E_T\|Z_i\|_{C^{k+5}}\big).
\]
Iterate from the high-order \(O(E_T)\) bound, choosing \(k_*\) large enough that the accumulated \(T^{\nu'}E_T\) factors absorb the initial loss. This gives \(O(T^{-q+\nu'})\) at each required lower order. Applying \eqref{eq:optprofileest} to \(Z_i-Z_i^a\) with \eqref{eq:initialZ} and small \(\nu'\) now proves \eqref{eq:Zcomp} under \eqref{eq:tmp}.

The trace and screen changes in \eqref{eq:Zread} cost \(O(\varrho E_T)\), so the estimate controls the full tidal difference. Subtract \eqref{eq:ray} and integrate along \(i\) with damping \(\kappa\), additional coefficients \(O(\varrho+E_T)\), and shift and lapse errors \(O(\varrho E_T)\). Since \(\e^{-\kappa\sigma}=\varrho/\varrho_0\) the initial \(O(E_T)\) term gives
\begin{equation}\label{eq:improve}
          |\delta\chi_i|\le C\big(T^{-q}+\varrho(1+\sigma)E_T\big).
\end{equation}
Thus \(\delta\chi_i/\varrho=O(T^{-1})\) up to \(t_T\). Every fixed higher derivative is independently \(O(E_T T^{q-1})\) by \cref{prop:wedge}. Interpolation at sufficiently high orders gives \(o(1)\) through \(k_*\), directly for \(\sigma\le1\) and on one-sided unit neighborhoods elsewhere. This improves \eqref{eq:tmp} and proves the proposition by continuation.
\end{proof}

\subsection{The two null second fundamental forms}\label{sec:read}

At \(\varrho=0\) define \(\mathscr D_i f\) as the real trace-free symmetric tensor for \(\gamma^\bgK(0,\theta)\) whose component on \((m_i^\bgK,m_i^\bgK)\) is \(-\mathfrak c_i^{-4} f\). This identification and its inverse are uniformly bounded. For polar modes \(f=\sum f_m\) set
\begin{align}
 \mathscr R_i(s) f
    &=\mathscr D_i\left[\sum_m \e^{\ii m\omega_i s}
                                      f_m(\Theta_{\pm}(\theta))\right],
       &\omega_1&=\Omega,\quad \omega_0=-\Omega,\label{eq:Rop}\\
 \mathscr H_i(s) f
    &=\int_0^\infty\e^{-\kappa t}\mathscr R_i(s-t) f\,\dd t .
                                                       \label{eq:Hop}
\end{align}
Use \(\Theta_+\) for \(i=1\), \(\Theta_-\) for \(i=0\) and the phases of \eqref{eq:adaptK} on the entire sum. Both fields have period \(P_{\rm rot}=2\pi/|\Omega|\), with multiplier \((\kappa+\ii m\omega_i)^{-1}\) for \(\mathscr H_i\) before real identification. Put
\begin{equation}\label{eq:signals}
 \begin{split}
 f_0(T)&=4T^{-q-1}\sum \mathfrak b_m\,{}_{-2}Y_{2m},\\
 f_1(T)&=\begin{cases}
     T^{-q}P_- ,& P_-\ne0,\\
     D_T+T^{-q-1}G_+|_{r_-},& P_-=0 .
 \end{cases}
 \end{split}
\end{equation}
Set \(\nu_0=q+1\) and \(\nu_1=q\) if \(P_-\ne0\), \(q+1\) otherwise. When \(P_-=0\) only \(\aaamp_0\) is nonzero, so \(G_+|_{r_-}\) is the invariant quadrupole of \eqref{eq:posdyn}. The \(D_T\) term can still exceed order \(T^{-\nu_1}\).

\begin{lemma}\label[lemma]{lem:read}
On \(\sigma=t_T\) with \(v=T\) for \(i=1\), or \(-u=T\) for \(i=0\), we have
\begin{align}
 \delta\alpha_i&=\mathscr R_i(y_i) f_i(T)+O(T^{-\nu_i-\delta}),\label{eq:readal}\\
 \delta\chi_i&=\mathscr H_i(y_i) f_i(T)+O(T^{-\nu_i-\delta}) .\label{eq:readchi}
\end{align}
The errors hold in each fixed angular order, for some \(\delta>0\).
\end{lemma}

\begin{proof}
Keep the terminal \(T\) fixed along the preceding \(i\)-segment of length \(t_T\). Equations \eqref{eq:phases}, \eqref{eq:affine} and \cref{prop:comparison} give \eqref{eq:readal} there with error \(O(T^{-\nu_i-\delta}+\varrho E_T+\varrho T^{-q})\). For \(i=0\) use \eqref{eq:negtrans} and the factor \(\Delta^2\) on stationary and \(V-T\) terms. For \(i=1\), replacing the polynomial extension by its limit costs \(O(\varrho T^{-q})\) by \cref{lem:Jac}. The \(V-T\) term has factor \(\Delta^2\) if \(P_-=0\) and is \(O(T^{-q-1}\log T)\) otherwise. Limiting screen, spin and trace replacements are covered by the two \(\varrho\) errors, giving \eqref{eq:readal} at the endpoint.

In fixed angles \eqref{eq:ray} gives \((\p_{y_i}+\kappa)\delta\chi_i=\delta\alpha_i+O(\varrho E_T)\). Indeed \(\lie_{\shB_i^\bgK}\delta\chi_i+\lie_{\delta\shB_i}\chi_i\) and the lapse and quadratic terms have this bound by \eqref{eq:tmp} and \cref{prop:wedge}. Damping bounds the initial and \(\varrho\) errors by \(C(1+t_T)T^{1-q}(E_T+T^{-q})\), and extending the integral to infinity costs \(O(T^{1-2q})\). Both are \(O(T^{-q-1-\delta})\) for small \(\delta>0\), proving \eqref{eq:readchi}.
\end{proof}

\section{Mass inflation and the null singularity}\label{sec:mass}

Each point uses the comparison twice, with different times \(T=v\) for \(i=1\) and \(T=-u\) for \(i=0\) (\cref{fig:transfer}). The second fundamental forms then propagate in the transverse directions.

\begin{figure}[htbp]
\centering
\includegraphics[width=.74\linewidth]{null-transport.pdf}
\caption{Past triangle in \((x,\sigma/2)\). The left and right shaded triangles determine \(\chi_0\) and \(\chi_1\), respectively. The two transports end at the same sphere.}
\label{fig:transfer}
\end{figure}

\subsection{Transport to the same sphere}

At fixed \(y_i\) let \(\mathscr U_i(y_j,T)\) evolve angular two-tensors by \(\mathcal L_j H=\mathcal M_j H\) from \(\sigma=t_T\). The angular diffeomorphism and invertible fiber map, including pullback of indices, act with uniformly bounded norms and inverse norms on \(C^0,L^2\) by integrability of \(\|\chi_j\|_{C^0}+\|\shB_j\|_{C^1}\) in \eqref{eq:envel}.

\begin{proposition}\label[proposition]{prop:transport}
For \(\sigma\ge t_T\) in \eqref{eq:wedge},
\begin{align}
 \chi_i &=\chi_i^\bgK+
       \mathscr U_i(y_j,T)\mathscr H_i(y_i) f_i(T)+O(T^{-\nu_i-\delta}),\label{eq:postchi}\\
 \alpha_i&=\alpha_i^\bgK+
       \mathscr U_i(y_j,T)\mathscr R_i(y_i) f_i(T)+O(T^{-\nu_i-\delta}).
                                                        \label{eq:postal}
\end{align}
The errors are in \(C^0\). For \(i=0\) the angular map is identity and fiber maps are \(I+o(1)\) uniformly as \(T\to\infty\), including at \(v=\infty\). For \(i=1\) maps and inverses converge uniformly on compact \(u\)-intervals to the transport on \(\wi=0\) from \(-\infty\) to \(u\), with \(C^1\) angular map convergence.
\end{proposition}

\begin{proof}
Subtract Kerr in \eqref{eq:cross}, keeping the actual homogeneous evolution. Through \(\sigma=C_1\log T\) for large fixed \(C_1\), \cref{prop:wedge} bounds the source difference by \(O(\varrho E_T)\), since the shift error acts on an \(O(\varrho)\) profile. Later use \(O(\varrho)\). The integrated error \(O(T^{1-q}E_T+T^{-\kappa C_1})=O(T^{-q-1-\delta})\) gives \eqref{eq:postchi} by \cref{lem:read}, hence \(|\chi_i|\lesssim\varrho+T^{-q}\). In \eqref{eq:alphacross} the same bounds apply to the \(\varrho S_i\) terms by \eqref{eq:xi} and angular regularity. Both cubic integrals together cost
\[
 C\sup_{\sigma\ge t_T}(\varrho+T^{-q})^2
     \int_{\sigma\ge t_T}(\varrho+g_j)\,\dd y_j
                        \lesssim T^{2-2q},
\]
which suffices even for \(q=4\).

For \(i=0\) the shift vanishes and the integral in \eqref{eq:envel} from \(v=T+t_T\) tends to zero. For \(i=1\) the integral from \(u=-T+t_T\) to \(-L\) is \(O(T^{1-q}+\int_{-\infty}^{-L}g_0)\). Apply continuous dependence of flows and linear evolution on the remaining compact interval using \cref{sec:regular}, then let \(L\to\infty\).
\end{proof}

\subsection{Overlap of the two signals}

For a nonzero spin quadrupole \(f\), integrating \(|\mathscr H_i(s)f|^2\) or \(|\mathscr R_i(s)f|^2\) over one period gives a positive function on a dense open set. By uniform invertibility of \(\mathscr D_i\), it suffices to integrate the squared modulus of the complex component. Orthogonality gives a sum of squared harmonic moduli with positive weights. Each nonzero harmonic, and the quadrupole at each fixed phase, is real analytic in local analytic spin frames and nonzero on a dense open set. With both \(m=\pm2\) coefficients nonzero the period integral has positive minimum, since their moduli are proportional to \((1\pm\cos\vartheta)^2\).

For \(i=0\), \cref{prop:transport} and \eqref{eq:envel} give limits as \(v\to\infty\), with
\begin{equation}\label{eq:zeroas}
 |u|^{q+1}(\chi_{0,\infty},\alpha_{0,\infty})
       =(\mathscr H_0(u)f,\mathscr R_0(u)f)+o(1),
       \qquad f=4\sum \mathfrak b_m\,{}_{-2}Y_{2m}\ne0,
\end{equation}
as \(u\to-\infty\). The leading \(L^2\) norm of the curvature has positive minimum over phase. Choose \(u_b\) sufficiently negative that \(\alpha_{0,\infty}\) is nonzero on each sphere for \(u<u_b\). Integrate \eqref{eq:ray} in \(u\) at fixed \(v\), let \(v\to\infty\) and then send the starting point to \(-\infty\) using boundedness. Along a limiting generator \(\theta(s)\),
\begin{equation}\label{eq:negative0}
 \frac{\tau_{0,\infty}}{A_\infty}(u,\theta(u))=
     -\int_{-\infty}^u \e^{-\kappa(u-s)}
             \frac{|\chi_{0,\infty}|^2}{A_\infty}(s,\theta(s))\,\dd s .
\end{equation}
Thus \(\tau_{0,\infty}<0\) on an open patch of every sphere by propagation from an early period of \eqref{eq:zeroas}. If \(\aaamp_2\aaamp_{-2}\ne0\) this holds everywhere by the positive minimum and uniform vanishing of angular drift on early periods.

For any open disk \(\mathcal V\) with smooth positive angular measure and a small closed neighborhood \(J\) of a given \(u<u_b\), uniformly on \(J\) at large \(v\),
\begin{equation}\label{eq:period}
 \int_{v-P_{\rm rot}}^v\int_{\mathcal V}|\chi_1(u,s,\theta)|^2
                    \,\dd\omega\,\dd s\ \ge\ c_{\mathcal V,J} v^{-2\nu_1}.
\end{equation}
Indeed the angular maps of \(\mathscr U_1\) carry a common smaller disk into \(\mathcal V\) throughout the period with bounded inverse Jacobians and fiber maps by \cref{prop:transport}. Change variables first, so the above period argument applies directly for \(P_-\ne0\). When \(P_-=0\), \eqref{eq:posstat} gives \(D_s=D_v+O(v^{-q-1-\delta})\) on this period. The average of \(\mathscr H_1(s)D_v\) vanishes since \(\Pi D_v=0\). The remaining average equals \(v^{-q-1}\mathscr D_1[(G_+|_{r_-})\circ\Theta_+]/\kappa\) up to smaller error and has nonzero leading \(L^2\) norm on the disk by \eqref{eq:posdyn}. Cauchy--Schwarz gives \eqref{eq:period}.

When \(\aaamp_2\aaamp_{-2}\ne0\) the estimate holds pointwise without angular integration, with \(\nu_1=q\). The rescaled main field has bounded angular derivatives, so replacing the inverse angular map by its limit costs \(o(v^{-q})\) before rescaling. By \eqref{eq:postal} this pointwise bound holds also for \(\alpha_1\) along paths with angular oscillation \(o(1)\) and \(u\) varying by \(o(1)\) in a compact interval over the period.

\subsection{Hawking mass on optical spheres}\label{sec:masscoeff}

On each fixed compact \(u\)-interval, \(|\chi_1|\lesssim v^{-q}\) by \eqref{eq:postchi}. Integration of \eqref{eq:ray} gives
\begin{equation}\label{eq:tau1}
 \frac{\tau_1}{A}(u,v,\theta)=
   \e^{-\kappa(v-v_0)}\frac{\tau_1}{A}(u,v_0,\theta)
       -\int_{v_0}^v\e^{-\kappa(v-s)}
                     \frac{|\chi_1|^2}{A}(u,s,\theta)\,\dd s .
\end{equation}
Hence \(|\tau_1|\lesssim v^{-2q}\) with positive part \(O(\e^{-\kappa v})\), and \eqref{eq:period} bounds the integral of \(-\tau_1\) on any fixed disk below by \(cv^{-2\nu_1}\). For \(\aaamp_2\aaamp_{-2}\ne0\) this gives pointwise on the sphere
\begin{equation}\label{eq:strict}
             -\tau_0\asymp 1,\qquad -\tau_1\asymp v^{-2q}
\end{equation}
locally uniformly in \(u\).

In general choose \(\mathcal V,J\) with \(\tau_0\le-c<0\) by \eqref{eq:negative0}. Elsewhere the positive part of \(\tau_0\) is \(O(\e^{-\kappa(u+v)})\) by \eqref{eq:ray} from entry. Thus the negative part of \(\tau_0\tau_1/\an\) has bounded integral, whereas the disk contributes at least \(c\e^{\kappa v}v^{-2\nu_1}\). Equation \eqref{eq:mass}, uniform nondegeneracy and a finite cover in \(u\) give
\begin{equation}\label{eq:massboth}
           c\e^{\kappa v}v^{-2\nu_1}\le m_H(S_{u,v})
                      \le C\e^{\kappa v}v^{-2q}.
\end{equation}

For \(P_-\ne0\) write \(\mathscr U_\infty(u)\) for the limit of \(\mathscr U_1\), \(\mathcal A_\infty(u)\) for the area of \(\gamma_\infty\), and put
\begin{align}
 Q(u,s,\theta)&=\int_0^\infty \e^{-\kappa t}
       \big|\mathscr U_\infty(u)\mathscr H_1(s-t)P_-\big|_{\gamma_\infty(u)}^2(\theta)\,\dd t ,
                                                     \label{eq:mcoef}\\
 \mathfrak m(u,s)&=\sqrt{\frac{\mathcal A_\infty(u)}{16\pi}}\,
       \frac{\e^{\kappa u}}{8\pi \varrho_0}
       \int_{\sph}\frac{-\tau_{0,\infty}}{A_\infty}
                         Q(u,s,\theta)\,\dd A_{\gamma_\infty} .\nonumber
\end{align}
Then \(\mathfrak m\) is continuous, strictly positive, and periodic in \(s\) with period \(P_{\rm rot}\). Locally uniformly in \(u\),
\begin{equation}\label{eq:massleading}
          m_H(S_{u,v})=\e^{\kappa v}v^{-2q}
                             \big(\mathfrak m(u,v)+o(1)\big).
\end{equation}
Indeed \(-v^{2q}\tau_1=Q(u,v,\theta)+o(1)\) by \eqref{eq:tau1} and \eqref{eq:postchi}. Setting \(t=v-s\), the part \(t\ge v/2\) is exponentially small after rescaling, and the rest bounded by \(C\e^{-\kappa t}\) with uniform replacement by limiting transport and metric on bounded intervals. Use \eqref{eq:mass} and positivity on the disk in \eqref{eq:negative0}.

For the joint limit write \(A_-,\gamma_-\) for the Kerr profiles at \(\varrho=0\). With \(f\) from \eqref{eq:zeroas},
\[
 Q^-_i(s,\theta)=\int_0^\infty\e^{-\kappa t}
                      |\mathscr H_i(s-t)F_i^-|_{\gamma_-}^2(\theta)\,\dd t,
 \qquad F_0^-=f,\quad F_1^-=P_- .
\]
For any fixed \(C_2>(3q+1)/\kappa\), in the joint limit \(-u\to\infty,\ v\to\infty,\ \sigma\ge C_2\log v\),
\begin{align}
 m_H(S_{u,v})&=\tfrac12\sqrt{\Kr_-}+o(1)
       +\frac{\e^{\kappa\sigma}}{|u|^{2q+2}v^{2q}}
                               \left(\mathfrak m_-(u,v)+o(1)\right),\label{eq:joint}\\
 \mathfrak m_-(u,v)&=\frac{\sqrt{\Kr_-}}{16\pi \varrho_0}
          \int_{\sph}\frac{Q_0^-(u,\theta) Q_1^-(v,\theta)}{A_-}\,\dd A_{\gamma_-}.
          \nonumber
\end{align}
The coefficient has positive lower and finite upper bounds since both period integrals are positive on dense open sets and the phase torus is compact.

Indeed choose \((2q+2)/\kappa<C_3<C_2-(q-1)/\kappa\). The last \(C_3\log v\) of each segment lies beyond its comparison point. Earlier contributions in \eqref{eq:ray} cost \(O(v^{-\kappa C_3})\). The squared Kerr term contributes at most
\[
       C\int_0^{C_3\log v} \e^{-\kappa t}\varrho(u,v)^2\e^{2\kappa t}\,\dd t
                  \lesssim v^{-\kappa(2 C_2-C_3)}=o(v^{-2q-2}),
\]
with mixed terms controlled by Cauchy--Schwarz. On these final segments both transports approach identity and the drift vanishes by the tails in \eqref{eq:envel}. The metric tends to \(A_-,\gamma_-\) by \cref{sec:regular}. As \(|u|/(|u|+t),v/(v-t)\) are bounded and tend to one for fixed \(t\), the negative traces times \(|u|^{2q+2},v^{2q}\) equal \(Q^-_0,Q^-_1\) at the respective phases up to \(o(1)\). The area tends to \(4\pi\Kr_-\), proving \eqref{eq:joint}. The inflation term has order one at \(\sigma=(4q+2)\log v/\kappa+O(1)\).

\subsection{Spacelike cuts and curvature}\label{sec:cuts}

Use the regular angles with \(\shB_\infty=0\) of \cref{sec:regular}. Set \(L=L_0,\ N=\p_\wi,\ \chi=\chi_1/(\kappa X),\ \ell=N\log\ar\). Then \eqref{eq:koszul} holds with \(L,N,\ar,\chi_0,\chi,\ell_0,\ell\) and the same torsions in the new angles. Locally in \(u\),
\begin{equation}\label{eq:regbounds}
 |\chi|+|\ell|\le f(\wi),\qquad f\in L^1(\dd \wi),\qquad f(\wi)=o(1/X)
\end{equation}
by the summable suprema in \eqref{eq:envel}. Other connection coefficients are bounded. Enlarging on neighboring cells gives positive continuous \(f\) for \(\wi<0\).

Assume \(\aaamp_2\aaamp_{-2}\ne0\). Write the graphs as \(u=U(\theta),\ \wi=-X(\theta)\) with bounded \(C^2\) norms of \(U\) and \(X>0\) tending to zero in \(C^2\). Nonnegativity and the Hessian bound give \(|\dd X|^2\le CX\). On \(T_A=S_A+U_A L-X_A N,\ S_A=\p_A-U_A\shB\), the induced metric \(\gamma(S_A,S_B)+\ar(U_A X_B+U_B X_A)\) is uniformly positive. Take future normals
\[
    L+V_0+\frac{|V_0|^2}{2\ar}N,\qquad
    N+V_1+\frac{|V_1|^2}{2\ar}L.
\]
At \(\dd X=0\), \(V_0=0,\ \gamma(V_1,S_A)=\ar U_A\). Both angular equations have uniformly invertible linearizations, so \(V_0=O(|\dd X|),\ V_1=O(1)\) and the negative inner product is \(\ar+o(1)\).

Tracing the negative normal components of \(\nabla^g_{T_A}T_B\) gives
\begin{equation}\label{eq:graphs}
             \tau_0+o(1),\qquad
             \frac{\tau_1}{\kappa X}+O(1+|\dd X||\chi|).
\end{equation}
Indeed against \(L,N\) the main terms are \(\chi_0(S_A,S_B),\chi(S_A,S_B)\) with errors \(O(|\nabla^2 X|+|\dd X|+|\dd X|^2|\ell|),O(1)\) by \eqref{eq:koszul}. The angular projection costs \(O(1+|\dd X||\chi|)\) since \(\p_\wi\shB\) is bounded. The inverse metric change costs \(O(|\dd X|)\), giving \eqref{eq:graphs} by \eqref{eq:regbounds}. Since \(X^{1/2}v^q\to0\) and \(|\chi_1|\lesssim v^{-q}\), the second error is \(o(X^{-1}v^{-2q})\). Equation \eqref{eq:strict} now gives \(m_H\to+\infty\).

For \(P_-\ne0\) the quadratic Weyl invariant \(\mathcal I=\Psi_0\Psi_4-4\Psi_1\Psi_3+3\Psi_2^2\) satisfies locally uniformly in \(u\)
\begin{equation}\label{eq:invariant}
            \int_{S_{u,v}}|\mathcal I|\,\dd A_\gamma
                             \asymp \e^{2\kappa v}v^{-q}.
\end{equation}
In the optical frame with first leg \(L_1\),
\[
 \an^2\mathcal I=
       \alpha_1(m_1,m_1)\alpha_0(\bar m_1,\bar m_1)
                            +O(\varrho+|\chi_1|^2).
\]
Indeed the Codazzi product after scaling is \(O(\varrho)\) and \(\an\Psi_2=O(\varrho+|\chi_0||\chi_1|)\) by \eqref{eq:cross}. Each complex component has modulus the real tensor norm divided by \(\sqrt2\). By \eqref{eq:zeroas} the limiting \(\alpha_{0,\infty}\) is nonzero on a disk on each cut, while \eqref{eq:postal} gives \(v^q\alpha_1\) up to \(o(1)\) as a continuous family nonzero on dense open sets at each phase. Compactness in cut and phase gives a positive minimum of the integrated absolute product.

For \(\aaamp_2\aaamp_{-2}\ne0\) the rest-space tidal tensor \(\mathcal E\) of any unit timelike geodesic reaching the horizon with \(u\) in a compact subinterval satisfies, at final proper time \(\lambda_*\),
\begin{equation}\label{eq:tidal}
       \int^{\lambda_*}|\mathcal E|\,\dd\lambda=\infty,\qquad
       \int^{\lambda_*}(\lambda_*-\lambda)|\mathcal E|\,\dd\lambda<\infty .
\end{equation}
We first give a velocity bound valid for every nonzero quadrupole. For future unit timelike velocity \(V_*=s_0 L+s_1 N+Y\) and acceleration \(D_*=\nabla^g_{V_*}V_*\), \(s_0=\dot u,\ s_1=\dot\wi,\ 2\ar s_0s_1=1+|Y|^2\), we have
\begin{equation}\label{eq:logvel}
 \left|\frac{\dd}{\dd\lambda}\log(\ar s_k)\right|
           \le |D_*|+C\big(s_0+(1+f)s_1\big),\qquad k=0,1.
\end{equation}
Differentiate the negative inner products with \(N,L\) via \eqref{eq:koszul}. Projection into the rest space bounds the acceleration quotients by \(|D_*|\), and \(|Y|^2\le2\ar s_0s_1\) bounds angular terms. Integration on a geodesic bounds \(s_i^{\pm1}\) and angular velocities, hence \(\lambda_*-\lambda\asymp X\). Such geodesics reach each interior chart boundary point. Start at \(\wi=-\delta\) with a normalized timelike limiting velocity and solve backwards on a short common \(\wi\)-interval. The same bound on a slightly larger \(u\)-interval controls velocities and thus coordinate accelerations by \(C(1+f)\) in this parametrization. Compactness as \(\delta\downarrow0\) and the smooth geodesic equation away from zero give the endpoint.

By Gauss and Codazzi only components with two \(N\)'s and angular slots can exceed \(O(X^{-1})\). Adding multiples of \(L\) places an orthonormal angular pair in the rest space without changing its Gram matrix. On it the leading tidal term is \(\pm s_1^2\alpha_1/(\kappa X)^2\) up to \(O(X^{-1})\). Thus \(|\mathcal E|\lesssim X^{-2}v^{-q}+X^{-1}\), proving weighted integrability. The path estimate following \eqref{eq:period} and the upper bound for \(\alpha_1\) give \(\int|\alpha_1|\dd v\ge cv^{-q}\) on each late period. Since \(\dd\lambda/\dd v\asymp X\), the unweighted integral diverges.

\subsection{Attachment to the maximal development}\label{sec:attach}

No sequence with \(\wi\to0,\ u\to u_*<u_b,\ \theta\to\theta_*\) converges inside the maximal globally hyperbolic development \(\mathcal M\). Otherwise fix \(u'<u_*\) close by. For every sufficiently large fixed \(v\), \((u',v,\theta_*)\) lies in the past of all sufficiently late sequence members. Interpolate \(u,\theta\) over one unit of \(v\), then follow \(L_1\). The squared angular speed relative to the shift can be made smaller than \(2\an\,\dd u/\dd v\) since \(\shB=O(\e^{-\kappa v})\), \(\an\asymp\e^{-\kappa v}\) and the \(u\) speed stays positive. Global hyperbolicity traps the late ray in a compact diamond ending at the putative limit.

Strong causality forces convergence to an endpoint by arbitrarily small causally convex neighborhoods of an accumulation point. The ray has finite affine length with tangent \(\ar^{-1}\p_\wi=\an^{-1}\p_v\). In a smooth temporal chart bounded spatial speeds relative to chart time bound the logarithmic derivative of time speed by the geodesic equation. Thus the ray extends smoothly. By continuous dependence nearby rays from a common late sphere at \(u'\) extend uniformly beyond their limiting affine parameters, continuous in angle by integration of \(\ar\). Angular Jacobi fields and first affine derivatives are bounded there. Variations at fixed \(\wi\) differ by multiples of the tangent from those at fixed affine parameter, leaving the screen metric and its affine derivative unchanged. Uniform nondegeneracy would bound \(\tau_1/\an\) on a disk, contradicting \eqref{eq:tau1} and \eqref{eq:period}.

Glue an open collar through \(\wi=0,\ u<u_b\), with smooth width in \(u\) chosen inside \eqref{eq:wedge} on its negative side. The sequence argument gives Hausdorff separation. Extend \(\ar,\gamma,\shB\) constantly in \(\wi\) on the other side, obtaining a continuous nondegenerate \(W^{1,1}_{\Loc}\) metric by \cref{sec:regular}. Lines tangent to \(\p_u+\p_\wi\) cross timelike locally. The old collar lies to the future of the data and past curves from it cannot cross to the new side by monotonicity of \(\wi\). Boundary generators extend to \(u=-\infty\) without past endpoint and miss the data. From the added side one can first go backwards along \(\p_\wi\). Thus \(\wi=0\) lies on the future Cauchy horizon, its early end issuing from successively later entry intervals \(x\ge-u\).

\subsection{Propagation along the horizon}\label{sec:propagate}

To propagate the optical mass estimate beyond the comparison region, continue the double null coordinates from \(u=u_a<u_b\) on the smooth side. Transport the angles by \(L=L_0\), preserving labels of cuts. Then \(L=\p_u,\ N=\p_\wi+\shD\) and the metric is
\[
        -2\ar\,\dd u\,\dd \wi+
                 \gamma_{AB}(\dd\theta^A-\shD^A\dd \wi)(\dd\theta^B-\shD^B\dd \wi).
\]
Write \(\tau_L,\tau_N\) for the expansions and \(\nabla^\circ\) for the round connection on labels. For \(u_2>u_a\) put
\begin{equation}\label{eq:angularenergy}
  E(\wi)=\int_{u_a}^{u_2}\int_{\sph}
       \big(|\nabla^\circ\gamma|_\circ^2+|\nabla^\circ\ar|_\circ^2\big)
                                           \,\dd\omega\,\dd u .
\end{equation}

\begin{proposition}\label[proposition]{prop:propagate}
On any continued strip \([u_a,u_2]\times[\wi_a,0)\times\sph\) with uniformly bounded \(\ar,\gamma\) and inverses, for \(u_a\le u\le u_1<u_2\) and \(\varphi\in C^1(\sph)\),
\begin{equation}\label{eq:weakprop}
 \left|\int_{S_{u,\wi}}\varphi\tau_N\,\dd A_\gamma
        -\int_{S_{u_a,\wi}}\varphi\tau_N\,\dd A_\gamma\right|
             \le C\|\varphi\|_{C^1}(1+E(\wi)).
\end{equation}
In particular the optical mass bounds of \cref{thm:transfer} and \eqref{eq:lograte} persist on every such interval on which \(E(\wi)\) is bounded, or more generally of smaller order than the corresponding mass lower bound.
\end{proposition}

\begin{proof}
In regular normalization \(\ell_L=L\log\ar,\ \xi_L+\xi_N=\dd\log\ar\). Raychaudhuri makes \(\tau_L/\ar\) nonincreasing, with positive part \(O(X)\) from entry. Since \(\tau_L=\p_u\log\sqrt{\det\gamma}\) has bounded integral on any subinterval, the margin \(u_2-u_1\) bounds \(\tau_L\) on \([u_a,u_1]\). Thus \(\int_{u_a}^{u_1}|\chi_L|^2\,\dd u\le C\) uniformly by Raychaudhuri. Entry torsions are bounded by \cref{prop:wedge}.

Put \(Z_A=\gamma^{BC}(\nabla_B^\circ\gamma_{CA}-\nabla_A^\circ\gamma_{BC})/2\). Differentiating with \(\chi_L=\p_u\gamma/2\) cancels the principal angular derivatives, leaving
\[
 \left|\diver\chi_L-\dd\tau_L-\p_u Z\right|_\circ
                         \le C|\chi_L|\,|\nabla^\circ\gamma|_\circ,
\]
from inverse metric and connection changes. Hence \eqref{eq:xi} bounds \((\p_u+\tau_L)(\xi_N-Z)\) by \(C(1+|\chi_L|)(|\nabla^\circ\gamma|_\circ+|\nabla^\circ\ar|_\circ)\). By bounded initial \(Z\) and Cauchy--Schwarz in \(u\),
\[
             \int_{u_a}^{u_1}\int_{\sph}(|\xi_L|^2+|\xi_N|^2)
                                        \,\dd A_\gamma\,\dd u\le C(1+E(\wi)).
\]
Tracing \eqref{eq:cross}, differentiating area and integrating by parts gives
\[
    \p_u\int_{S_{u,\wi}}\varphi\tau_N\,\dd A_\gamma
       =-\int_{S_{u,\wi}}\ar\big(\dd\varphi\cdot\xi_L+
                             \varphi\,\xi_L\cdot\xi_N+\varphi K\big)\,\dd A_\gamma .
\]
Expressing \(K\) by the round connection gives a bounded term, the square of the connection difference and one derivative of it. Integration by parts on that derivative bounds the curvature contribution integrated in \(u\) by \(C\|\varphi\|_{C^1}(1+E(\wi))\), proving \eqref{eq:weakprop}.

Raychaudhuri from \(\wi_a\) bounds \((\tau_N)_+\). Taking \(\varphi=1\) propagates the upper bound on \(\int|\tau_N|\). Next take \(0\le\varphi\le1\) supported where \(\tau_L/\ar\le-c<0\) at \(u_a\), equal to one on a smaller disk. This sign persists on the same labels. By \eqref{eq:period} and \eqref{eq:tau1}, or their logarithmic versions below, \(-\int\varphi\tau_N\) has the required lower bound at entry, preserved by \eqref{eq:weakprop}. The adverse contribution elsewhere is bounded since \((\tau_L)_+=O(X)\) and \(\int|\tau_N|=O(X^{-1})\).
\end{proof}

On the horizon of \cref{prop:wedge}, \eqref{eq:angularenergy} is locally bounded by \cref{sec:regular} and the angular flow equation. The estimate also allows unbounded tangential second derivatives and transverse connection on a continuation.

\section{The regularity threshold at the horizon}\label{sec:weak}

An \(L^{\mathfrak p}\) bound for the connection controls a volume integral. We first enlarge a single timelike exit into a positive-measure family, using proper time to rule out nearby curves leaving through the upper cutoff in \(u\). We then recover a curvature integral along almost every line by parallel transport.

\subsection{From a single exit to a family}

Suppose a timelike \(C^1\) curve exits at \(u=u_*<u_b,\ \wi=0\) in a continuous Lorentzian extension. Take a precompact box \((s,z)\) centered at its endpoint \((0,0)\), with \(s\) future increasing temporal and \(\p_s\) uniformly future timelike. On the closed box causal speeds \(|\dd z/\dd s|\) and proper time per unit \(s\) are bounded. The exiting curve \(P(s)\) has remaining proper time at least \(c|s|\) by timelikeness at zero.

Choose a short regular strip \(u_l<u_*<u_r<u_b,\ \wi_l<\wi<0\) with margins. The angle on \(P\) tends to \(\theta_*\) since \(u,\wi\) increase and angular speed in \(u+\wi\) is bounded. In an angular disk transport by \(L\) as in \cref{sec:propagate},
\[
   \theta=\mathcal F(u,\wi,\zeta),\qquad \p_u\mathcal F=\shB(u,\wi,\mathcal F),\qquad \mathcal F(u_*,\wi,\zeta)=\zeta .
\]
Then \(L=\p_u,\ N=\p_\wi+\shD,\ \shD=-(\p_\zeta\mathcal F)^{-1}\p_\wi\mathcal F\) and \(\mathcal F-\zeta=O(X)\). The coefficients \(\ar,\gamma,\shD\) have bounded \(u,\zeta\) derivatives through order two. Indeed \(\p_\wi\shB=\ar(\xi_1-\xi_0)^\sharp\) has two bounded angular derivatives and one bounded \(u\)-derivative by \eqref{eq:xi}, \(\mathcal L_0\xi_0=\dd\ell_0-\mathcal L_0\xi_1\) and \cref{prop:wedge}. Differentiate the flow using \cref{sec:regular}. With parameter \(\wi\), timelikeness and Cauchy--Schwarz give for proper length \(\mathcal T\)
\begin{align}
 u'&>F(\wi,u,\zeta,\zeta'),\qquad
 F(\wi,u,\zeta,b)=\frac{|b-\shD(\wi,u,\zeta)|^2_{\gamma(\wi,u,\zeta)}}{2\ar(\wi,u,\zeta)},\label{eq:cost}\\
 \mathcal T&\le C\sqrt{\Delta u\,\Delta \wi},\qquad
 \int |\zeta'|^2\,\dd \wi\le C(\Delta u+\Delta \wi),\label{eq:short}
\end{align}
where \(\Delta\) denotes a positive increment.

\begin{lemma}\label[lemma]{lem:tube}
From an open ball on a plane \(s=s_0\), future verticals stay in the original spacetime up to \(\wi=0\), in a compact subbox with \(u,\theta\) in compact subsets of the strip and disk.
\end{lemma}

\begin{proof}
First consider two piecewise \(C^1\) timelike paths with the same endpoints in a smaller product, with sufficiently small \(u,\wi\) spans. For given angular path solve \(U'=F(\wi,U,\zeta,\zeta')\) from the lower endpoint, minimizing final \(u\). By \eqref{eq:short} the sum of \(\wi\)-length and \(\int|\zeta'|^2\) stays below small \(\epsilon'\) also on affine interpolation of the angular paths, so \(U\) varies by \(O(\epsilon')\). For \(Y=(U,\zeta)\) and dot the interpolation derivative, \(F_Y,F_{YY}=O(1+|\zeta'|^2)\) and \(F_b,F_{Yb}=O(1+|\zeta'|)\). Differentiation and Cauchy--Schwarz give \(\|\dot Y\|_\infty\le C\sqrt{\epsilon'}\|\dot\zeta'\|_2\). At the final parameter,
\[
 \ddot U(\wi_1)=\int^{\wi_1}\exp\left(\int_\wi^{\wi_1}F_U\,\dd\tilde \wi\right)
  \left(F_{bb}[\dot\zeta',\dot\zeta']+2F_{Yb}[\dot Y,\dot\zeta']
                       +F_{YY}[\dot Y,\dot Y]\right)\dd \wi .
\]
The factor is between \(\exp(\pm C\epsilon')\) and \(F_{bb}\) uniformly positive. Thus \(\ddot U(\wi_1)\ge(c-C\epsilon')\|\dot\zeta'\|_2^2\), so the minimum stays strictly below the endpoint.

Normalize each positive difference \(u'-F\) to integral one and interpolate the normalized functions. Add a positive multiple to \(F\) to attain the upper endpoint. Scalar comparison gives a unique continuous multiplier between zero and \(\Delta u\) since \(F\ge0\) and the endpoint derivative is positive. Coefficients may be extended slightly in \(u\) during this argument. We obtain a timelike homotopy recovering both paths. For endpoints near the box center, if one path is in the box then all are. At first boundary contact monotonicity of \(s\) and bounded speed would keep the contacting curve in a smaller box, as in \cite[Lemma~3.1]{OAW}.

Take \(P_n=P(s_n)\), \(s_n\uparrow0,\ X_n=-\wi(P_n),\ d_n=u_*-u(P_n)\). By \eqref{eq:short},
\begin{equation}\label{eq:margin}
 c|s_n|\le C\sqrt{d_n X_n}=o(\sqrt{X_n}),\qquad
       |\zeta(P_n)-\theta_*|\le C\sqrt{X_n(d_n+X_n)}=o(\sqrt{X_n}).
\end{equation}
Fix \(u_+=u_*+d_+<u_r\) with \(d_+>0\) small enough for this homotopy. About a sufficiently late point of \(P\) take a ball in its \(s\)-plane so small that all \(Q\) in it obey
\[
 |s(Q)|+|z(Q)|\le |s_n|/n,\qquad X(Q)\le |s_n|^2/n^2,\qquad
 |\zeta(Q)-\theta_*|\le\sqrt{X_n}/n,\qquad |u(Q)-u_*|<1/n,
\]
and can be joined to \(P_n\) in both charts by perturbing the final part of the compact timelike segment.

Along the vertical through \(Q\), up to \(u=u_+\) or \(\wi=0\), the time and angular displacements are at most \(C\sqrt{X(Q)}\) by uniform timelikeness and \eqref{eq:short}. Thus all these lines stay a fixed distance from the sides of the chart. Compactness in the smooth chart gives continuation until one limit is attained. If arbitrarily large \(n\) admitted a vertical reaching \(u_+\) at \(R_n\) with \(\wi<0\), then \(s(R_n)=o(|s_n|)\), \(X(R_n)=o(X_n)\) and \(|\zeta(R_n)-\zeta(P_n)|=o(\sqrt{X_n})\). Interpolating \(u,\zeta\) affinely in \(\wi\) from \(P_n\) to \(R_n\) gives \(u'\ge d_+/X_n,\ |\zeta'-\shD|^2=o(X_n^{-1})\). This timelike path has length at least \(c_{d_+}\sqrt{X_n}\). Homotopy to the path through \(Q\) keeps it in the box, bounding its length by \(C|s_n|\) contrary to \eqref{eq:margin}.
\end{proof}

\subsection{Parallel transport on small rectangles}

Return to \(N=\p_\wi,\ \shB_\infty=0\). Suppose the extension Christoffel array \(\Gamma\) is locally \(L^{\mathfrak p}\) for \(1<\mathfrak p<\infty\), which includes bounded connections. Take the box with finite integral of \(G=|\Gamma|^{\mathfrak p}\), using Euclidean component norms and the smooth representative on the embedded open set. Extend \(G\) by zero outside the chart.

By Fubini a positive-measure set of verticals from a closed subball of \cref{lem:tube} has uniformly bounded \(\int G(s,z)\,\dd s\). Endpoints are measurable by intersection with increasing \(\wi\)-levels. The proper accelerations have bounded integrals by H\"older since the normalizing factor of \(\p_s\) and its inverse are bounded and its derivative is \(O(|\Gamma|)\) by compatibility. In \eqref{eq:logvel} the remaining integral costs at most \(\Delta u+\int(1+f)\dd\wi\). Compact initial bounds thus give bounded regular velocities with \(\p_s\wi\) uniformly positive and bounded. All lines approach limiting \(u,\theta\) with error \(O(X)\) on a common late range and angular patch.

At fixed late \(v\) the distribution of \((u,\theta)\) has bounded density. Indeed metric nondegeneracy makes \(\dd s\,\dd z\) comparable to \(\dd\wi\,\dd u\,\dd\theta\). The Jacobian from \((u,\theta)\) to \(z\) at fixed \(\wi\) is the full absolute Jacobian times \(\p_s\wi\) at fixed \(z\). Transversality gives the formula locally and monotonicity ensures one intersection per segment.

At an intersection \(c\) the frame \(\mathscr E=(X^{-1}L_1,L,E_1,E_2)\), \(E_A=\p_{\theta^A}\), and its inverse are bounded in the chart. Indeed for unit vertical velocity \(V_*\), the velocity and Gram determinant bounds control \(g+2V_*^\flat\otimes V_*^\flat\) and its inverse in both frames.

Keeping \(X_c=X(c)\) fixed, follow \(Y=\p_v,\ Z=X_c E_A,-Y,-Z\) from \(c\) for equal times \(h=X_c^{2(\mathfrak p-1)/(3\mathfrak p)}\). Since \([Y,Z]=0\) the path closes. The connection matrices \(C_Y,C_Z\) in \(\mathscr E\) are bounded by \eqref{eq:koszul} since \(X\asymp X_c\), \(X_c/\an=O(1)\) and \(\nabla^g_Y(X^{-1}Y)=(\ell_1+\kappa)X^{-1}Y\). Their edge derivatives and those of parallel transport are \(\e^{o(v)}\) by \cref{prop:wedge} and the transport equations.

In the product \(H_A(h)\) of the four transports the linear terms cancel. The quadratic coefficient is \(ZC_Y-YC_Z+[C_Z,C_Y]=-R^g(Y,Z)\) at \(c\), with remainder \(O(h^3\e^{o(v)})\). Applying the expansion to \(X_c^{-1}Y\) and pairing with \(E_B\) gives
\begin{equation}\label{eq:holcurv}
           |(\alpha_1)_{AB}|\le C h^{-2}|H_A(h)-I|+h\,\e^{o(v)} .
\end{equation}
For the point \(p_e(t)\) at fraction \(t\) along edge \(e\),
\begin{equation}\label{eq:stopped}
        |H_A(h)-I|\le C h X_c
                 \left(\sum_e\int_0^1G(p_e(t))\,\dd t\right)^{1/\mathfrak p}.
\end{equation}
Stop when the chart frame matrix \(F\) of \(\mathscr E\) doubles its uniform bound or half the chart margin is used. Until then \(|\dot p_e|\le ChX_c\) since \(Y,Z\) have frame components \(O(X_c)\), excluding the margin stop. In \(\dot F=F C_{\dot p_e}-\Gamma(\dot p_e)F\) the first term is \(O(h)\). H\"older bounds \(\int|\Gamma(\dot p_e)|\) by the right side of \eqref{eq:stopped}. If this side is small, doubling is impossible and the ambient transport equation followed by conjugation at \(c\) gives \eqref{eq:stopped}. Otherwise the internal transport bound suffices.

Thus \(\int\!\int^\infty X^{1-\mathfrak p}h^{-\mathfrak p}|H_A(h)-I|^{\mathfrak p}\,\dd v\,\dd z<\infty\). Indeed \eqref{eq:stopped} and the density bound reduce this to integrating \(G\) against \(X\,\dd v\,\dd u\,\dd\theta\), comparable to metric volume. At fixed edge fraction the map \((u,v,\theta)\mapsto(u,v+c_1h,\theta+c_2Xh e_A)\) is injective at late \(v\) with comparable Jacobian and weight. By \eqref{eq:holcurv}, along almost every line,
\begin{equation}\label{eq:holint}
                 \int^\infty X^{(1-\mathfrak p)/3}
                                 |\alpha_1|^{\mathfrak p}\,\dd v<\infty ,
\end{equation}
since \(X^{1-\mathfrak p}h^{\mathfrak p}=X^{(1-\mathfrak p)/3}\) and
\(X^{1-\mathfrak p}h^{2\mathfrak p}\e^{o(v)}\) is integrable.

\subsection{The contradiction along timelike lines}

For almost every line we claim, at its positions for \(v=s'\),
\begin{equation}\label{eq:lineperiod}
        \int_{v-P_{\rm rot}}^v|\alpha_1|\,\dd s'\ge c_z v^{-\nu_1}
\end{equation}
for all sufficiently large \(v\). By H\"older each such period contributes at least a positive multiple of \(\exp(\kappa(\mathfrak p-1)v/3)v^{-\mathfrak p\nu_1}\) to \eqref{eq:holint}.

In the angles of \eqref{eq:gauge} the label error is still \(O(X)\) by smoothness on compact intervals. Limiting labels have bounded density by testing the level measures against continuous functions. Let \(\theta'(s')\) be the initial angle for \(\mathscr U_1\) at \(u=-s'+t_{s'}\) corresponding to the line. By \cref{prop:transport} its limit is the inverse limiting flow of the terminal labels. Fubini and the angular diffeomorphism thus exclude any prescribed angular null set for almost every line.

When \(P_-\ne0\), \(\mathscr R_1(s')P_-\) has positive norm integral over a period except on a null set contained in the zero set of a nonzero spin harmonic composed with \(\Theta_+\). Replacing \(\theta'(s')\) by its limit costs \(o(v^{-q})\) in the leading field. The inverse fiber bound in \eqref{eq:postal} gives \eqref{eq:lineperiod}.

For \(P_-=0\) and \(v-P_{\rm rot}\le s'\le v\),
\[
          |\theta'(s')-\theta'(v)|\lesssim v^{1-q}+v^{-1-\eta}+X(v).
\]
Replacing the flow by that of \(\shB_\infty\) from the same lower endpoint costs \(O(v^{1-q})\) by integration of \(|\shB-\shB_\infty|\lesssim\varrho\) and the angular Lipschitz bound. Moving that endpoint a bounded amount costs \(O(v^{-1-\eta})\) by \cref{sec:regular}, and terminal labels vary by \(O(X(v))\). The angular and time derivatives of \(D_{s'}\) are \(O(v^{-q-\delta})\) and \(O(v^{-q-1-\delta})\) by \eqref{eq:posstat}. Thus in \(\mathscr R_1(s')f_1(s')\) we can hold the angle and coefficients at \(\theta'(v), f_1(v)\) up to \(o(v^{-q-1})\). Since \(D_v\) has no axial mode, averaging over a period in that fiber leaves
\[
          v^{-q-1}\mathscr D_1[(G_+|_{r_-})\circ\Theta_+](\theta'(v)).
\]
Its norm is at least \(c_zv^{-q-1}\) by \eqref{eq:posdyn} unless the limiting angle is a pole. Applying the lower fiber bound before averaging and the triangle inequality gives \eqref{eq:lineperiod}. The contradiction to \eqref{eq:holint} completes \cref{thm:transfer}.

\section{Variation of the radiation coefficient}\label{sec:var}

For a fixed end, compact variations leave early \(\scri^+\) unchanged. We differentiate the late coefficient in \cref{thm:real}\textup{(b)}, express it by a stationary pairing and prove full rank on the constraint space. Transport the initial axes by the pure boost without rotating to the spin axis.

\subsection{Comparison in the final rest frame}\label{sec:finalframe}

\begin{lemma}\label[lemma]{lem:compare}
The final boost and \(\nn\) in \cref{thm:law} are intrinsic and locally Lipschitz in the norms of \cref{lem:near,rem:difference} within each cancellation class. For \(q=7\) let two data sets tend to the same Kerr data with differences \(O(|h|)\) through sufficiently high finite order in these norms. If their difference quotient as \(h\to0\) tends to a linearized datum, the quotient for \(\nn\) tends to its linearized coefficient. Data on the exterior with an outflow wall suffice.
\end{lemma}

\begin{proof}
For two constructions from the same data the Cauchy isometry \(\Phi\) satisfies \(\Phi^*\hat g'=\rho^2\hat g,\ \rho=(w'\circ\Phi)/w\). Both completions are \(C^2\), smooth tangentially, by \cref{lem:affreg} and absence of second-order logs in \cref{sec:matching}. At \(\uB=-T,\ W=c>0\) small and fixed, scaled spacelike annuli comparing the tilted slices stay away from the origin. Hence \(\Phi\) tends with derivatives to the relative Lorentz map by Cauchy uniqueness, \cite[(3.40)--(3.44)]{Hintz} and the order-zero change of \cref{prop:H}. The rays at constant \(\uB,\theta\) are unparametrized \(\hat g'\)-null geodesics. Scaled \(C^2\) convergence to the flat conformal metric makes them transverse to \(W'=0\) with limiting angular map the same Lorentz action.

In conformal affine distance \(s\) from the endpoint, \(w'=c_1s+O(s^3)\) since \(\hat\nabla'{}^2w'=O(w')\). Physical affine parameter has derivative proportional to \((w')^{-2}\), so \(r=c_2/s+c_3+O(s)\), \(c_1,c_2>0\). Taking \(w'\) as parameter gives the same expansions in tangential derivatives since the geodesic equations have bounded derivatives in the remaining variables. Thus \(\Phi,\dd\Phi,\rho,\zeta=\dd\log\rho\) have tangentially smooth limits with \(\rho>0\). Preservation of the boundary null line and its pairing with the transverse derivative give
\begin{equation}\label{eq:BMS}
 \theta'=F(\theta),\qquad F^*\gamma=\rho^2\gamma,\qquad
 \uB'=\rho \uB+\alpha(\theta),
\end{equation}
so \(F\) equals its early limit.

For continuation the conformal transformation equations are
\begin{align*}
 (\nabla\dd\Phi)(X,Y)
   &=\dd\Phi\big(\zeta(X)Y+\zeta(Y)X-\hat g(X,Y)\zeta^\sharp\big),\\
 \nabla\zeta&=\mathsf P[\hat g]-\Phi^*\mathsf P[\hat g']
                  +\zeta\otimes\zeta-\tfrac12|\zeta|^2_{\hat g}\hat g ,
\end{align*}
with \(\mathsf P=(\Ric-\mathrm{Scal}\,g/6)/2\). Nullity and tangential pairings determine the transverse derivative of \(\Phi\). The trace of the \(w\)-derivative of the angular metric identity gives the remaining component of \(\zeta\) using only \(\dd\Phi\) and tangential derivatives, since the radial angular trace vanishes at zero. These prescribed values are bounded on compact \(\uB\)-intervals. Integrate at small fixed \(w,\theta\). Continuous Schouten tensors give uniform short-interval bounds with \(w'=\rho w\) in the collar. The interior isometry continues by uniqueness on overlaps. The equations give tangential equicontinuity, and compactness yields boundary limits uniquely fixed by \eqref{eq:BMS} and the transverse identities. Finitely many steps cover each compact interval.

On the boundary
\[
 P'\circ\Phi=\rho^{-3}(P+2zQ+z^2R),\qquad |z|\le C(1+|\uB|).
\]
The divided covariant Weyl tensor has weight one, the unit legs weight \(-4\) together, and \(z\) comes from angular differentiation of \(\uB'\) divided by sphere scale. Even for \(D\ne0\) the omitted \(\hat\Psi_0,\hat\Psi_1\) terms have factors \(O(w^2),O(w)\) from the vanishing rotation of the generator. These components have at most a simple pole and logarithm respectively by \eqref{eq:Bianchi}. The last three still have uniform expansions, so the interpolation of \eqref{eq:masslimit} applies. Thus \(M'=\rho^{-3}M\). Positivity, constancy and the area identity give \(\rho=1\). The relative Lorentz map is a rotation, hence the pure boosts agree since their time axes agree in the initial frame. Thus \(F\) is identity and a remaining bounded cut shift leaves \(\nn\) unchanged.

Lipschitz comparison follows by \cref{lem:near,rem:difference} for \(q\ge5\), by \eqref{eq:boost} and \cref{lem:mass} for \(q=4\). For \(q=7\) take the representatives of \cref{lem:near}. Normalized differences are precompact at lower orders on finite time intervals including the affine boundary. Subtraction gives the linearized equations, unique up to gauge by the vector wave equation imposing linearized wave gauge and tensor wave uniqueness. Kerr has zero news, so boost and cut changes give zero variation, as do frame changes on principal extreme curvature. The normalized remainder in \eqref{eq:Nlaw} is uniformly \(O(\uB^{-5-\delta})\). Taking the compact-interval limit first and then \(\uB\to\infty\) identifies every subsequential limit with the linearized coefficient.
\end{proof}

\subsection{A stationary pairing on Kerr}

On subextremal Kerr consider linearized vacuum data vanishing beyond an exterior annulus and tangent to Kerr on its inner side, allowing variation of marking and embedding. Both extreme initial values are supported in the annulus. Use stationary time \(t'=V-b(r)\) regular through the horizon with initial slice \(t'=0\), taking \(t'=t_{\BL}\) on and beyond the annulus. In \(u_K=t_{\BL}-r_*,\ \varphi_o=\phi-\Lambda,\ w=1/r\) write
\[
 U_K=\Delta^2\delta\Psi_0^{\kin},\qquad
 \phi_K=r^5\delta\Psi_0^{\kin}
       =A^K+w A^K_1+w^2 A^K_2+o(w^2)
\]
and put \(\mathcal J_m=\int_{\R} A^K_{2m}(u_K)\,\dd u_K\). A comma separates radial Taylor and harmonic indices.

\begin{lemma}\label[lemma]{lem:pair}
The linear responses of the coefficients in \eqref{eq:lowconstants} are
\begin{equation}\label{eq:dvar}
                 \delta a_{2m}=-2M\mathcal J_m,\qquad
                 \delta a_{3m}=0 .
\end{equation}
In terms of the initial field and its stationary time derivative define
\begin{align}
 S_K={}&\left(\frac{(r^2+a^2)^2}{\Delta}-a^2\sin^2\vartheta\right)\p_{t'}U_K\notag\\
       &+\left(\frac{4Mar}{\Delta}\p_{\phi}
           -\frac{4M(r^2-a^2)}{\Delta}+4r+4\ii a\cos\vartheta\right)U_K
                     \qquad(t'=0).\label{eq:SK}
\end{align}
Extend by zero off the annulus and use angle \(\phip=\phi+\Lambda\). Then
\begin{equation}\label{eq:pair}
          5\mathcal J_m=\int_{r_+}^{\infty}
                 \Delta^{-2}\e^{2\ii m\Lambda}p_m(r)(S_K)_{2m}(r)\,\dd r .
\end{equation}
\end{lemma}

\begin{proof}
On Kerr the root in \eqref{eq:Q} selects the repeated principal direction, so the variation of the extreme is frame independent. The background eikonal and frame changes at fixed cuts are stationary Taylor changes by smoothness of conformal Kerr. Thus linearized \(\phi\) equals \(\phi_K\) up to these coordinate changes and a smooth factor equal to one at infinity. By \eqref{eq:profile} at \(j=2\) and \cref{rem:difference}, \(A^K=O(u_K^{-2}), A_1^K=O(u_K^{-1})\) with conormal derivatives, so the second coefficient has the same limit, also under a fixed cut shift. Early coefficients vanish by support.

Put \(\mathcal B_a=-2a\p_{\varphi_o}+4\ii a\cos\vartheta\). In \cite[Sec.~5.1]{MilletGeom} substitute \(r^{-5}\phi_K\) and \(\p_r|_{\BL}=\p_r|_{u_K,\varphi_o}-\Delta^{-1}(\Kr\p_{u_K}+a\p_{\varphi_o})\). At orders zero and one, with dots denoting \(\p_{u_K}\),
\begin{align*}
 2\dot A^K_1&=\Kop A^K+\mathcal B_a\dot A^K
                      -a^2\sin^2\vartheta\,\ddot A^K ,\\
 4\dot A^K_2&=(\Kop-6)A^K_1+(30M-10a\p_{\varphi_o}) A^K
        +\mathcal B_a\dot A^K_1-a^2\sin^2\vartheta\,\ddot A^K_1-10a^2\dot A^K .
\end{align*}
Thus \(\Kop\int A^K=0\). On degree two integrate the first equation once before integrating over time. The diagonal multiplier of \(\cos\vartheta\) is \(-m/3\), so \(\int A^K_{1,2m}\dd u_K=-\tfrac53\ii am\mathcal J_m\). The spin terms in the second equation cancel there, and \(K_3-6=0\). Hence \(4A^K_{2,2m}(+\infty)=30M\mathcal J_m,\ A^K_{2,3m}(+\infty)=0\), proving \eqref{eq:dvar}.

In angle \(\phip\) the integral \(\overline U_K=\int_0^\infty U_K\,\dd t'\) is smooth across the future horizon by bounded-radius decay. Since \(r U_K=(\Delta/r^2)^2\phi_K\), the angles differ by \(2\Lambda\to0\), and \eqref{eq:profile} supplies an integrable \(O((1+u_K)^{-2})\) late bound also at large \(\xi\), we have \(\lim r\overline U_K=\int_\R A^K\,\dd u_K\). Integrating the Boyer--Lindquist time terms before changing angle gives \(\Ls_+\overline U_K=S_K\). The time change near the horizon has no initial contribution by support.

For \(b_m=\Delta^{-2}\e^{2\ii m\Lambda},\ f_m=(\overline U_K)_{2m}\), the identity \(-(\Delta b_m)'/b_m=2(r-M-\ii am)\) gives
\[
      b_m p_m(S_K)_{2m}=\p_r\{\Delta b_m(p_m' f_m-p_m f_m')\}.
\]
At the inner end \(f_m\) is a multiple of \(p_m\). For \(am\ne0\) the other exponent \(2-\ii am/d_*\) is nonintegral, while for \(am=0\) \eqref{eq:horizonid} and the stationary equation force \(f_m=f'_m=0\) there, leaving \(\Delta^2\). At infinity the exponents \(4,-1\) give \(f_m=\mathcal J_m/r+O(r^{-2})\) with derivative. The boundary term is \(5\mathcal J_m\).
\end{proof}

\subsection{Supported constraint deformations}

Let \(\Phi_c\) be the constraint map in the variables of \cite[Sec.~Zd1.1]{CollapseI} and \(L_c\) its derivative at vacuum data. Killing initial data (KIDs) solve \(L_c^*Y=0\), with the algebraic lapse and shift adjustment for these variables, and correspond to Killing fields on a spacetime collar. Support on a relatively compact connected smooth domain means support in its closure with smooth zero extension.

\begin{lemma}\label[lemma]{lem:support}
On a domain \(G\) the linear equation \(L_c h=f\) has a continuous supported right inverse on the supported inputs annihilating all KIDs on \(G\). If arbitrary residuals in a given open ball \(G_0\Subset G\) are allowed, there is a smooth local nonlinear correction for arbitrary small supported inputs, with residuals in a fixed finite-dimensional space supported in \(G_0\). At a base with no KIDs the correction can be taken exact.
\end{lemma}

\begin{proof}
The KID-free case is \cite[Lemma~11.5]{CollapseI}. For the general case augment the parametrix in Sections Zd1.2--Zd1.4 there. The annihilator of images of interior tests in supported \(H^{s_0-2}\), \(s_0=3.4\), consists of KIDs. Testing against scalar multiples of the identity and trace-adjusted symmetric gradients gives a diagonal Laplace principal part for interior regularity. Density of interior tests excludes extra boundary functionals. Killing transport determines a KID by its first jet, so restriction to \(G_0\) is injective. Choose smooth \(e_j\) supported there with invertible pairing against a basis.

For \(L_c h+\sum t_j e_j\) the supported parametrix with zero \(t\)-component has compact error at the base level. Approximate that error in operator norm by finite rank operators in the augmented images of interior tests. A finite rank correction and Neumann series give a right inverse. Compatible inputs force \(t=0\) by the pairing. The augmented implicit equation of Section Zd1.4 gives the nonlinear correction, zero at zero input for nearby bases. The smooth finite rank terms preserve the one-level error gain and higher regularity, giving linear bounds at every higher finite order with gains of two derivatives on the metric and one on the second form.
\end{proof}

In particular, take a region between a sphere strictly inside the horizon and one below the fixed end radius. Enlarge inwards with \(G_0\) in the added part. At Kerr extend each supported linearized solution, or one equal to linearized Kerr on its inner side, into the enlargement. Correct the quadratic constraint error with a cutoff equal to one on the original region and zero near the added boundary. Residuals lie strictly inside the outflow wall, so restriction realizes the tangent by exact exterior data with fixed end. For nearby bases extend their difference from Kerr smoothly across the free wall with finite-order bounds and correct the change in \(\Phi_c\). Its derivative along a fixed Kerr kernel direction tends to zero, as does the correction derivative.

For full data interpolate in a vacuum overlap strictly inside the outflow wall and repair by \cite[Lemma~11.5]{CollapseI} on a connected annulus including the KID-free patch. The wall can move slightly within strict outflow. This leaves the exterior solution unchanged, with smooth convergence to the base as parameters tend to zero.

\subsection{Rank of the stationary pairing}\label{sec:rank}

\begin{proposition}\label[proposition]{prop:rank}
On each subextremal Kerr exterior the five complex functionals \(\mathcal J_m\) on real linearized vacuum data have real rank ten. The data may be supported in any prescribed open ball on the exterior part of a Boyer--Lindquist slice.
\end{proposition}

\begin{proof}
We obtain full rank on a large annulus, cancel the inner Kerr variations on a fixed annulus, then localize by analytic continuation. Scale \(R_0<r<2R_0\) by \(\lambda=R_0^{-1}\). The parameters become \(\lambda M,\lambda a\) and the pairing scales by \(R_0^{-4}\) since \(U_K\) has weight two. On the unit annulus coefficients in \eqref{eq:pair} converge smoothly to flat ones. Initial \(U_K,\p_{t'}U_K\) are local differential expressions by Gauss--Codazzi, Weyl trace, Bianchi and algebraic frame variation.

In flat space write \(E_{ij}=C_{0i0j},\ B_{ij}^{\rm mag}=\tfrac12\epsilon_i{}^{kl}C_{kl0j},\ Z=E-\ii B^{\rm mag}\) for the curvature variation. With radial unit \(n_r\) and physical dyad, \(\Psi_0=2Z_{mm},\ \Psi_1=-Z_{n_r m}\). By \eqref{eq:flatB}, \(\p_t\Psi_0=\p_r|_t\Psi_0+r^{-1}(\Psi_0+2\eth\Psi_1)\). Integration by parts reduces the right side of \eqref{eq:pair} to the \(2m\) component of
\begin{equation}\label{eq:flatmoment}
               \int r^5(-\Psi_0+2\eth\Psi_1)\,\dd r .
\end{equation}

Let \(Y_2\) be a real quadrupole, \(S_a=\epsilon_a{}^bD_bY_2\) and \(0\le f\in C_c^\infty((1,2))\) nonzero. First vary only \(\delta g_{\Sigma,ra}=fS_a\). Trace and double divergence vanish. The divergence is \((f'+2f/r)S_a\) angularly and \(D^b D_b S=-5S\), giving linearized Ricci
\begin{equation}\label{eq:flatE}
 E_{rr}=0,\qquad E_{ra}=2f S_a/r^2,\qquad E_{ab}=f' D_{(a}S_{b)}.
\end{equation}
The magnetic field vanishes. Using the round dyad on the right, \(E_{mm}=r^{-2}f'D_mS_m,\ E_{n_r m}=2r^{-3}fS_m\), so \eqref{eq:flatmoment} equals \(2D_m S_m\int r^2 f\,\dd r\).

Next vary only
\begin{align*}
 \delta k_{rr}&=(f''+f'/r+2f/r^2)Y_2,\qquad
 \delta k_{ra}=f'D_aY_2,\\
 \delta k_{ab}&=(rf'-2f)\gamma_{ab}Y_2 .
\end{align*}
Its divergence is the gradient of its trace \((f''+3f'/r-2f/r^2)Y_2\). The electric field vanishes and the curl has zero radial-radial entry, mixed entry \(2fS_a/r^2\) and angular entries \(f'\epsilon_a{}^c(D_c D_bY_2+3\gamma_{cb}Y_2)\), giving \eqref{eq:flatE}. Codazzi gives the other complex phase. Since \(D_mS_m\) is a nonzero imaginary multiple of \(\eth^2Y_2\), varying the real harmonic spans the complex quadrupoles over \(\R\).

To impose the Kerr constraints add the ten variations of \cite[Sec.~16.8.2.2]{CollapseVI}, equal to Kerr near \(r=1\) and zero near \(r=2\). They are parameter derivatives in
\[
 (\lambda(M+\lambda h),\ \lambda b,\ \lambda c,\ \lambda(a+s))
\]
for mass, boost, center and vector spin, divided by \(\lambda^2\). Their smooth limits pair through the constraints with affine lapses and Euclidean Killing shifts in full rank. Reversing the cutoff reverses the flux since uncut variations solve the linearized constraints. In the cited calculation the mass and boost block uses \(M>0\), the center block differentiates the mass source and the spin block is a nonzero multiple of \(M I_3\). The flat oblate term quadratic in spin is pure gauge with zero flux.

These columns and supported corrections give a uniformly bounded right inverse on the unit annulus by \cite[pp.~186--187]{CollapseVI} or small operator perturbation of \cref{lem:support} at flat data. The error of the flat input is \(O(\lambda)\), so are the supported correction and column coefficients at each required order. The resulting linearized solutions tend to the flat inputs, extend by zero outside and by Kerr variations with zero extreme curvature inside. In physical units their mass and boost changes are \(O(1)\), center and spin \(O(R_0)\).

To cancel the inner variations we use analytic continuation for \(L_c^*Y=F\) with analytic forcing on the Boyer--Lindquist exterior. The lapse Hessian is given by at most first jets, the symmetric shift gradient by zeroth jets and forcing. Differentiation and the cyclic second derivative identity recover derivatives of the antisymmetric part. Thus lapse, gradient, shift and antisymmetric derivative solve an affine connection system with analytic coefficients involving \(F,\p F\). Solve along straight segments on coordinate balls. Analytic dependence and the identity theorem preserve every equation, and simple connectivity of \((r_+,\infty)\times\sph\) gives single-valued continuation.

In particular KIDs on a fixed inner exterior annulus extend throughout the exterior. Pairing them with constraints of the same cutoff variations on either annulus gives equal answers by integration by parts on the compact difference. These vanish for the parameter combinations just corrected. Hence \cref{lem:support} also joins the same variations to zero on the fixed annulus. The choice is linear on a fixed finite-dimensional space, costing \(O(R_0)\) in \eqref{eq:pair}. Subtraction cancels the inner variation while retaining the leading \(R_0^4\) pairing.

If a nonzero real combination annihilated solutions supported in a ball, integration by parts in the local initial formulas would represent it on data tests by a global analytic density \(F\), using analytic extensions off the constraints and regular local sphere frames. On a smaller ball the functional factors through \(L_c\). The supported inverse gives continuity on compatible residuals in a finite Sobolev norm. Extending to their finite-dimensional complement defines a distribution solving \(L_c^*Y=F\) on interior tests. The elliptic test of \cref{lem:support} and analytic regularity give an analytic solution. Continue it as above and pair against the compact solutions just constructed, contradicting full rank.
\end{proof}

\begin{proof}[Proof of the density assertion in \cref{thm:real}\textup{(b)}]
Fix an exterior point below the prescribed radius. Transfer the ten variations from a Boyer--Lindquist slice through this point, bent through the future horizon farther in, to the given slice. Both tangent planes are spacelike for a slightly wider fixed cone on a small diamond. Thus the causal cone from a radius-\(\eta\) ball meets the other slice within radius \(C\eta\). Solve in linearized wave gauge with lapse and shift jets of the same support by the gauge equations, and extend the induced data by zero. The perturbations agree on a common local future slice within the diamond and vanish where the surfaces change outside it by finite propagation, hence have the same future radiation.

By the construction after \cref{lem:support} these variations \(h_j\) give smooth vacuum families through each nearby base with fixed end and \(x\in\R^{10}\). Uniformly in the required norms,
\[
 d_{\rm base}(x)-d_{\rm base}(y)=\sum_{j=1}^{10}(x_j-y_j)h_j+o(|x-y|)
\]
as the base tends to Kerr and \(x,y\to0\). For full data use the estimate outside the wall, allowing the interior repair radius in parameter space to depend on the base.

By \cref{lem:compare,lem:pair,prop:rank} and \eqref{eq:fastN}, \(x\mapsto\Pi_2\nn(d_{\rm base}(x))\) differs from an invertible real linear map by a function of arbitrarily small Lipschitz constant on sufficiently small neighborhoods. Otherwise divide violating differences by \(|x-y|\) and take a limiting unit direction. The preceding formula and \cref{lem:compare} give precisely that linear response. Thus the map is locally bi-Lipschitz and open. The zero and axisymmetric complex quadrupoles form the closed set with empty interior
\begin{equation}\label{eq:axis}
           \{c(n\otimes n-I_3/3): n\in\sph,\ c\in\C\},
\end{equation}
in the complex symmetric trace-free representation. Its complement therefore pulls back to an open dense set, with arbitrarily small parameter variations in the smooth topology.
\end{proof}

\section{Collapse from a complete past}\label{sec:pulses}

\subsection{A family of incident waves}\label{sec:incident}

For \cref{thm:formation,thm:real,thm:end} we construct a Cauchy surface \(\Sigma_+\) with a trapped sphere, then a surface \(\Sigma_-\) in the same development before formation. Normalize the principal pulse to mass one. For small \(e>0\), bounded \(c\in\R^3\) and comparison spin \(a_*=e^2c\) take, writing \(v=\vin,\ s=(v-1)/e^2\),
\[
     S=e H_0((v-1)/e^2,\omega),\qquad \supp H_0\subset[0,1]\times\sph .
\]
At every angle impose \cite[(16.6)--(16.7)]{CollapseVI}
\begin{align}
 \int|\dot H_0|^2\,\dd s=8,\quad
 \int s|\dot H_0|^2\,\dd s=4,\quad
 \int H_0\,\dd s=0,\quad
 \int (H_0)_a{}^b D^j(\dot H_0)_{bj}\,\dd s
          =6(c\times\omega)\cdot\p_a\omega .\label{eq:Hpulse}
\end{align}
Corollary~16.4 and Section~16.4.5 of \cite{CollapseVI} realize these moments with fixed polarization at each angle on each of finitely many disjoint intervals. After the pulse \(S,W_2,W_3\) agree exactly in all harmonics with Kerr of mass one and spin \(a_*\). Fix a closed interval \(I_*\Subset(1.3,1.4)\). All finite orders below can be chosen in advance.

\begin{lemma}\label[lemma]{lem:collapse}
For small \(e\), \eqref{eq:Hpulse} with optional additional smooth shear \(O(e^3)\) supported in \(I_*\) gives a smooth retarded solution with a spacelike Cauchy surface \(\Sigma_+\simeq\R^3\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The past is causally geodesically complete, also for nearby vacuum data in the order \(1000\) Wide topology of \cite[Sec.~3.2 and Proposition~16.10]{CollapseVI} with differences in \(H_{-1/2}^{1000}\times H_{-3/2}^{999}\).
\item There is a trapped sphere. On \(r\ge1.4\) the data satisfy \eqref{eq:finite} with error \(O(e^3)\) from the comparison Kerr data including \(B\) and any initial mass change, using a horizon-crossing slice on compact sets. Future null infinity is complete and the late event horizon satisfies \cref{lem:actualH} with \(a=a_*+O(e^3)\) in transported axes.
\item These conclusions persist at fixed \(e\) under sufficiently small smooth news changes through high finite order on a fixed interval inside \((0.8,1.4)\) containing both pulses in its interior, allowing nonzero final shear.
\end{enumerate}
Exterior data depend smoothly on additional \(O(e^3)\) shear at fixed \(e\). As \(e\to0\), normalized first variations on \(v\ge1.3\) converge for converging normalized variations of this shear to Schwarzschild linearized characteristic data with zero variation before \(I_*\).
\end{lemma}

\begin{proof}
We apply \cite[Secs.~16.4--16.6]{CollapseVI} with an exactly Minkowskian past region. Propositions~16.6--16.7 and Section~16.4.4.2 there give a conformal solution on \(0.2\le v\le8,\ 0\le\zeta=1/r\le6\), flat through \(v=0.8\), within \(O(e^3)\) of ingoing Kerr from \(v=1.3\) in ordinary derivatives through any required orders, hence also in \(W_4\) by Taylor division. Restart before \(I_*\) keeping the transverse face fixed. By \eqref{eq:ptransport} and affine recursion the cone jets change by \(O(e^3)\). Jet extension and the correction of \cite[Lemma~16.3]{CollapseVI} preserve this estimate on the fixed rectangle. Uniform energy bounds for differences and their derivatives follow there from smooth convergence to Schwarzschild, giving the normalized characteristic limit. Variations affecting the principal pulse use fixed \(e\).

In the inversion chart on \(-1\le T_c/R_c\le0.1\), \(d=0.4R_c-T_c\) obeys \(1/3\le d\,v\le0.7\) with \(v=(R_c-T_c)^{-1}\). Thus \(d=1\) is flat, \(0.2\le d\le1\) lies in the rectangle after the change of \cite[Sec.~16.5.1.2]{CollapseVI}, and \(d=0.2\) lies beyond \(I_*\). Below it use the second comparison there with actual flux mass, rest frame and transverse tensor. Frame and late cut changes cost \(O(e^3)\). By \cref{lem:jets} and \cite[Sec.~16.5.3.1]{CollapseVI} the scaled error after removing first-order terms is \(O(e^3 d^2)\). Start \cref{prop:expansion} at fixed small \(d\) with these bounds. Each source difference retains \(O(e^3)\) after the corresponding matching. For normalized variations use continuous dependence on truncations, the dilation integral for coefficients and one higher order for tails to obtain convergence in \eqref{eq:finite} and \cref{rem:difference}.

Use the graph of \cite[Secs.~16.2.1 and 16.5.3.2]{CollapseVI}, \(v=r\) at bounded radii in the insertion chart, flat inside and stationary near infinity. During the short pulse Proposition~16.7 there gives conformal metric
\[
       -\zeta^2\dd v^2-2\dd v\,\dd\zeta+\gamma+\lambda_0\dd v^2+o(1),
                \qquad 0\le\lambda_0\le C ,
\]
so the semidefinite term preserves strict spacelikeness of graph and tilted cuts. The graph on \(r\ge1.4\) lies in the \(O(e^3)\) region. Interpolate the Kerr time derivative and azimuthal change, and any new rest frame, on a fixed annulus using the strict margin. The Schwarzschild and Kerr bends differ in derivative by \(O(|a_*|^2r^{-3})\) by \cite[Sec.~16.8.2.1]{CollapseVI}. This gives \eqref{eq:finite} by expansion through order four, and \(p_{30}=O(e^3)<e^{2.8}\) in the original ingoing marking for (16.2) there.

Glue the compact piece, end and flat past by \cite[Sec.~16.5.3.3]{CollapseVI}. The scale is positive with simple cone zero, the compact metric tends to Minkowski with bounded first derivatives at the spatial point, and the bounded temporal function keeps its strict margin. The vertex is flat. The Cauchy and uniqueness statements of \cite[Sec.~19]{CollapseII} identify the past and the marked solution.

For \cite[Proposition~16.10]{CollapseVI} this supplies the regular cone, vertex and compact estimates of \cite[Sec.~15.1]{CollapseII}. On scaled end annuli the compact metric and scale differ from flat by \(O(d)\) through three ordinary and high tangential derivatives by \cref{prop:expansion}. The cut shift is smooth bounded and the graph bend \(O(1+|\log d|)\) in physical units with scaled derivatives. These give the null-geodesic bound (16.9) and dispersive coordinates of \cite[Sec.~16.6.1]{CollapseVI}. On \(r\asymp R_0 2^k\) the data errors, scaling the starting radius to one and dividing by the Wide weight, are \(O(2^{-k/2}(1+k+\log R_0)/R_0)\). For large \(R_0\), Sections~16.6.2--16.6.3 there give the wedge and collar comparison and Ricci estimate (16.10). The affine length argument of \cite[Secs.~15.4--15.6]{CollapseII} yields past completeness throughout a Wide neighborhood.

The sphere \(r=1.8\) is trapped by strict Schwarzschild inequalities. Apply \cref{prop:H,lem:actualH,lem:near} with constants uniform near Schwarzschild \cite[Remark~13.2]{Hintz} to obtain the exterior and final parameters. For changes at fixed \(e\), start with flat jets before the interval. Finite-time characteristic dependence, smooth flux normalization at positive mass and \cref{prop:expansion} preserve the strict estimates in finitely many orders, with smooth persistence above them.
\end{proof}

For zero spin take the group \(\mathcal G\) generated by half turns about three orthogonal axes. It fixes no vector but preserves diagonal quadrupoles with distinct eigenvalues. There are invariant trace-free tensors \(T_i\) with \(\sum|T_i|^2=1\). Stabilizers are trivial or act by \(-I\) on the tangent plane, hence trivially on tensor fibers. Average local nonzero extensions over stabilizers, normalize, translate to disjoint patch translates and use cutoffs divided by the square root of the sum of their squares.

Start with a small zero-mean profile polarized along \(\tf{\Hess_\gamma Y_2}\) for such a real diagonal \(Y_2\). Correct the energy moments on the outer thirds by \cite[Sec.~16.4.2]{CollapseVI} with invariant \(T_i\). Single fixed polarizations give zero in the last integral of \eqref{eq:Hpulse}, realizing \(c=0\). Propositions~16.6--16.7 there permit a leading profile nonzero arbitrarily near the start and a final one nonzero arbitrarily near the end on a dense open angular set, reserving it before correcting the moments.

With invariant additions, geometric characteristic uniqueness preserves \(\mathcal G\). At Schwarzschild the stability equations, spaces and radial cutoffs are rotation invariant. Averaging right inverses on invariant inputs and averaging smoothing operators gives an invariant iteration, hence zero final boost and spin. For fixed \(c\ne0\) the nonsymmetric construction gives nonzero final spin by \cref{lem:collapse}.

\subsection{Moving the Cauchy surface to the past}\label{sec:early}

Before the wave use flat Minkowski time \(t_i\), radius \(r\) and \(\vin=t_i+r\). On finite \(\vin\)-intervals near \(\scri^-\) the incoming affine coordinates of \cite[Lemma~17.1 and Sec.~17.2]{CollapseII} agree with these in the flat region and give
\begin{equation}\label{eq:pastaff}
 \begin{split}
 &g_{rr}=g_{rA}=0,\qquad g_{\vin r}=1,\qquad
 g_{\vin\vin}=-1+O(1/r),\qquad g_{\vin A}=O(1),\\
 &g_{AB}=r^2\left(\gamma^\circ_{AB}+r^{-1}S_{AB}+O(r^{-2})\right),
                    \qquad \tr_{\gamma^\circ} S=0 ,
 \end{split}
\end{equation}
with \(\gamma^\circ\) round. The \(-1\) comes from the angular trace equation in \cref{lem:jets}. For \(-\p_r\) and the outgoing normal with \(\vin\)-component one, expansions are
\begin{equation}\label{eq:oldsign}
                       -2/r+O(r^{-2}),\qquad 1/r+O(r^{-2})
\end{equation}
since the latter has radial and angular parts \(1/2+O(r^{-1}),O(r^{-2})\) and \(\p_\vin\log\sqrt{\det g_{AB}}=O(r^{-2})\) by trace-freeness.

For uniformity at large times put \(V_i=t_i+r_i,\ y=V_i/(2r_i)\) in inversion coordinates. On \(V_i\asymp R\), \(0\le y\le0.55\), we have \(d\asymp R^{-1}\). In \((V_i/R,R/r_i,\omega_i)\), \(r_i^{-2}g\) differs from compact flat space by \(O(R^{-1})\) in ordinary derivatives by \cref{prop:expansion} and Taylor division using the defining function \(R/r_i=2Ry/V_i\). Affine normalization in a fixed small collar preserves this estimate in \((\vin/R,R/r,\omega)\) by smooth dependence of transverse geodesics and radial normalization \cite[Lemma~17.1]{CollapseII}, with bounded physical cut shifts. The scaled time-time and time-angle errors start in powers three and two of \(R/r\), so \eqref{eq:pastaff} holds with angular remainder \(O(R/r^2)\) inside parentheses, also under \(R\p_\vin,r\p_r\) and angular derivatives. Its contributions \(O(r^{-2}),O(R/r^3)\) to time and radial area derivatives preserve \eqref{eq:oldsign}.

Join the charts on \(c<y<2c\) by interpolating their \(O(R^{-1})\) scaled change with the round exponential for angles. Scaled \(C^2\) comparison preserves the sphere signs there and in the remaining inversion sector. Denote the joined coordinates by \(t_i,r,\omega\), with \(t_i=\vin-r\) in the affine collar. The cones are uniformly close to flat at large radius and the graph \(t_{\Sigma_+}=O(1+\log r)\) with scaled derivatives by \cite[Secs.~16.2.1 and 16.5.3.2]{CollapseVI}.

For large \(T_0\) set
\[
        t_i=-T_0+\zeta(r/T_0)(T_0+t_{\Sigma_+})
\]
where \(\zeta\) increases from zero to one on \([2,10]\), constant outside, with \(\zeta'\le1/4\). The graph \(\Sigma_-\) is flat near the center and spacelike by the slope margin. Its spherical leaves retain strict signs by \eqref{eq:oldsign} and scaled \(C^2\) comparison, since the angular dependence of the bend tends to zero in scaled units. Tangency at a maximum of radius and outward mean curvature comparison exclude closed future or past trapped surfaces on it.

Projection along a complete timelike flow onto \(\Sigma_+\) is a proper local diffeomorphism equal to identity outside a compact set, hence a one-sheeted covering. Every inextendible causal curve crosses the graph since it crosses \(\Sigma_+\) and cannot remain imprisoned between the graphs in a compact region. The crossing orientation is fixed. Thus the two surfaces are Cauchy in the same development.

Every point of \(\Sigma_-\) escapes. Follow an outward timelike curve at radial speed \(1/2\) in \(t_i\) with fixed angle. From the flat center it meets the wave at radius at least \(T_0/3-O(1)\) by \(\vin=t_i+r\). Large-radius cone bounds hold until it reaches \(\Sigma_+\) in the escaping exterior of \cref{lem:actualH}, since \(t_{\Sigma_+}=O(1+\log r)\). This also covers the common end. The compact trapped sphere lies strictly to the future. Small incident changes preserve the construction by finite-time Cauchy stability and uniform rest-frame estimates on the end, making any small boost already in the flat past.

\begin{lemma}\label[lemma]{lem:nokid}
For the principal pulse, each of \(\Sigma_-\) and \(\Sigma_+\) contains a relatively compact ball admitting no nonzero Killing initial datum. The same holds for a retarded solution with flat earlier region and smooth compactly supported news of constant positive angular energy.
\end{lemma}

\begin{proof}
A global KID extends to a Killing field \(K\) on the development. Solve \(\nabla^a\nabla_a K=0\) with the collar data of \cite[Sec.~Zd1.2]{CollapseI}. Its symmetric gradient solves a homogeneous wave equation by the vacuum commutator with zero Cauchy data. In \eqref{eq:pastaff} the \(rr,rA,rv\) equations give
\[
 \p_r K^v=0,\qquad
 \p_r K^A=-\gamma_r^{AB}\p_B K^v,\qquad
 \p_r K^r=-\p_v K^v-g_{vA}\p_r K^A ,
\]
where \(\gamma_r^{AB}\) inverts \(g_{AB}\). Integration with tangential derivatives gives
\[
 K^v=\alpha,\qquad K^A=Y^A+r^{-1}D^A\alpha+O(r^{-2}),
                  \qquad K^r=-r\p_v\alpha+O(1).
\]
The \(r^2\) terms in \(vA,AB\) give \(\p_vY=0,\ \lie_Y\gamma^\circ=2b_1\gamma^\circ,\ \alpha=f_1+vb_1,\ b_1=\diver Y/2\). The flat past restricts \(f_1,b_1\) to degrees zero and one by the Minkowski generators. The trace-free order-\(r\) equation is
\[
            \alpha\,\p_v S+\lie_Y S-b_1 S+2\ttf D^2\alpha=0.
\]
Differentiating gives \(\alpha\p_v N^-+\lie_Y N^-=0\). Pair with \(2N^-\) and integrate. Time integration contributes \(-b_1 I\) and the Lie derivative \(Y I+4b_1 I\), so constant \(I>0\) forces \(b_1=0\).

A nonzero rotation \(Y\) acts at its poles by a skew endomorphism with no kernel on trace-free two-tensors. There \(f_1=0\) would force vanishing news, and \(f_1\ne0\) constant norm, again zero by compact support. Thus \(Y=0\) and \(f_1\p_v N^-=0\) similarly forces \(f_1=0\). The field vanishes in the flat past and hence everywhere by Killing transport. On exhausting balls the possible central jets \((K,\nabla K)\) form nested finite-dimensional subspaces determining the fields uniquely. If all were nonzero their intersection would give a global KID.
\end{proof}

\subsection{Variations of the shear and the energy}\label{sec:variations}

We use the openness argument of \cref{sec:var} also for incident waves. At a principal pulse \(B^-=D=0,\ \mi=1\). At fixed \(e\) the characteristic estimates of \cref{lem:collapse} and \cref{lem:near,lem:compare} give locally Lipschitz dependence of the final frame, choosing axes smoothly near nonzero spin. In \eqref{eq:boost} a frame change on the old field costs at most \(C_e\|D\|_{C^1}\) times the parameter change, arbitrarily small on shrinking the neighborhood. The incoming rest frame depends smoothly on the flux. Thus an invertible incoming derivative persists up to arbitrarily small Lipschitz error after the fixed reference boost, which is near identity for small \(e\).

For unrestricted news, variations disjoint from the pulse prescribe arbitrary final shear with zero first flux variation. Ten directions give all degree-two components of \(B^-\), hence an isomorphism for \(\Pi_2 D\) by \eqref{eq:Dsummary}. For compact shear use
\[
 S\longmapsto (1+\delta I/I)^{1/2} S
\]
with any small real quadrupole \(\delta I\), since \(I>0\) pointwise. This adds exactly \(\delta I\) without changing the flux four-vector. By \eqref{eq:memory} the five parameters give an isomorphism on the electric quadrupole. Thus \eqref{eq:Nfour} gives local bi-Lipschitz maps onto the news quadrupole or its real projection in a fixed phase convention. The real projection of \eqref{eq:axis} has a repeated eigenvalue, hence empty interior. This proves open density in both spaces. An invariant real diagonal variation with distinct eigenvalues suffices under \(\mathcal G\).

For general cuts we need both outer coefficients about the final spin. Fix \(c\ne0\) and choose a real quadrupole \(J\) with both nonzero about \(c\). Use \(\delta I=\varepsilon J\) in either space. At the principal pulse
\[
 \Delta_\gamma(\Delta_\gamma+2)\alpha=-4\varepsilon J,\qquad
 B^-=-2\tf{\Hess_\gamma\alpha}.
\]
By \eqref{eq:Dsummary} the derivative of \(D_2\) is three times the corresponding electric spin component. Since \(D=0\), the final-frame derivative uses only the reference boost and axes. By \(a=e^2c+O(e^3)\), \eqref{eq:boost}, \eqref{eq:Nfour} and \eqref{eq:ratio}, both derivatives of \(\aaamp_{\pm2}\) are nonzero for small \(e\). Fix such \(e\). For nearby pulses the incoming difference quotients are uniformly close in \(C^1\) by smooth flux dependence and \cref{lem:mass}. The preceding frame estimate therefore keeps both scalar quotients in small disks about nonzero numbers. Every zero becomes nonzero for small nonzero \(\varepsilon\), and existing nonzero coefficients persist by continuity. This gives open density also in the compact shear subspace. Applying \cref{thm:transfer} with \(q=4\) and using \(\Sigma_-\) proves the incoming assertions of \cref{thm:formation}.

\subsection{Varying the incoming Weyl data at fixed energy}

On \(I_*\) add shear \(S=hH\) with \(h=O(e^3)\), zero mean, fixed polarization on disjoint constituent intervals, constant angular energy and common time centroid of energy. Starting with the constant \(W_2\) of the principal pulse,
\begin{equation}\label{eq:block}
          \Delta(W_3)_a=\tfrac12 h^2
                      \int H_a{}^b D^j\p_v H_{bj}\,\dd v .
\end{equation}
Indeed in \eqref{eq:pW3} the integrated divergence vanishes. The linear part of \(W_2\) integrates to zero by zero mean, the antisymmetric quadratic term vanishes by fixed polarization and the integrated mass term is constant by the two energy conditions \cite[p.~164]{CollapseVI}. Thus single profiles on disjoint intervals contribute zero to \eqref{eq:block}.

For \(q=5\) use paired profiles as in \cite[Corollary~16.4]{CollapseVI}. On a patch, \(Af+Bg\) times a polarization squaring to identity with zero means and \(\int f\dot g=1\) contributes \(A\dd B-B\dd A\) to the integral. For a prescribed form \(\sum h_j\dd\omega_j\) take both signs of
\[
        A+\ii B=\chi_i\sqrt{(D_0\pm h_j)/k}\,\exp(\pm\ii k\omega_j)
\]
on disjoint intervals, with \(\sum\chi_i^2=1,\ D_0>\max\|h_j\|_\infty\). The sum is twice the form. Large \(k\) leaves both energy deficits correctable by positive squared amplitudes on opposite sides of the centroid as in \eqref{eq:Hpulse}. Choices vary smoothly near zero. Invariant patches with \(A+\ii B\) a small multiple of \(\chi_i\exp(\ii tY_2)\) give a multiple of \(t\dd Y_2\).

Real quadrupole one-forms supply ten parameters by \eqref{eq:W3result}, with unchanged flux frame. Since \(d_0\) vanishes at zero higher one-form, the same boost estimate gives open density. The invariant gradient gives a nonaxisymmetric quadrupole. Smooth zero-mean profiles remain free up to normalization of the nonzero pairing and energy corrections.

\subsection{Prescribing the next Weyl component}

Now fix energy and \(W_3\). Place disjoint pairs of identical translates symmetrically about \(v_c\in I_*\), taking first, second and third derivatives of even bumps respectively. Denote the first two pairs by \(f_1,f_2\), with first nonzero moments \(\int v^j f_j\,\dd v=b_j\ne0\), \(j=1,2\), and the third-derivative pairs by \(g_i\), with moments through order two zero and unit derivative energy. Small smooth changes of the even bumps are allowed. For a real trace-free tensor \(T\), an independent real quadrupole tensor \(X_2\), \(B_j=\int|\dot f_j|^2\,\dd v\) and \(I_0>0\), set
\begin{equation}\label{eq:pairblock}
 S=h H,\qquad H=f_1 T+f_2 X_2+
         (8I_0-B_1|T|^2-B_2|X_2|^2)^{1/2}\sum_i g_i T_i.
\end{equation}
For \(T,X_2\) small the square root is positive. Disjoint support and \(\sum |T_i|^2=1\) give added angular energy \(h^2 I_0\) with centroid \(v_c\), and \eqref{eq:block} vanishes. The comparison mass is \(1+h^2 I_0\), angular momentum \(a_*\) and center zero.

In the reversed frame let \(\tilde m=\bar m\), \(\tilde\eth\) be the corresponding raising operator and \(\sigma^-=\tfrac12 S_{\tilde m\tilde m}\). With dots denoting \(\tilde u=-v\) derivatives, the linearization of \eqref{eq:boundarysystem} at \(P=-1,Q=R=0\) gives \(\ddot A_0=-\tilde\eth^4\bar\sigma^- -3\dot\sigma^-\). The raising operator annihilates the initial dipole \(W_3\), and \(W_4\) does not enter the lower transport equations. Thus over \(I_*=[v_l,v_b]\) the linear change of \(W_{4,\tilde m\tilde m}\) is
\[
  -\tfrac12\tilde\eth^4\int_{v_l}^{v_b}(v_b-v) S_{\ov{\tilde m}\ov{\tilde m}}\,\dd v
              +\tfrac32\int_{v_l}^{v_b} S_{\tilde m\tilde m}\,\dd v,
\]
which equals \(h\mathcal D_4 T\), with \(\mathcal D_4 T=\tfrac{b_1}2\tilde\eth^4 T_{\ov{\tilde m}\ov{\tilde m}}\). The multipliers \(E_\ell\) give an isomorphism \(H^{l+4}\to H^l\) on both real polarizations. Nonlinear terms are \(h^2\) times smooth expressions of order at most two. Quadratic terms in \(W_2,W_3\) use zero and one angular derivatives, transport to \(W_4\) adds one, and \(S*W_2\) uses at most two. Changing the stationary mass at fixed angular momentum also costs \(O(h^2)\).

Write \(E_*\) for the constant mismatch after the principal pulse, \(\|E_*\|_{H^l}\le C_l e^3\) by \cref{lem:collapse}. For \(\delta W_{4,\tilde m\tilde m}=h Z_4\) solve
\begin{equation}\label{eq:W4implicit}
             \mathcal D_4 T+ E_*/h + h\,\mathcal F(T,X_2,h)= Z_4.
\end{equation}
Fix \(l\) large for the required spacetime estimates, then take \(h=L_0e^3\) with \(L_0\) large and \(e\) small. Since \(\mathcal F\) and its first derivatives are bounded from the small \(H^{l+4}\) ball to \(H^{l+2}\), applying \(\mathcal D_4^{-1}\) gives a contraction for small \(Z_4\). The nonlinear gain of two derivatives gives smoothness, with smooth parameter dependence and
\begin{equation}\label{eq:Xfeed}
                 \|\p_{X_2} T\|_{H^{l+4}}\le C h .
\end{equation}
Invariant inputs and partition preserve \(\mathcal G\).

For \(q=6\) the quadrupole of \(Z_4\) gives an invertible response by \eqref{eq:W4result}. In \eqref{eq:boost} and \eqref{eq:logshift} the transformed low modes depend only on \(\Pi_2 A_1,d_1\), both zero at \(Z_4=0\). After division by \(h\) the same Lipschitz argument gives open density. A real diagonal tensor with distinct eigenvalues gives the invariant example.

\Needspace{6\baselineskip}
\subsection{The response to the second time moment}

For compact incident waves the time integral in \cref{lem:pair} acquires an incoming term.

\begin{lemma}\label[lemma]{lem:secondmoment}
Consider the linearized Schwarzschild solution with zero perturbation before a compact incident shear \(S\), and zero moments \(\int S=\int v S=0\). In the normalization of \eqref{eq:lowconstants} its quadrupole coefficient is
\begin{equation}\label{eq:secondmoment}
          \delta a_2=-3M\int_{\R} v^2 (S_{mm})_2\,\dd v .
\end{equation}
\end{lemma}

\begin{proof}
Project to degree two, which decouples on Schwarzschild. Set \(s_0=(S_{mm})_2\) and write \(U_K\sim\sum_{j\le3}r^j F_j(v)\) at fixed advanced time. Since the outgoing vector is \(2\p_v+(1-2M/r)\p_r\), the incoming curvature \(-\p_v^2s_0/(2r)\) gives \(F_3=-2\p_v^2s_0\). By \eqref{eq:Tpm},
\[
     2(4-j) F_{j-1}'=-(4-j)(j+1)F_j-2M(j+1)(j-1)F_{j+1}.
\]
With \(\mathcal I f(v)=\int_{-\infty}^v f(t)\,\dd t\) this yields
\begin{align*}
 F_2&=4s_0',& F_1&=-6s_0+3Ms_0',&
 F_0&=6\mathcal I s_0-3M s_0,\\
 F_{-1}&=-3\mathcal I^2 s_0+\tfrac34M^2 s_0,&
 F_{-2}&=0 .
\end{align*}
These functions have compact support by the moment conditions, \(\int F_j=0\) for \(0\le j\le3\), and \(\int F_{-1}=-\tfrac32\int v^2s_0\).

After the pulse linearized shear, mass and \(W_3,W_4\) differences vanish by \eqref{eq:ptransport} and the moments. In \cref{prop:incoming}\textup{(iii)} the \(r^{-2}\) quadrupole vanishes and \(L_{-3}K_*=0\) gives \(K_*=c_0(1-y)^{-2}\). Hence \(\phi_K\) starts with \(4c_0/u_K^2\), independent of \(|u_K|/r\), since the mass time shift and normalization enter later. Taking the first two radial Taylor coefficients in the early joint expansion gives
\[
 A^K_{2}( -\infty)=0,\qquad A^K_1(-\infty)=0,\qquad
 |\phi_K|\le C|u_K|^{-2}.
\]
The \(w^2\) coefficient multiplies the \((|u_K|w)^2\) coefficient by \(|u_K|^2\), still leaving a vanishing remainder. The bound extends to \(y=0.55\) by the interior spatial expansion.

From the end of the pulse to \(y=0.55\), \(U_K=O(r^{-3})\) uniformly. Indeed near zero \eqref{eq:slot}, \(\Omega_c\asymp d^2 y\) and \cref{prop:expansion} with the vanishing \(r^{-2}\) coefficient bound \(y^3 U_K/d^3\) with ordinary scaled derivatives. At fixed \(d\) its Taylor coefficients through order five vanish by \(F_3,\ldots,F_{-2}=0\) on late cuts. Thus it is \(O(y^6)\) and \(d\,y\asymp r^{-1}\). At bounded advanced times use the transverse expansion directly.

At late \(u_K\), \eqref{eq:profile} for \(j=2\) bounds \(|\phi_K|\lesssim u_K^{-2}\) by \cref{prop:incoming,rem:difference}. The full time integral of \(U_K\) is therefore regular at the future horizon and solves the homogeneous stationary equation. At infinity
\begin{equation}\label{eq:bothends}
          \lim_{r\to\infty} r\int_{\R} U_K\,\dd v
                    =\int_{\R} F_{-1}\,\dd v + \int_{\R} A^K\,\dd u_K .
\end{equation}
The first term comes from the bounded incoming interval, the intervening \(O(r)\) interval costs \(O(r^{-1})\) after rescaling, and dominated convergence in \(u_K=v-2r_*\) gives the last term. The only horizon-regular stationary quadrupole is a multiple of \(\Delta^2\), so the integral vanishes. The outgoing transports of \cref{lem:pair} with zero early Taylor limits give \(\delta a_2=-2M\int A^K\). This proves \eqref{eq:secondmoment}.
\end{proof}

\begin{proof}[Completion of the proof of \cref{thm:real}\textup{(a)}]
Set \(Z_4=0\) in \eqref{eq:W4implicit} and vary the ten real parameters of \(X_2\). Divide shear differences by \(h|X_2-X'_2|\). By \eqref{eq:Xfeed} the variation of \(T\) disappears in the limit as \(e\to0\), and \(g_i\) have zero moments through order two. Thus along any converging unit direction the limiting shear has zero mean and first moment and second moment \(b_2\) times that direction. The smooth bounds for \eqref{eq:W4implicit} and explicit profiles supply subsequential limits at the required orders.

Integrating first variations along the parameter segment in \cref{lem:collapse} gives convergence on the exterior slice to the Schwarzschild characteristic response, zero before \(I_*\). By \cref{lem:compare,lem:secondmoment} and the difference-quotient argument in \cref{sec:rank}, \(\Pi_2\nn/h\) differs from
\[
                 X_2\longmapsto -\frac{144 b_2}{E_2}(X_{2,mm})_2
\]
by a map of Lipschitz constant tending to zero. This is an isomorphism also on invariant quadrupoles, and \eqref{eq:axis} has empty interior among complex diagonal trace-free matrices. For all three constrained families the parameter directions persist on open sets of smooth profiles with the normalizing integrals away from zero and the square root in \eqref{eq:pairblock} positive. Continuity and density on these slices prove open density in the families.
\end{proof}

\section{Mass inflation for spacelike data}\label{sec:collapse}

Fix the rotating pulse of \cref{sec:pulses} with \(c\ne0\) and allow the leading pair \((\mu,B)\) and higher coefficients of \eqref{eq:spaceclass} to vary. The coefficient of \(V^{-4}\) may now be polynomial in \(\log V\).

\subsection{Persistence and the conserved polynomial}\label{sec:persistence}\label{sec:log}

The band between \(\Sigma_-\) and \(\Sigma_+\) where they differ is compact. For nearby vacuum data on \(\Sigma_-\), finite-time Cauchy stability in a slightly larger wave chart gives a nearby \(\Sigma_+\) equal to the new surface at infinity and Cauchy by the same proper projection. The prescribed powers are stronger than the Wide weights. Thus the new data are Wide close and satisfy \eqref{eq:finite}, with local Lipschitz dependence on compact sets in each fixed order given enough initial derivatives. By \cref{lem:collapse,prop:H,lem:actualH}, past completeness, trapping, complete future null infinity, rotation and outflow persist. The early sphere inequalities follow by strictness on compact annuli, small-sphere expansions and comparison with flat spheres at infinity. Timelike escape persists by compactness on the finite part and uniform exterior bounds on the end.

In the final frame,
\begin{equation}\label{eq:logfield}
      r_{\rm aff}^4\Psi_0=\mathfrak D(\log r_{\rm aff},\omega)+o(1),
\end{equation}
for a time-independent spin-two polynomial. Indeed by \eqref{eq:incoming-extr} the square of the first trace-free angular coefficient is pure trace, and \cref{lem:affreg} conserves the order-two trace-free polynomial coefficientwise. The weights in \eqref{eq:spaceclass} leave positive margin above order two even after one order of optical loss. All coefficients vary continuously in fixed angular norms by \cref{lem:near}. Define
\begin{equation}\label{eq:Apoly}
           \aaamp_m(t_0)=\tfrac{16}{5}(1+\p_{t_0})\mathfrak D_{2m}(t_0-\log 2).
\end{equation}
Then \eqref{eq:Ulaw} and \eqref{eq:ann} hold with \(q=4\) and coefficients \(\aaamp_m(\log V)\), with a power gain in the errors.

Indeed the mass and gauge subtractions of \cref{lem:masslimit} use only boundedness up to logs at first order and single-slot cancellation at second order. Differentiating \eqref{eq:Fforward} yields the entire real order-zero term of \(r^4\Psi_0\) on each harmonic,
\begin{equation}\label{eq:derivprofile}
       \sum_j [t_0^j]\mathfrak D_{\ell m}\,
                       \left.\p_z^j\big(r^z T_{z\ell}(y)\big)\right|_{z=0}.
\end{equation}
The beta integral permits the extra logarithms near \(z=0\). These derivatives solve the logarithmic equations and give exactly \(\mathfrak D(\log T-\log W)\) at \(W^0\). After subtraction the highest log coefficient has zero value at one, also at imaginary \(z\) since multiplication by \(W^z\) preserves positive real orders. Uniqueness in \eqref{eq:Jacobi} and log descent finish the identification.

For \(\ell=2\) the factor of \(y^{z-4}\) is \((1+z)/5\). Since \(2ry=V+O(1+\log r)\), the leading term is \(r^4 V^{-4}\tfrac{16}5(1+z)(V/2)^z\), giving \eqref{eq:Apoly}. Higher degrees gain \(r/V\). The Euler integral estimate of \cref{prop:nonpeel} is uniform on a small \(z\)-circle after factoring \((ry)^z\), which adds only log powers under differentiation. Angle changes cost \(O(1/r)\). Two scaled metric derivatives and frame Taylor expansion as there bound the higher joint remainder by \(Cr^{-\delta}(r/V)^{-C'}\) in symbols. Thus on \(r\asymp R=T^\beta\), \(\beta<1\) sufficiently close to one, all errors gain a power relative to \(r^4 T^{-4}\).

For bounded radii subtract \(V^{-4}P[\aaamp(\log V)]\), stationary at fixed \(V\). The cutoff iteration concluding \cref{prop:minus}, now using \eqref{eq:static} with weight \(4-\omega\), gives for the analogous norms through \(k\ge6\) logarithmic time derivatives
\[
 M_k^+\le C_k\left(R^\omega T^{-4}
            \big(T^{-\eta}+(R/T)(1+\log T)^C\big)+(R/T)M_{k+2}^+\right).
\]
The first term comes from the annular commutator and time derivatives on the profile. Choosing \(\beta\omega<\min(\eta,1-\beta)\) proves the assertion.

\subsection{Transmission of the logarithmic terms}\label{sec:logtrans}

Suppose both \(\aaamp_{\pm2}\) are nonzero polynomials. Let \(b\) be the maximum degree over nonzero modes \(m\ne0\), \(b_0\) the maximum including \(m=0\). In \eqref{eq:angularid} the derivative \(n_f\) holds \(V\) fixed. Thus \cref{prop:minus} gives \(\negamp_m=\aaamp_m(\log V)/4\), including on the fixed slab, since all power gains absorb fixed log powers.

At \(T\) put \(a_m^T=\aaamp_m(\log T)\), \(d_m^T=(4\aaamp_m-\aaamp_m')(\log T)\). In \eqref{eq:G} and \eqref{eq:affine} replace \(qP,q\negamp_*\) by \(P[d^T],\negamp_*[d^T]\) with \(\negamp_*[d]=\sum(d_m/4)\,{}_{-2}Y_{2m}\) and use \(T^{-5}\) outside. These remain exact Kerr solutions. The first time derivative of the leading coefficient at \(T\) is \(-T^{-5}d_m^T\), the second \(O(T^{-6}(1+\log T)^{b_0})\) on the window. This gives \cref{lem:match}, with the stationary cancellation \eqref{eq:staticminuszero} unchanged.

In \cref{prop:comparison} replace \(T^{-q}\) in the comparison bound and \eqref{eq:improve} by \(T^{-4}(1+\log T)^{b_0}\). Division by \(\varrho\) and interpolation still give \(o(1)\). The cubic integral in \cref{prop:transport} is \(O(T^{-6})\) since this bound is \(O(T^{-3})\). Thus \cref{lem:read,prop:transport} apply with \(\nu_0=5,\nu_1=4\) and
\begin{equation}\label{eq:polyinput}
 \begin{aligned}
 f_0(T)&=4T^{-5}\sum_m
       \frac{10M\,d_m^T}{8(-2d_*+\ii h_m)}
          \,32d_*^5\,\mathrm B(3+\ii h_m/d_*,3-\ii h_m/d_*)\,{}_{-2}Y_{2m},\\
 f_1(T)&=T^{-4}\sum_m a_m^T p_m(r_-)\,{}_2Y_{2m}.
 \end{aligned}
\end{equation}

The normalized coefficients \(T^{\nu_i} f_i(T)\) vary by \(o(1)\) over a period. Both outer coefficients stay bounded away from zero since \(4-\p_{t_0}\) is invertible on polynomials and their factors in \eqref{eq:polyinput} are nonzero. The pointwise period lower bounds for the squared norms of \(\mathscr H_i,\mathscr R_i\) therefore persist even at poles where a lower log degree may be needed. For \(i=0\) the angular drift over one early period is \(O(|u|^{-1-\eta})\). For \(i=1\) the flow error is \(O(T^{-3}+T^{-\eta})\) by integrable Lipschitz bounds, \(|\shB-\shB_\infty|\lesssim\varrho\) and
\[
 \int_{-T+t_T}^{u}\varrho(s,T)\,\dd s\lesssim T^{-3},\qquad
 \int_{-\infty}^{-T+t_T}\|\shB_\infty(s)\|_{C^0}\,\dd s\lesssim T^{-\eta}.
\]
The limiting maps and inverses are locally Lipschitz in \(u\). These errors and the \(O(X)\) label errors along geodesics and verticals absorb the polynomial angular losses in \(\log T\).

Equations \eqref{eq:negative0} and \eqref{eq:tau1} now give locally uniformly
\[
        -\tau_0\asymp1,\qquad c v^{-8}\le-\tau_1\le C v^{-8}(\log v)^{2b}.
\]
Since \(p_0(r_-)=0\) and \(p_m(r_-)\ne0\) otherwise, \(v^4 f_1(v)/(\log v)^b\) tends to a nonzero quadrupole. Disk integration as in \eqref{eq:period} gives the full lower bound in \eqref{eq:lograte}. Pointwise bounds suffice for \eqref{eq:graphs} since \(X^{1/2}v^4(1+\log v)^b\to0\), and for attachment by disk divergence of \(-\tau_1/\an\). Along the lines of \cref{sec:weak} the squared period bound and \(|\alpha_1|\lesssim v^{-4}(1+\log v)^b\) give norm integral at least \(cv^{-4}(1+\log v)^{-b}\), contradicting \eqref{eq:holint} for every \(\mathfrak p>1\).

\subsection{A free variation of the spatial curvature}\label{sec:free}

On \(\Sigma_-\) we vary the order-two metric term while fixing \((\mu,B)\) and the order-three second form. For a real quadrupole \(J\) set
\begin{equation}\label{eq:TT}
 H_{rr}=6r^{-2}J,\qquad H_{rA}=r^{-1}D_A J,\qquad
 H_{AB}=-3J\gamma^\circ_{AB}-(\ttf D^2J)_{AB}.
\end{equation}
For radial weight \(r^{-s}\) and unit-frame coefficients \(a_1J\), \(b_1D_A J\) and \(c_1J\gamma^\circ_{AB}+d_1(\ttf D^2J)_{AB}\), the Euclidean transverse trace-free conditions are
\begin{equation}\label{eq:TTrel}
       a_1+2c_1=0,\qquad (3-s)a_1-6b_1=0,\qquad
                       (3-s)b_1+c_1-2d_1=0 ,
\end{equation}
by \(\diver\ttf D^2J=-2\,\dd J\). Thus \eqref{eq:TT} satisfies them at \(s=2\).

\begin{lemma}\label[lemma]{lem:variation}
For all data in a sufficiently small neighborhood of the principal Cauchy data there is a smooth variation \((h(\epsilon),k(\epsilon))\) starting at the given data, in the vacuum space of \eqref{eq:spaceclass}, with
\begin{equation}\label{eq:changeh}
     h(\epsilon)-h(0)=\epsilon H+O_{\rm b}(r^{-3}),\qquad
     k(\epsilon)-k(0)=O_{\rm b}(r^{-4}).
\end{equation}
The difference at any required fixed level is \(O(|\epsilon|)\) uniformly after shrinking the neighborhood in sufficiently high norms.
\end{lemma}

\begin{proof}
For
\[
 \Phi(h,k)=\big(\operatorname{Scal}(h)+(\tr_h k)^2-|k|_h^2,\
                              \diver_h (k-(\tr_h k)h)\big),
\]
the flat linearizations are \(\diver\diver P,\diver Q\) on the respective Euclidean trace reversals \(F\mapsto F-(\tr F)\delta\). Adding \((\epsilon H,0)\) gives no \(r^{-4}\) error by \eqref{eq:TTrel}. At \(r^{-5}\) only \(H\) and leading data enter, without logs. Quadratic terms start at \(r^{-6}\).

Cancel the \(r^{-5}\) error by orders \(r^{-3},r^{-4}\) in metric and second form. The maps
\[
  P(\omega)\mapsto r^5\diver\diver(r^{-3}P(\omega)),\qquad
  Q(\omega)\mapsto r^5\diver(r^{-4}Q(\omega))
\]
have sphere adjoints the Euclidean Hessian and negative symmetric gradient on scalar and vector fields homogeneous of degree two, evaluated at \(r=1\). Indeed annular integration gives identical boundary terms at the two ends and logarithmic radial integral. Neither affine functions nor Euclidean Killing fields have this degree. With injective angular symbols of both adjoints, composition with the adjoint gives invertible elliptic operators on the sphere. Use the resulting continuous right inverses and undo trace reversal. The residual and parameter derivative are \(\Ob(r^{-6}(1+\log r)^C)\), the former zero at \(\epsilon=0\).

Write \(J_0(\psi,W)\) for the scalar and vector additions
\begin{equation}\label{eq:laprepair}
             \psi\delta,\qquad \p_i W_j+\p_j W_i-\tfrac12\delta_{ij}\p_l W_l .
\end{equation}
Their flat linearization is \(\mathcal L=(-2\Delta_{\R^3},\Delta_{\R^3})\) componentwise. With \(t=\log r,\ b_{\rm end}=3+\epsilon_0\), it is an isomorphism from \(\e^{-b_{\rm end}t}H^k\) to \(\e^{-(b_{\rm end}+2)t}H^{k-2}\) on \(\R_t\times\sph\). Indeed the conjugated scalar symbol after multiplication by \(r^2\) is \((\ii\xi-b_{\rm end})(\ii\xi+1-b_{\rm end})-\ell(\ell+1)\), of modulus comparable to \(1+\xi^2+\ell(\ell+1)\) since \(b_{\rm end}\) is nonintegral.

For tentative end data \(d^\epsilon\) and a cutoff \(\zeta\) zero below \(R\), one above \(2R\), solve on the cylinder
\[
       \mathcal L(\psi,W)+\zeta\big(\Phi(d^\epsilon+J_0(\psi,W))
                                      -\mathcal L(\psi,W)\big)=0
\]
extending the cutoff term by zero. At zero parameter and unknown the equation holds and its derivative differs from \(\mathcal L\) by \(O(R^{-1})\) in operator norm for fixed high \(k\). The scaled coefficients of this difference vanish at \(h=\delta,rk=0\) and zero scaled derivatives, and the cutoff has uniform differentiated bounds. Since \(b_{\rm end}+2<6\), product estimates give a smooth map locally. For large fixed \(R\) the implicit function theorem gives a solution \(O(|\epsilon|)\), exact above \(2R\). Higher orders follow from interior elliptic estimates on enlarged unit cylinders and square summation. After conjugation the system is uniformly elliptic, top unknown derivatives enter the principal part by quasilinearity, and higher scaled coefficient bounds multiply lower norms. The differentiated equations give smooth dependence at all orders.

Cut the additions off below \(3R\), unchanged above \(4R\). Repair the compact error on a ball containing this annulus and the KID-free ball of \cref{lem:nokid} by \cite[Lemma~11.5]{CollapseI}. The constraint variables differ by smooth algebraic changes, and the supported correction is smooth and zero at \(\epsilon=0\).
\end{proof}

\subsection{The two outer coefficients on spacelike data}\label{sec:polardensity}

Write \(\mathfrak D^{\rm in}\) for \eqref{eq:logfield} at \(\scri^+\) in the initial frame. With \(\Lambda\) from final to initial coordinates including axis alignment and dyad phase \(\vartheta_0\) as in \eqref{eq:boost}, the common-ray calculation gives
\begin{equation}\label{eq:lorpol}
 \mathfrak D(t_0,\omega')=
       c^{-2}\e^{2\ii\vartheta_0}\mathfrak D^{\rm in}(t_0+\log c,\omega).
\end{equation}
A cut shift has \(O(r^{-1})\) null rotation, while \(r^{5-j}\Psi_j\) for \(j\ge1\) grow at most logarithmically by radial Bianchi integration from the simple pole with logs. Thus the polynomial is cut independent.

As in \cref{sec:time}, compute at \(1/2<y=(t+r)/(2r)<1\) in initial coordinates. The scaled past to the data stays on bounded annuli away from the origin at each fixed \(y\). After the stationary time change, wave gauge dependence on scaled data gives mass plus \eqref{eq:plane} at first order and the flat linearized equations with their quadratic source at second order. The polynomial is the coefficientwise limit at one of the order-zero term of \(r^4\Psi_0\). Indeed in the early joint expansion \(W=|u_0|/r\) the final-frame \(W^0\) polynomial is \(\mathfrak D(\log|u_0|-\log W)\), and higher spatial orders cannot contribute. At spatial order zero in \(r^4\Psi_j\) for \(j\ge1\), the radial bounds give
\[
                 O\big(W^{1-j}(1+|\log W|)^C\big),\qquad 1\le j\le4 .
\]
The Lorentz rotation off the aligned rays contributes \(O(W^j)\) from slot \(j\), leaving just \eqref{eq:lorpol}.

For first-order coordinate changes acting on first curvature, \cref{lem:mass} gives a double zero in the extreme and a simple zero in the neighbor, preserved by this rotation. The transverse projection in \cref{sec:stability} has bounded first scaled derivatives and stationary time change is logarithmic. By \cref{lem:affreg} the optical corrections to scaled time and angle are \(O(|u_0|^{-1}W^{1-\eta_0})\) and \(O(|u_0|^{-1}W^{2-\eta_0})\), and the physical radius correction \(O(W^{1-\eta_0})\). In radius units, stripping radial powers and taking one scaled derivative thus costs at most \(O(W^{-\eta_0})\) up to logs for arbitrarily small \(\eta_0\). A displacement differentiates the double zero and a slot change sees at most the neighbor, so both vanish in the limit.

For \eqref{eq:changeh} first metric terms agree. The second-order quadratic sources therefore cancel exactly even for finite \(\epsilon\), giving \(\epsilon\) times the linearized flat curvature of \((H,0)\). On the data surface \(E=-\tfrac12\Delta_{\R^3}H,\ B^{\rm mag}=0\) by Gauss--Codazzi. With \(n_r=x/r\), \(\p_i n_r^j=(\delta_i^j-n_{r,i}n_r^j)/r\) and the transverse trace-free conditions give
\[
 (\Delta_{\R^3} H)(n_r,n_r)=
        \Delta_{\R^3}(H_{rr})+4r^{-1}\p_r H_{rr}+6r^{-2} H_{rr}
                          =-36r^{-4}J .
\]
The Laplacian preserves degree and parity. Thus \eqref{eq:TTrel} at \(s=4\) gives coefficients \((18,-3,-9,-3)\) for \(E\).

Put \(V_0=r^4\delta\Psi_0\) for the unit variation. At \(t=0\), \(\delta\Psi_0=2E_{mm},\ \delta\Psi_1=-E_{n_r m}\) give \(2\eth\,\delta\Psi_1=-\delta\Psi_0\). The flat time derivative in \cref{sec:rank} yields \(V_0'(1/2)=-8V_0(1/2),\ V_0(1/2)=-6\eth^2J\). At \(p=0,\ell=2\) the solutions of \eqref{eq:Jacobi} are spanned by \(1-y\) and
\[
                    (1-y)\int_{1/2}^y \frac{t^{-4}}{(1-t)^2}\,\dd t.
\]
The latter tends to one and has initial value zero and derivative \(32\), while the first has initial logarithmic derivative \(-2\). Thus \(V_0(1)=-6 V_0(1/2)/32\) and
\begin{equation}\label{eq:varD}
       \mathfrak D^{\rm in}_\epsilon(t_0,\omega)
          =\mathfrak D^{\rm in}_0(t_0,\omega)
                           +\epsilon C_{\rm el}\eth^2 J(\omega),
                     \qquad C_{\rm el}=9/8.
\end{equation}

\begin{proof}[Completion of the proof of \cref{thm:formation}]
Choose \(J\) with both outer coefficients nonzero about \(c\). At the principal pulse \(\mathfrak D^{\rm in}=0\), the boost is small and the axes close to the chosen ones. Both outer projections of the transformed variation in \eqref{eq:varD} are nonzero. In a neighborhood with uniform higher bounds \cref{lem:near} gives Lipschitz parameter changes, also for \(\Lambda\) since spin stays away from zero. By \eqref{eq:logfield} and \eqref{eq:lorpol} the initial polynomial coefficients are arbitrarily small in \(C^1\) on shrinking this neighborhood.

Hence along \cref{lem:variation} both difference quotients of \(\mathfrak D_{2,\pm2}(0)\) stay close to the respective nonzero projections. The direct term is \eqref{eq:varD}, and changing the frame on the old polynomial costs at most \(C_e\) times those \(C^1\) norms in the quotient by \eqref{eq:lorpol}. Small nonzero variations thus make both values nonzero, an open condition by \cref{lem:near}. Invertibility of \eqref{eq:Apoly} on bounded-degree polynomials gives both nonzero outer polynomials. Apply \cref{sec:logtrans} to obtain \eqref{eq:lograte} and the horizon assertions. The variations preserve \((\mu,B)\), including the relative neighborhood at \((1,0)\). Together with \cref{sec:variations} this proves the theorem.
\end{proof}

\section{Collapse with an exact Kerr end}\label{sec:exact}

To keep the past complete we may have to glue far out. We first match enough coefficients to control \eqref{eq:profile} uniformly as the gluing radius grows. This step uses zero comparison spin. After gluing we vary final rotation independently of the news quadrupole.

\subsection{Matching to high order}\label{sec:stationary}

\begin{lemma}\label[lemma]{lem:highmatch}
For every fixed \(N_0\) one may arrange \eqref{eq:Hpulse} with \(c=0\) and a leading polarization \(\tf{\Hess_\gamma Y_2}\) for a real quadrupole \(Y_2\) with three distinct eigenvalues so that the post-pulse affine metric jets agree with mass-one Schwarzschild through weight \(N_0\) of \cref{lem:jets}. On the Cauchy end this gives, in annular units, an error \(O(e^3 r^{-N_0-1})\) with any prescribed finite number of scaled derivatives.
\end{lemma}

\begin{proof}
Choose a real orthonormal basis of electric quadrupole tensors with the specified first polarization. Its pointwise sum of squared norms is constant by rotations. For each element place two translated copies of one smooth zero-mean profile symmetrically about the midpoint, all copies disjoint with symmetric derivative energy. This gives constant energy and centroid, and \eqref{eq:block} vanishes. Thus for any amplitude and duration the block carries Schwarzschild jets of mass \(\mu\) through weight two to those of mass \(\mu+m_b\), where \(m_b\) is its energy.

Suppose a block matches through weight \(n-1,\ n\ge3\). The only independent mismatch at \(n\) is the trace-free angular entry of order \(n\). In \cite[(17.4)]{CollapseII} its time derivative has coefficient \(-(n-1)\) and right side independent of that entry throughout the block. The time slots at orders \(n+1,n+2\) follow radially by \cref{lem:jets}. Thus an initial mismatch passes unchanged and the block adds \(\mathfrak E_n(\mu)\), polynomial in \(\mu\) since the recursion uses integration, angular derivatives, finite products and inversion at the fixed face metric. Its finitely many rotation types exclude the trivial one since no invariant trace-free tensor exists on the sphere. Degree and type bounds are independent of amplitude and duration.

A finite average of rotations with equal weights annihilates these types. Averaging about one axis over a cyclic group of order greater than all the degrees projects to \(m=0\). Rotating through \(\theta\) about a perpendicular axis and projecting again multiplies this mode by the Legendre polynomial \(P_\ell(\cos\theta)\). Compose one such operation at a root for each degree.

Let the resulting list have length \(d_{\rm rot}\ge2\) counting repetitions. For integer \(b>\deg \mathfrak E_n\), concatenate \(d_{\rm rot}^b\) copies, rotating copy \(k\) by the entry indexed by its base-\(d_{\rm rot}\) digit sum modulo \(d_{\rm rot}\). Each index has identical sums of \(k^i\) for \(0\le i<b\), since for nontrivial \(d_{\rm rot}\)-th roots \(\zeta\)
\[
               \prod_{j=0}^{b-1}\sum_{t=0}^{d_{\rm rot}-1}\zeta^t x^{t d_{\rm rot}^j}
\]
vanishes to order at least \(b\) at one. Thus \(\sum_k R_k \mathfrak E_n(\mu+km_b)=0\). Autonomy permits translation and both energy conditions persist. Normalize the resulting fixed profile to duration \(e^2\) and unit energy. Its first polarization changes only by rotation. By \cite[Propositions~16.6--16.7]{CollapseVI} and \cref{lem:jets,prop:expansion} the first possible difference has weight \(N_0+1\), giving the spatial estimate on a graph stationary at infinity.
\end{proof}

\subsection{Gluing to the stationary end}\label{sec:glue}

\begin{proof}[Completion of the proof of \cref{thm:real}\textup{(b)}]
By \cref{lem:nokid} there is no global KID. Apply \cite[Lemma~21.4]{CollapseVI} to make \(1.42<r<1.48\) KID-free by an arbitrarily small compact vacuum perturbation preserving past completeness, the trapped sphere at \(1.8\) and the needed weighted bounds. This annulus is strictly black by \cite[Proposition~16.2]{CollapseVI}, with an outflow wall available between it and \(1.6\).

We give the gluing estimate also for \eqref{eq:W4implicit}. Suppose metric and rescaled second-form errors relative to Kerr are \(O(e^3r^{-n})\) in annular norms, \(n\ge4\). On \(1\le\rho=r/R_0\le2\), \(\lambda=R_0^{-1}\), use \cite[Sec.~16.8.2.2]{CollapseVI}. Dividing by \(\lambda^2\) gives error \(O(e^3\lambda^{n-2})\), hence the same bound on the divided correction and parameters \((h_0,b,c_0,s)\) of \cref{prop:rank} by the uniform inverse at \(\lambda=0\). Higher bounds follow by the derivative gain on p.~187 there. Thus physical center and spin changes are \(O(e^3\lambda^{n-2})\).

For mass and boost one gains another power. Subtract the old data on \(\rho\ge1\) in constraint variables. The scaled difference is \(O(e^3\lambda^n)\) on the annulus and \(O(e^3\lambda^n)(\rho^{-1},\rho^{-2})\) beyond, with a power gained per derivative. Both backgrounds differ from flat by \(O(\lambda)(\rho^{-1},\rho^{-2})\). Thus the constant-coefficient principal constraints of the difference are \(O(e^3\lambda^{n+1}\rho^{-4})\). Their constant pairings give translation flux at infinity since inner terms vanish. By the cited mass and boost calculation this equals \(\lambda^2\) times an invertible matrix on \((h_0,b)\) up to \(O(e^3\lambda^{n+1})\). Integration gives \(h_0,b=O(e^3\lambda^{n-1})\), hence physical changes \(O(e^3\lambda^n)\). A spacetime cutoff on \(3\le\rho\le4\) removes the boost at this annular cost, leaving an exact rest Kerr end.

These annular estimates and the exterior \(1/r\) parameter change give Wide convergence of order \(1000\) as \(R_0\to\infty\) at fixed reference. Thus past completeness, the KID-free annulus and trapping persist. For each required positive weight \(b_*<n\), the metric and second-form errors from the new Kerr data are \(O(e^3)\) at weights \(b_*,b_*+1\). The transition costs \(R_0^{b_*}\), and inside it the comparison change in annular units is bounded by \(Ce^3(\lambda^n/r+\lambda^{n-2}/r^2)\), integrable with that weight to \(R_0\). Recentering on a fixed inner annulus costs \(O(e^3\lambda^{n-2})\).

Take \(n=N_0+1\) above the finite spatial weights for \cref{lem:compare} at \(j=2\). The density proof of \cref{sec:rank} now uses full weighted norms and ten fixed directions near \(r=3\), uniformly near Schwarzschild since their linear constraint errors tend to zero. Choose \(e\) small, then \(R_0\) large. An arbitrarily small fixed-end variation gives the sharp seventh power with all required spacetime properties.
\end{proof}

\subsection{Variations of the Kerr end}

For \cref{thm:end} take the glued data \(d_e\) on \(\Sigma_+\) before the final variation. Let \(K_e\) denote the data of their exact end and \(K_{\rm S}\) the mass-one Schwarzschild limit with rotation-invariant slice identification. Fix \(b_*=10\), choose \(N_0+1>b_*+2\) and \(k_0>1000\) above all finite orders in \cref{lem:near,lem:compare,rem:difference} with a Sobolev margin. On \(r\ge1.4\), \cref{sec:glue} gives
\begin{equation}\label{eq:nearend}
       K_e\longrightarrow K_{\rm S},\qquad
       \|d_e-K_e\|_{k_0,b_*}^{\rm dec}\longrightarrow0,
\end{equation}
with parameter and smooth slice convergence for \(K_e\). The decaying norm uses ordinary compact norms and square summation on dyadic annuli of
\[
            R^{b_*}\big(\|h(R\,\cdot)\|_{H^{k_0}}
                              +R\|k(R\,\cdot)\|_{H^{k_0-1}}\big)
\]
without removing coefficients. The end radius can depend on \(e\). The KID-free perturbation is arbitrarily small at fixed \(e\). We measure exterior outputs beyond the wall \(r=1.6\).

At each fixed \(e\), choose \(T_0\) and construct \(\Sigma_-\) by \cref{sec:early} before compact perturbation and gluing. Keep the finite band and escape paths for its compact part in a fixed compact neighborhood. Choose the perturbation small for stability there and glue beyond the compact domain of dependence. The remaining sphere signs follow by the uniform annular estimates. Thus \(\Sigma_-\) remains Cauchy and escaping, equal to \(\Sigma_+\) near infinity. These strict properties, trapping and outflow persist on an open neighborhood at fixed end radius, passing between surfaces in either direction.

Let \(K_e(s)\) increase the specific angular momentum vector by \(s\in\R^3\) at fixed mass in smooth Cartesian Kerr parameters \cite[Sec.~3]{Hintz}. Take ten linearized data \(F_j\) at \(K_{\rm S}\) in a fixed exterior shell whose news quadrupoles give a real isomorphism \(\mathcal J:\R^{10}\to\C^5\) by \cref{lem:pair,prop:rank}. Projection to degree two by rotations preserves the constraints, shell support and output by equivariance. Use these projected data.

\begin{lemma}\label[lemma]{lem:endfamily}
For all sufficiently small \(e\), at \(d_e\) there is a smooth family \(d_e(s,z)\), \(s\in\R^3,\ z\in\R^{10}\), of full vacuum data with exact end \(K_e(s)\) beyond some fixed radius \(R_e\). On \(r\ge1.6\) its differential at zero differs from
\begin{equation}\label{eq:columns}
                (s,z)\longmapsto K'_e(0)s+\sum_j z_j F_j
\end{equation}
by \(o(1)\) in the decaying norm of \eqref{eq:nearend} at any required fixed lower order, as \(e\to0\). The parameter ball may depend on \(e\). The same estimates, with the Kerr variation taken at the new end, hold throughout sufficiently small balls at nearby full data with rest Kerr ends beyond \(R_e\).
\end{lemma}

\begin{proof}
Cut off \eqref{eq:columns} below \(r=1.4\). On \(r\ge1.4\) their linearized residuals tend to zero in compact norms plus square summation of \(R^{b_*}\|R^2 f(R\,\cdot)\|_{H^{k-2}}\) at fixed sufficiently high \(k<k_0\). Indeed \(K'_e(0)\) has bounded scaled derivatives and solves the linearized constraints at \(K_e\), and \(F_j\) solve them at \(K_{\rm S}\). Apply \eqref{eq:nearend} and the product rule. The residuals are compactly supported but the support can grow.

We construct an outer right inverse uniform in support, leaving a residual at bounded radius. For fixed large \(R_c\) take \(R_j=2^jR_c,\ G_j=\{R_j/2<r<2R_j\}\), \(0\le j\le J_*\), covering the outer support. Use a scaled partition \(f=\sum f_j\) above \(R_c\), with support in \(\overline G_j\), retaining whole-space regularity at the outer boundary. For the constraint variables of \cref{lem:variation}, changes to those of \cref{lem:support} have uniformly bounded differentials and inverses in scaled norms. The residual multiplier derivative times the base constraint vanishes. The flat adjoint kernel has homogeneous basis \(Y_\alpha\) of affine lapses and Euclidean Killing shifts of degrees \(d_\alpha=0,1\).

Dilate fixed dual tests to the inward overlap \(0.6R_j<r<0.9R_j\) so that
\[
      \int e_{j,\alpha}\cdot Y_\beta\,\dd x=\delta_{\alpha\beta},
       \qquad \|R_j^2 e_{j,\alpha}(R_j\,\cdot)\|_{H^{k-2}}
                                           \le C R_j^{-1-d_\alpha}.
\]
Put
\[
        b_j=\sum_\alpha e_{j,\alpha}
                         \sum_{n\ge j}\int f_n\cdot Y_\alpha\,\dd x ,
              \qquad b_{J_*+1}=0 .
\]
Then \(f_j+b_{j+1}-b_j\) is supported in \(\overline G_j\) and annihilates the kernel there. Use \cref{lem:support} on the unit annulus and dilate back. The degree-\(d_\alpha\) moment costs \(C R_n^{1+d_\alpha}a_n\), \(a_n=\|R_n^2 f_n(R_n\,\cdot)\|_{H^{k-2}}\). Hence the weighted solution on annulus \(j\) costs at most
\[
                 C\sum_{n\ge j}2^{-(n-j)(b_*-2)} R_n^{b_*} a_n .
\]
The summable kernel and bounded overlap bound the sum \(P_c f\) uniformly in \(J_*\). It is supported below \(2R_{J_*}\) and its flat image equals \(f\) above \(R_c\).

The difference \(E_c\) of actual and flat linearizations has scaled operator norm \(O(R_c^{-1})\) by \eqref{eq:nearend}. Use \(P_c(1+E_cP_c)^{-1}\) on the negative residual cut off below \(R_c/2\) and unchanged above \(R_c\). The Neumann series uses the entire support including inward overlaps, although the inverse identity is needed only above \(R_c\). On \(1.4<r<3R_c\) correct the small remaining error with cutoff equal to one above \(1.52\) and residuals allowed in a ball below \(1.52\). The augmented inverse of \cref{lem:support} at Schwarzschild remains uniformly bounded by small perturbation. All corrections so far are \(o(1)\) outside the wall. Correct exactly below \(1.6\) on a ball containing the KID-free annulus by \cite[Lemma~11.5]{CollapseI}, allowing constants there to depend on \(e\).

Choose \(R_e>2R_{J_*}\) with margin. Approximate the finite-order compact corrections smoothly inside that ball and add them to the trial family with exact Kerr difference \(K_e(s)-K_e\) and the same inner cutoffs. The nonlinear error is supported in the closed ball. Repair it by \cite[Lemma~11.5]{CollapseI}. The final correction derivative at zero is bounded by a fixed \(e,R_e\) constant times the approximation residual, since the base derivative at zero prescribed change vanishes. Take the approximation sufficiently close to retain \(o(1)\) with all fixed weights. For nearby full data use the corresponding Kerr difference at their end with the same compact directions. Smooth dependence at fixed \(e,R_e\) gives the asserted estimates on smaller neighborhoods and balls.
\end{proof}

\subsection{Final spin and news quadrupole}\label{sec:finalspin}

Use the pure boost with no spin alignment for the final specific angular momentum \(\boldsymbol a_f\) and quadrupole \(\mathcal N_2\). The invariant of \eqref{eq:invariant} in Kerr is \(\mathcal I=3M^2/(r-\ii a\cos\vartheta)^6\). Its imaginary part vanishes on Schwarzschild, so its first variation there is gauge independent. On the open forward face \(u_0=T,\ W=T/r>0\) small and fixed,
\begin{equation}\label{eq:spinface}
                   \lim_{T\to\infty} r^7\Im\mathcal I
                           =18M^2\,\boldsymbol a_f\cdot\omega .
\end{equation}
Indeed \(\mathfrak D=0\) for an exact Kerr end. After Kerr and gauge subtraction, uniqueness and induction on the curvature components in \cref{lem:masslimit} give zero at order \(r^{-4}\). Including metric variation in the contraction, the gauge term acts by Lie derivative on the real first mass invariant. Thus the Kerr expansion gives \eqref{eq:spinface}, also in affine coordinates.

For two constructions \cref{lem:compare} gives the same mass and boost, so the boundary map is \((\uB,\omega)\mapsto(\uB+\alpha(\omega),\omega)\). In \((\uB/T,T/r_{\rm aff},\omega)\) the conformal metrics tend to flat in \(C^2\), and the boundary map tends smoothly to identity. The transverse and trace identities of \cref{sec:finalframe} give identity limiting differential and zero limiting log-scale derivative. On transverse segments the conformal map equations have uniformly bounded right sides near these data since the Schouten tensors are bounded. Every limit on a fixed short interval therefore solves the flat system with identity initial values. Uniqueness gives limiting radius ratio one and equal angles in the open collar. Thus \eqref{eq:spinface} determines \(\boldsymbol a_f\) uniquely and \cref{lem:near} gives its local Lipschitz bound.

For differences in the families of \cref{lem:endfamily} put \(\delta_*=|\Delta s|+|\Delta z|\). With sufficiently small neighborhoods and parameter balls, uniformly as \(e\to0\),
\begin{equation}\label{eq:jointmap}
        \Delta\boldsymbol a_f=\Delta s+o(\delta_*),\qquad
        \Delta\mathcal N_2=\mathcal J\Delta z+o(\delta_*).
\end{equation}
Indeed along any sequence pass to limiting normalized parameter differences \((s',z')\). Outside the wall the normalized data differences converge to \(K'_{\rm S}s'+\sum_j z'_j F_j\) in the expansion norms of \cref{rem:difference}. The Kerr terms have smooth parameter expansions and \(b_*>9\) controls the residuals. The news assertion follows from \cref{lem:compare} since the stationary variation has zero news.

Let \(a'\) be a subsequential limit of normalized spin differences, bounded by \cref{lem:near}. On fixed compact regions the argument of \cref{lem:compare} gives the linearized evolution at Schwarzschild up to gauge. At fixed \(r_0>2\) and late fixed \(T\) the dipole of \(\delta\Im\mathcal I\) is \(18r_0^{-7}s'\cdot\omega\). The stationary mass-one Kerr variation supplies this term and the \(F_j\) have degree two under rotation-equivariant evolution. By the normalized difference estimate in \eqref{eq:Kbound} through two derivatives near \(r_0\) the same dipole is \(18r_0^{-7}a'\cdot\omega+O(T^{-2-\eta})\), uniformly in \(T\), since mass variation has zero imaginary part at spin zero. Letting \(T\to\infty\) yields \(a'=s'\).

\begin{proof}[Proof of \cref{thm:end}]
Fix \(e\) small. Composing \eqref{eq:jointmap} with the inverse linear map gives identity plus an error of Lipschitz constant less than \(1/2\), hence an open map by contraction on smaller balls. The target condition is open dense. For each nonzero spin, vanishing of either outer coefficient after alignment defines a proper complex hyperplane independent of azimuthal origin. Thus arbitrarily small full vacuum variations give both nonzero simultaneously with nonzero spin.

Take the families within the past and future stability neighborhoods. From nearby data on \(\Sigma_-\) pass to \(\Sigma_+\), vary there, then return using fixed graph embeddings in the common finite-band wave chart. At zero this recovers the data, and small parameters give convergence in all prescribed finite norms. Surface changes preserve the Kerr end beyond \(R_e\). This gives density and the forward passage gives openness. Restricting to the end of any successful datum gives the fixed-end open sets. Apply \cref{thm:transfer} with \(q=7\).
\end{proof}

\section{Asymptotically flat ends without a leading pure power}\label{sec:osc}

\begin{proof}[Proof of \cref{thm:osc}]
Start with the invariant pulse and \eqref{eq:W4implicit} at \(Z_4=0\), giving order-four agreement with Schwarzschild. Constant positive angular energy gives a KID-free ball by \cref{lem:nokid}. Leave it fixed while gluing as in \cref{sec:glue} with \(n=4\), averaging the right inverse and restricting the implicit equation to \(\mathcal G\)-invariant fields on the unit annulus. All vector parameters vanish and only mass changes. The end is exactly Schwarzschild on a time-symmetric slice, with past and future stability preserved.

Let \(z=\nu+\ii\beta,\ 2<\nu<3,\ \beta\ne0\), and \(S_a=\epsilon_a{}^bD_bY_2\) for a real diagonal quadrupole with three distinct eigenvalues. Vary only
\begin{equation}\label{eq:oscdata}
      \delta g_{\Sigma,ra}=\varepsilon(r^{1-z}+r^{1-\bar z})S_a.
\end{equation}
This has order \(\nu\) in a unit frame. The trace and double divergence vanish, so the linearized flat constraint holds. On a stationary end, one background metric derivative or second form decays at least quadratically, so the residual is
\[
 O_{\mathrm b}\big(|\varepsilon|r^{-\nu-3}+\varepsilon^2 r^{-2\nu-2}\big).
\]
Choose \(0<\epsilon_0<\min(1/4,\nu-2)\). Both terms lie in the source space of the cylinder argument following \eqref{eq:laprepair}, since \(5+\epsilon_0<\nu+3,2\nu+2\). Apply that argument directly to the tentative data on the end. The coefficients are still \(O(r^{-1})\) from flat in scaled norms, and the corrections have weights \(3+\epsilon_0,4+\epsilon_0\), with all higher derivatives by elliptic regularity. For the time-symmetric end \(W=0\) solves the momentum equation. Interpolate on a fixed annulus and correct the compact error by \cref{lem:support} on a ball including the KID-free ball. All steps preserve \(\mathcal G\) by averaging the inverses. The data converge in the Wide topology and \eqref{eq:finite} with the extra orders of \cref{prop:H}, so completeness and trapping persist and the final spin stays zero.

Remove \(\varepsilon\) from the \(r^{1-z}\) term and put \(p=2-z\). Only the flat linearized curvature contributes at order \(r^p\) in \(r^4\Psi_0\). Lower terms are stationary, the time shift in \(t/r\) is \(O(r^{-1}\log r)\), and single-slot changes on the mass vanish. By \eqref{eq:flatE} with \(f=r^{1-z}\) the field is \(r^pF(y)D_m S_m\), where
\[
                   F(1/2)=2(1-z),\qquad F'(1/2)=4z^2-12.
\]
For the derivative use \(\Psi_1=-2r^{-2-z}S_m\) in the flat time equation of \cref{sec:rank}. The solution of \(L_pF=0\) in degree two vanishing at one is proportional to \((1-y)^{1+p}\) by substitution and the indicial exponents. Yet \(F'(1/2)+2(1+p)F(1/2)=8z(z-2)\ne0\). Thus \(F(1)\ne0\). The vanishing branch contributes a lower power at fixed retarded time, and \(D_p=\varepsilon F(1)D_mS_m\) is conserved by \cref{lem:affreg} and \eqref{eq:incoming-extr}. The conjugate exponent behaves identically.

Both multipliers in \cref{prop:nonpeel} are nonzero by \eqref{eq:oscR}, giving two quadrupoles with distinct eigenvalues up to complex factors. Apply \cref{prop:static,lem:actualH} and \eqref{eq:horizonid} at \(q=4-p\) and its conjugate. A nonconstant periodic coefficient has no limit and stays away from zero along a sequence, so no real power gives a finite nonzero leading constant.

For rotation take \(c\ne0\) and the matched pulse of \eqref{eq:W4implicit} with distinct leading eigenvalues. The same KID argument and gluing give an exact Kerr end of spin near \(e^2c\). Use both corrections in \eqref{eq:laprepair}. For small \(e\), then small perturbation, final spin stays nonzero. The flat calculation is unchanged. With Lorentz scale \(c_{\rm L}\), common rays \(r=c_{\rm L}r'\) give multiplier \(c_{\rm L}^{p-2}\e^{2\ii\vartheta}\) as in \eqref{eq:boost}. For fixed \(z\) the boost can be taken small enough to keep both quadrupoles nonzero and nonaxisymmetric, giving the oscillatory term in \eqref{eq:Hlaw}.
\end{proof}

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The author takes full responsibility for the content.

\end{document}